\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[titles]{tocloft}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\usepackage{graphicx}
\usepackage{xcolor}
\definecolor{citewarm}{HTML}{B5403B}
\definecolor{refcool}{HTML}{2C5AA0}
\definecolor{easy}{HTML}{1B9E77}
\definecolor{open}{HTML}{9A9A9A}
\definecolor{hard}{HTML}{D95F02}
\usepackage{tikz}
\usetikzlibrary{positioning,decorations.pathreplacing,calc}
\usepackage[colorlinks=true,linkcolor=refcool,citecolor=citewarm,urlcolor=refcool]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\usepackage{environ}

\setlist{itemsep=1pt,parsep=0pt,topsep=3pt,partopsep=0pt}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{fact}[theorem]{Imported Theorem}
\newtheorem{headline}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{example}[theorem]{Example}
\newtheorem{problem}{Open Problem}
\theoremstyle{remark}

\crefname{fact}{Imported Theorem}{Imported Theorems}

\makeatletter
\theoremstyle{plain}
\newcommand{\rst@thename}{}
\newtheorem*{rst@plain}{\rst@thename}
\def\rst@name@theorem{Theorem}
\def\rst@name@lemma{Lemma}
\def\rst@name@corollary{Corollary}
\def\rst@name@proposition{Proposition}
\NewEnviron{restatable}[3][]{%
  \def\rst@tmptitle{#1}%
  \ifx\rst@tmptitle\@empty\begin{#2}\BODY\end{#2}\else\begin{#2}[#1]\BODY\end{#2}\fi
  \expandafter\xdef\csname rst@num@#3\endcsname{\csname the#2\endcsname}%
  \expandafter\global\expandafter\let\csname rst@body@#3\endcsname\BODY
  \expandafter\gdef\csname rst@title@#3\endcsname{#1}%
  \expandafter\xdef\csname rst@env@#3\endcsname{#2}%
  \expandafter\gdef\csname #3\endcsname{\@ifstar{\rst@do{#3}}{\rst@do{#3}}}}
\newcommand{\rst@do}[1]{%
  \begingroup
  \edef\rst@tmpenv{\csname rst@env@#1\endcsname}%
  \edef\rst@thename{\csname rst@name@\rst@tmpenv\endcsname\space\csname rst@num@#1\endcsname}%
  \renewcommand{\label}[2][]{}%
  \expandafter\let\expandafter\rst@b\csname rst@body@#1\endcsname
  \expandafter\let\expandafter\rst@t\csname rst@title@#1\endcsname
  \ifx\rst@t\@empty\begin{rst@plain}\rst@b\end{rst@plain}%
  \else\begin{rst@plain}[\rst@t]\rst@b\end{rst@plain}\fi
  \endgroup}
\makeatother
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{problem}{Open Problem}{Open Problems}
\crefname{claim}{Claim}{Claims}
\crefname{headline}{Theorem}{Theorems}

\newcommand{\pflab}[2]{\ensuremath{\langle#1\rangle}#2}
\newenvironment{steps}{\begin{list}{}{%
    \setlength{\leftmargin}{2.1em}\setlength{\labelwidth}{1.9em}\setlength{\labelsep}{0.2em}%
    \setlength{\itemsep}{2pt}\setlength{\parsep}{1pt}\setlength{\topsep}{2pt}\setlength{\partopsep}{0pt}%
    }}{\end{list}}
\newcommand{\step}[2]{\item[\pflab{#1}{#2}.]}
\newcommand{\qedstep}[2]{\item[\pflab{#1}{#2}.]\textsc{q.e.d.}}
\newcommand{\pf}{\par\textsc{Proof:}\ }
\newcommand{\sref}[2]{\pflab{#1}{#2}}
\newcommand{\xsref}[2]{\pflab{#1}{#2}}
\newcommand{\Assume}{\textsc{Assume:}\ }
\newcommand{\Prove}{\textsc{Prove:}\ }
\newcommand{\Let}{\textsc{Let:}\ }

\newcommand{\Case}{\textsc{Case:}\ }

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\polylog}{\mathrm{polylog}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\VS}{\mathrm{VS}}
\newcommand{\err}{\mathrm{err}}
\newcommand{\opt}{\mathrm{OPT}}
\newcommand{\tw}{\mathrm{tw}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\LD}{\mathsf{LD}}
\newcommand{\BP}{\mathsf{BP}}
\newcommand{\Ring}{\mathcal{B}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\SAT}{\mathsf{SAT}}
\newcommand{\eps}{\varepsilon}
\newcommand{\epsdp}{\varepsilon_{\mathrm{dp}}}
\newcommand{\lenETH}[1]{\mathrm{ETH}^{\mathrm{len}}_{#1}}
\newcommand{\mOcc}{m_{\mathrm{Occ}}}
\newcommand{\mVC}{m_{\mathrm{VC}}}
\newcommand{\mUC}{m_{\mathrm{UC}}}

\title{What Does the Refutation of the Exponential Time Hypothesis\\ Mean for Learning Theory?}
\hypersetup{pdftitle={What Does the Refutation of the Exponential Time Hypothesis Mean for Learning Theory?},
  pdfauthor={Xiaoyu Li},bookmarksdepth=2}
\author{Xiaoyu Li\thanks{University of New South Wales, \texttt{xiaoyulics@gmail.com}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Two recent works by OpenAI and Anthropic refuted the Exponential Time Hypothesis (ETH). They count the satisfying
assignments of a $k$-CNF on $n$ variables in time $2^{n/(\log n)^{1/2-o(1)}}$. Many fine-grained lower
bounds in learning theory rest on ETH and its relatives. We determine what the refutation changes for
learning.

The answer is a \emph{locality principle}: the new algorithms speed up learning when each labeled
example constrains few bits of the hypothesis, and under the CNF form of the Strong Exponential Time
Hypothesis, which survives, the speed-up ends at $\Theta(\log N)$ bits. Three transitions make the
principle precise.
\begin{itemize}[leftmargin=1.2em]
\item \textbf{Locality.} Call a class with $N$-bit descriptions \emph{$\kappa$-local} if each label
depends on at most $\kappa$ description bits, as for quantized models on sparse data. Then proper PAC
learning, exact version-space counting and sampling, and the halving algorithm run in time
$\poly(m)\cdot2^{o(N)}$ on samples of size $m$ for $\kappa=o((\log N)^{1/4}/\sqrt{\log\log N})$, and proper
PAC learning at constant accuracy does so for $\kappa=o(\sqrt{\log N})$. At inverse-polynomial accuracy,
proper learning of $\kappa$-local classes is equivalent to $\kappa$-SAT, up to a factor $2$ in the locality.
Under CNF-SETH, consistency for binarized perceptrons on $O(\log N)$-sparse data needs time
$2^{(1-\gamma)N}$ for every $\gamma>0$.
\item \textbf{Accuracy.} Exact empirical risk minimization, proper agnostic learning and the
exponential mechanism reduce to tensor contractions over a truncated polynomial ring. As a consequence,
the Sparse Max-SAT Hypotheses of Alman and Vassilevska Williams are false. At constant accuracy, proper
learning is SAT parameterized by formula length. With quasi-linear PCPs this gives a $2^{N/\polylog N}$
lower bound under a length form of ETH, which replaces Gap-ETH for reductions of quasi-linear size. At
accuracy $N^{-3}/8$, the Max-3-SAT Hypothesis forces time $2^{(1-o(1))N}$.
\item \textbf{Treewidth.} Exact inference in graphical models of bounded degree and arity takes time
$2^{O(n/\sqrt{\log n})}$. On expanders this beats every elimination order and every structured DNNF.
Under \#CNF-SETH, time $2^{(1-\gamma)\tw}$ is again necessary once a model may have $\tw^{O(1)}$
variables.
\end{itemize}
We also take stock of the conditional lower bounds of learning theory: which ones fall, and which
ones survive on which hypothesis. The bound for training one ReLU loses its proof, because its hypothesis about
Densest $k$-Subgraph on bounded-degree graphs is false. The next obstacle is a permutation problem. On difference vectors
$e_i-e_j$, empirical risk minimization for real-valued halfspaces is weighted Feedback Arc Set, which
the new algorithms do not reach.
\end{abstract}

\newpage
\setcounter{tocdepth}{2}
{\small\tableofcontents}
\newpage

\section{Introduction}\label{sec:intro}

The Exponential Time Hypothesis (ETH) of Impagliazzo and Paturi~\cite{IP01} states that $3$-SAT on $n$
variables needs time $2^{\Omega(n)}$. For a quarter century it was the standard way to turn NP-hardness
into quantitative lower bounds. Its relatives did the same for exact constants (SETH), for approximation
(Gap-ETH) and for counting (\#ETH). Learning theory used all of them. ETH and Gap-ETH give lower
bounds for proper learning of decision trees~\cite{KST23soda,KST23focs,KST24focs} and for computing the
VC and Littlestone dimensions~\cite{MR17,Man23}. They also give lower bounds for training neural
networks~\cite{GKMR21,FHN22}, for robust proper learning of halfspaces~\cite{DKM19,DKM20}, and for
computational--statistical tradeoffs~\cite{BKST25}. SETH gives quadratic lower bounds for kernel methods,
attention and nearest neighbors~\cite{BIS17,AS23,ACSS20,Rub18}. In inference, ETH was the basis of the
conclusion that bounded treewidth is necessary for efficient inference~\cite{KB09,KBG10}.

In October 2026, two independent works refuted ETH~\cite{OAI26,Cla26}. Both count the satisfying
assignments of a $k$-CNF on $n$ variables in deterministic time $2^{n/(\log n)^{1/2-o(1)}}$, with
polynomial dependence on the number of clauses. One works by polynomial interpolation, the other by
signed sums of tensor networks contracted in different orders, and both need sparse instances: linearly
many constraints of bounded width. SETH, Gap-ETH, \#ETH and NSETH each imply ETH, so all of them are
false as well. Two forms survive. CNF-SETH states that CNF-SAT with polynomially many clauses of
unbounded width needs time $2^{(1-\gamma)n}$, and the Max-3-SAT Hypothesis states the same for the maximum
number of satisfiable clauses of a dense $3$-CNF (\cref{sec:hyp}).

This paper determines what the refutation changes in computational learning theory. Which learning
problems become subexponential? Which lower bounds survive, and on which hypothesis? We use the new
algorithms only through the three statements of \cref{sec:imported}.

\subsection{The locality principle}\label{sec:intro-locality}

A learning problem is a constraint satisfaction problem. Its variables are the bits of the hypothesis
description, and its constraints are the labeled examples. For most classical classes, such as DNF,
decision trees and halfspaces on dense data, every example constrains every description bit. The
resulting formulas have clauses of width $\Theta(N)$, and the new algorithms do not reach this regime. The
dividing line is the following notion.

\begin{definition}[Informal; see \cref{def:local}]
A class of hypotheses with $N$-bit descriptions $w\in\{0,1\}^N$ is \emph{$\kappa$-local} if for each example
$x$ there is a set $R(x)\subseteq[N]$ of at most $\kappa$ positions such that the label $h_w(x)$ depends only on
the bits of $w$ in $R(x)$.
\end{definition}

Sparse data make quantized models local. A binarized perceptron $x\mapsto\ind[\langle w,x\rangle\ge0]$ with
$w\in\{\pm1\}^n$ is $k$-local on $k$-sparse inputs, because only the weights on the support of $x$ matter.
With $b$-bit weights, and for quantized embedding models and factorization machines on bags of $k$
tokens, the locality is $\kappa=bk$. Two-layer binarized networks with $r$ hidden units are
$(rk+r)$-local. A graphical model of bounded degree and arity is local in the same sense: each factor
reads a bounded number of variables. Our main finding is a principle.

\begin{center}
\begin{minipage}{0.86\linewidth}
\emph{The new algorithms speed up learning when each labeled example constrains few bits of the
hypothesis description. Under CNF-SETH the speed-up ends when examples constrain $\Theta(\log N)$ bits.}
\end{minipage}
\end{center}

Three transitions make the principle precise. \Cref{fig:transitions} summarizes them.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  reg/.style={font=\footnotesize,align=center,text width=#1},
  tk/.style={font=\footnotesize,anchor=north},
  ttl/.style={font=\small\bfseries,anchor=south west,inner sep=0pt}]
% ---------- row 1: locality ----------
\node[ttl] at (0,7.75) {Locality $\kappa$ \ (consistency and proper learning at accuracy $N^{-O(1)}$; hardness for $\BP$)};
\fill[easy!30] (0,6.7) rectangle (4.2,7.5);
\fill[open!25] (4.2,6.7) rectangle (9.3,7.5);
\fill[hard!30] (9.3,6.7) rectangle (15.2,7.5);
\draw[thin,black!50] (0,6.7) rectangle (15.2,7.5);
\node[reg=4.0cm] at (2.1,7.1) {$2^{o(N)}$, unconditional};
\node[reg=4.9cm] at (6.75,7.1) {equivalent to $k$-SAT\\ with $k=(\log N)^{\Theta(1)}$};
\node[reg=5.7cm] at (12.25,7.1) {$2^{(1-\gamma)N}$ under CNF-SETH};
\node[tk,anchor=north west] at (0,6.65) {$1$};
\node[tk] at (4.2,6.65) {$(\log N)^{1/4-o(1)}$};
\node[tk] at (9.3,6.65) {$K\log N$};
\draw[easy,very thick,decorate,decoration={brace,amplitude=4pt,mirror}] (0,6.05) -- (6.6,6.05)
  node[midway,below=4pt,font=\footnotesize] {at constant accuracy: $2^{o(N)}$ up to $\kappa=o(\sqrt{\log N})$};
\node[tk] at (6.6,6.65) {$\sqrt{\log N}$};
% ---------- row 2: accuracy ----------
\node[ttl] at (0,4.65) {Inverse accuracy $1/\eps$ \ (proper agnostic learning; hardness for $\LD_3$)};
\fill[easy!30] (0,3.6) rectangle (5.4,4.4);
\fill[open!25] (5.4,3.6) rectangle (10.2,4.4);
\fill[hard!30] (10.2,3.6) rectangle (15.2,4.4);
\draw[thin,black!50] (0,3.6) rectangle (15.2,4.4);
\node[reg=5.2cm] at (2.7,4.0) {$2^{o(N)}$; at constant $\eps$ it is\\ $2^{N/\polylog N}$ under $\mathrm{ETH}^{\mathrm{len}}$};
\node[reg=4.6cm] at (7.8,4.0) {open};
\node[reg=4.8cm] at (12.7,4.0) {$2^{(1-o(1))N}$ under Max-3-SAT};
\node[tk,anchor=north west] at (0,3.55) {constant};
\node[tk] at (5.4,3.55) {$(\log N)^{1/4}$};
\node[tk] at (10.2,3.55) {$8N^{3}$};
% ---------- row 3: treewidth ----------
\node[ttl] at (0,2.15) {Model size $n$ versus treewidth \ (exact inference, bounded degree and arity)};
\fill[easy!30] (0,1.1) rectangle (5.4,1.9);
\fill[open!25] (5.4,1.1) rectangle (10.2,1.9);
\fill[hard!30] (10.2,1.1) rectangle (15.2,1.9);
\draw[thin,black!50] (0,1.1) rectangle (15.2,1.9);
\node[reg=5.2cm] at (2.7,1.5) {$2^{o(\tw)}$, beats elimination; it is\\ $2^{\tw/\polylog\tw}$ under $\mathrm{ETH}^{\mathrm{len}}$};
\node[reg=4.6cm] at (7.8,1.5) {\#SAT by formula length};
\node[reg=4.8cm] at (12.7,1.5) {$2^{(1-\gamma)\tw}$ under \#CNF-SETH};
\node[tk,anchor=north west] at (0,1.05) {$n=\tw$};
\node[tk] at (5.4,1.05) {$\tw\sqrt{\log\tw}$};
\node[tk] at (10.2,1.05) {$\tw^{O(1)}$};
% ---------- legend ----------
\fill[easy!30] (0.0,-0.2) rectangle (0.35,0.1); \node[anchor=west,font=\footnotesize] at (0.4,-0.05) {subexponential, unconditional};
\fill[open!25] (5.2,-0.2) rectangle (5.55,0.1); \node[anchor=west,font=\footnotesize] at (5.6,-0.05) {open};
\fill[hard!30] (7.2,-0.2) rectangle (7.55,0.1); \node[anchor=west,font=\footnotesize] at (7.6,-0.05) {exponent $1-o(1)$ under a surviving hypothesis};
\end{tikzpicture}
\caption{The three transitions. Each row is a parameter that grows to the right; the regimes are not
drawn to scale. Green regions are upper bounds that use only the new algorithms~\cite{OAI26,Cla26}; the
lower bounds in green regions assume $\lenETH{C}$. Row~1:
\cref{thm:realizable,thm:moderate,thm:equivalence,thm:barrier}. Row~2:
\cref{thm:agnostic,thm:constacc,thm:accbarrier}. Row~3:
\cref{thm:inference,cor:separation,cor:inflen,thm:inflower,cor:twtransition}.}
\label{fig:transitions}
\end{figure}

\paragraph{Transition 1: locality.}
For local classes, the version space of a sample is the solution set of a $\kappa$-CNF, so every
computation on it reduces to counting $\kappa$-CNFs. Conversely, a padding gadget embeds $k$-SAT into
binarized perceptrons on $2k$-sparse data.

\begin{headline}[Locality; \cref{thm:realizable,thm:equivalence,thm:barrier,thm:moderate}]\label{thm:A}
Let $\cH$ be a $\kappa$-local class with $N$-bit descriptions.
\begin{enumerate}[label=(\arabic*)]
\item Exact counting and uniform sampling of version spaces, the halving algorithm, and proper PAC
learning at every accuracy run in time $\poly(m)\cdot2^{O(\kappa^2N\log\log N/\sqrt{\log N})}$. At constant
accuracy, proper PAC learning runs in time $2^{O(\kappa N/\sqrt{\log N}+\kappa^2)}$.
\item At inverse-polynomial accuracy, and up to a factor $2$ in the locality, proper learning of
$\kappa$-local classes is equivalent to $\kappa$-SAT.
\item Under CNF-SETH, for every $\gamma>0$ there is $K$ such that consistency and proper PAC learning to
inverse-polynomial accuracy of binarized perceptrons on $(K\log N)$-sparse data need time
$2^{(1-\gamma)N}$.
\end{enumerate}
\end{headline}

For constant $\kappa$, the counting part of (1) is Corollary~C.2 of~\cite{OAI26} in learning terms. New are
the uniformity in $\kappa$, the equivalence (2) and the hardness (3). Consistency and learning to
inverse-polynomial accuracy are thus subexponential up to locality $(\log N)^{1/4-o(1)}$, and as hard as
CNF-SAT at locality $\Theta(\log N)$. Between the two lies the open window of $k$-SAT for
$k=(\log N)^{\Theta(1)}$. At constant accuracy the subexponential range extends to $(\log N)^{1/2-o(1)}$.

\paragraph{Transition 2: accuracy.}
For agnostic learning, the cost depends on the size of the sample, not on $N$. Exact ERM on $m$ examples
reads only $\kappa m$ description bits, and it is a sparse weighted constraint problem. We compute its
entire error profile, the number of hypotheses with exactly $j$ errors for every $j$, by tensor
contraction over the truncated polynomial ring $(\Z/2^P\Z)[V]/(V^\ell)$. The lower bounds use a length form
of ETH. The hypothesis $\lenETH{C}$ states that SAT on CNFs of length $L$ needs time $2^{L/(\log L)^C}$. It is
the instance with an explicit rate of the polylog-slack hypotheses of~\cite{CRTY23}. The new algorithms
refute it for $C<1/2$, and for $C\ge1/2$ it states that they are optimal up to polylogarithmic factors in the
exponent.

\begin{headline}[Accuracy; \cref{thm:erm,cor:ermlen,thm:agnostic,thm:expmech,thm:constacc,cor:satlen,thm:accbarrier}]\label{thm:B}
Let $\cH$ be a $\kappa$-local class with $N$-bit descriptions and VC dimension $d$.
\begin{enumerate}[label=(\arabic*)]
\item Exact ERM, the error profile and the exponential mechanism on a sample of size $m\ge\max\{\kappa,2\}$
take time $\poly(N)\cdot2^{O(\kappa m/\sqrt{\log m})}$. For literal disjunctions on $3$-sparse data,
consistency on $m$ examples needs time $2^{m/(\log m)^{C+o(1)}}$ under $\lenETH{C}$.
\item Proper agnostic learning takes time $\poly(N)\cdot2^{O(\kappa d/(\eps^2\sqrt{\log(2d/\eps)})+\kappa^2)}$ for
constant confidence. At a small constant accuracy $\eps_0$, proper learning of literal disjunctions on
$3$-sparse data, realizable or agnostic, needs time $2^{N/(\log N)^{C+O(1)}}$ under $\lenETH{C}$. So at
constant accuracy, proper learning of constant-local classes is SAT parameterized by formula length, up
to polylogarithmic factors in the exponent.
\item Under the Max-3-SAT Hypothesis, proper agnostic learning of literal disjunctions on $3$-sparse
data to accuracy $1/(8N^3)$ needs time $2^{(1-o(1))N}$.
\end{enumerate}
\end{headline}

With the quasi-linear PCPs of Dinur and of Ben-Sasson and Sudan~\cite{Din07,BS08}, $\lenETH{C}$ replaces
Gap-ETH for gap reductions of quasi-linear size, at a polylogarithmic loss in the exponent
(\cref{cor:gapsat}). At inverse-polynomial accuracy, more data makes exact ERM harder: it is
subexponential on samples of size $o(N\sqrt{\log N})$ and needs time $2^{(1-o(1))N}$ on samples of size
$\Theta(N^3)$.

\paragraph{Transition 3: treewidth.}
Exact inference in graphical models is \#SAT parameterized by the length of the model, and the textbook
algorithms take time exponential in the treewidth.

\begin{headline}[Treewidth; \cref{thm:inference,cor:separation,cor:inflen,thm:inflower,cor:twtransition}]\label{thm:C}
Consider Boolean graphical models of bounded degree and arity with small nonnegative integer weights.
\begin{enumerate}[label=(\arabic*)]
\item On $n$ variables, the partition function, all marginals, and a minimum-energy assignment can be
computed exactly in time $2^{O(n/\sqrt{\log n})}$. On bounded-degree expanders, every elimination order and
every structured DNNF needs time or size $2^{\Omega(n)}$. Under $\lenETH{C}$, deciding whether the partition
function is positive needs time $2^{\tw/(\log\tw)^{C+o(1)}}\poly(n)$.
\item Under \#CNF-SETH, for every $\gamma>0$, no algorithm computes partition functions in time
$2^{(1-\gamma)\tw}\poly(n)$, already on models with $n\le\tw^{O(1)}$ variables.
\end{enumerate}
\end{headline}

The treewidth-based algorithms take time $2^{\Theta(\tw)}$. So they are not optimal when the model has
$n=O(\tw)$ variables, but they are optimal again when $n$ may be polynomially larger than $\tw$.
The preprint~\cite{Cla26} already notes that its algorithm beats every fixed tree of cuts on expanders;
the inference statements and both lower bounds are new. The ETH-based bound of~\cite{KB09,KBG10} has lost
its proof. Part (1) puts a bound of the form $2^{\tw/\polylog\tw}$ on the surviving hypothesis $\lenETH{C}$,
and the qualitative statement that inference is not polynomial in the treewidth rests on NP not having
polynomial-size circuits~\cite{CSH08,CC16}.

\paragraph{By-products for fine-grained complexity.}
Three results do not concern learning.
\begin{itemize}
\item Exact Max-SAT with $cn$ clauses takes time $2^{O((1+c)n/\sqrt{\log n})}$, so the Sparse Max-SAT
Hypotheses of Alman and Vassilevska Williams~\cite{AVW20} are false (\cref{cor:sparsemaxsat}). This also
follows from~\cite[Theorem~1.1]{OAI26} with a threshold circuit; the error profile gives in addition the
whole distribution of the number of violated clauses.
\item Under CNF-SETH, a \#$k$-SAT algorithm with exponent $k^\mu n/(\log n)^\nu$ needs $\mu\ge\nu$
(\cref{cor:kdep}). A better rate must come with a worse dependence on $k$.
\item CNF-SAT with linearly many clauses of arbitrary width is subexponential (\cref{prop:sparsecnf}). So
the hard instances of CNF-SETH have superlinearly many clauses, and the hardness of low-dimensional
Orthogonal Vectors no longer follows from a hypothesis about SAT.
\end{itemize}

\paragraph{What survives.}
\Cref{sec:ledger} takes stock of the conditional lower bounds of learning theory. Bounds stated with
polynomial slack, such as the hardness of computing the VC dimension~\cite{MR17}, survive under
Almost-ETH~\cite{Man26}, and so under $\lenETH{C}$. Bounds from near-linear reductions survive under
$\lenETH{C}$ with a polylogarithmic loss in the exponent. Bounds whose exponent is only $\Theta(\log\log
N)$, such as those for proper learning of decision trees~\cite{KST23soda} and for partial MCSP~\cite{Ila20},
keep almost nothing. Bounds that rest on CNF-SETH or on unweighted $k$-Clique survive verbatim. Among them is the
$n^{k-o(1)}$ bound for juntas, the canonical non-local class. The quadratic SETH-based bounds for attention
and kernel density estimation are not contradicted, but they now rest on the low-dimensional OV
hypothesis alone. Two bounds outside the ETH family have also lost their proofs. The bound for training one ReLU~\cite{GKMR21} rests on a
hypothesis about Densest $k$-Subgraph on bounded-degree graphs, which is false by a two-counter form of our engine
(\cref{prop:dks}). The bound for the Viterbi algorithm~\cite{BT17} rests on APSP and Max-Weight $k$-Clique, which
were refuted in the same month by a different method~\cite{AVW26}. The next obstacle is permutations. On difference vectors $e_i-e_j$, ERM for real-valued
halfspaces is weighted Feedback Arc Set (\cref{prop:fas}), and the new algorithms do not reach it.

\paragraph{What is new.}
The two preprints~\cite{OAI26,Cla26} contain no statement about learning. \Cref{lem:vscnf} is the encoding
of~\cite[Corollary~C.2]{OAI26}, and the upper bound for counting at constant locality is that corollary.
Everything else is new: the locality principle with bounds uniform in $\kappa$, the equivalence with
$\kappa$-SAT and the hardness at logarithmic locality, the error-profile algorithms for ERM, agnostic and
private learning, the lower bounds at constant and inverse-polynomial accuracy, the results on inference,
the by-products above, the $2$-adic two-counter lemma with the refutation of the hypothesis behind the
single-ReLU bound, and the ledger.

\subsection{Techniques}\label{sec:techniques}

\paragraph{Version spaces as CNFs.}
Each example excludes at most $2^\kappa$ patterns of its $\kappa$ relevant bits. So the version space is the
solution set of a $\kappa$-CNF with at most $m2^\kappa$ clauses (\cref{lem:vscnf}). The algorithm of~\cite{Cla26}
counts its solutions in time $2^{O(\kappa^2N\log\log N/\sqrt{\log N})}$ independently of $m$, and sampling,
halving and learning follow by self-reducibility. For the converse, a padding gadget turns a clause into a
sparse example. Its inner product with a sign vector is $2t-2$, where $t$ is the number of true literals
(\cref{lem:gadget}).

\paragraph{The error profile as one contraction.}
Agnostic learning needs the number of hypotheses with exactly $j$ errors for every $j$. An example
contributes the factor $1$ when it is fit and $V$ when it is not, and the contraction theorem
of~\cite{OAI26} over $(\Z/2^P\Z)[V]/(V^\ell)$ computes the product sum. Three choices make it exact. We
restrict to the $\kappa m$ description bits that the sample reads. We turn the factor graph into a
bipartite Boolean tensor network of degree $\max\{\kappa,3\}$ (\cref{lem:fg2tn}). And we choose the
precision $P$ and the truncation order $\ell$ so that no coefficient is lost. The cost depends on the total
size $\kappa m$ of the sample instead of $\kappa^2N$, which gives sample-sensitive learning, the exponential
mechanism, and exact sparse Max-CSP.

\paragraph{Lower bounds that control variables, length and accuracy.}
For consistency, a quantitative form of Schuler's width reduction~\cite{Sch05,CIP06} shows that, under
CNF-SETH, $k$-SAT with $k=K\log n$ needs time $2^{(1-\gamma)n}$, with solution counts preserved
(\cref{lem:widthred}). For constant accuracy, a quasi-linear PCP turns a CNF of length $L$ into an $\LD_3$
sample in dimension $L\polylog L$, with perfect completeness and a constant gap (\cref{lem:pcp2ld}). For
inference, OR-chains with copied variables turn any CNF into a degree-$3$ factor graph whose pathwidth is at
most the number of variables plus $2$ (\cref{lem:chain}).

\subsection{Organization}\label{sec:organization}

\Cref{sec:prelim} fixes the model, imports the new algorithms, builds the engine of all our algorithms,
and states the surviving hypotheses. \Cref{sec:locality,sec:accuracy,sec:treewidth} prove the three
transitions. \Cref{sec:ledger} takes stock of the conditional lower bounds of learning theory.
\Cref{sec:related} discusses related work, and \cref{sec:outlook} isolates the permutation obstacle and
lists open problems. The main text gives a proof sketch for each result. \Cref{app:roadmap} explains the
appendix, which contains all full proofs in a structured form.

\paragraph{AI disclosure.}
This paper was written with Claude Opus~5.5 (Anthropic), working as an agent in Claude Code. The author
posed the question and directed the presentation. Claude chose the results, proved them, wrote the text and
drew the figures. Separate Claude agents searched the literature, audited the proofs and reviewed the paper
as referees, and the paper was revised to address their findings. The gadgets and reductions were tested by
brute force on small random instances, and the asymptotic estimates were checked symbolically and in exact
arithmetic. The author is responsible for the content.

\section{Preliminaries}\label{sec:prelim}

This section fixes the model, states the new algorithms, builds the computational engine that
the rest of the paper uses, and lists the hypotheses that survive.

\subsection{Notation and the learning model}\label{sec:model}

We write $\log$ for $\log_2$ and $[n]$ for $\{1,\dots,n\}$. For $w\in\{0,1\}^N$ and $R\subseteq[N]$,
the string $w|_R$ is the restriction of $w$ to $R$. A \emph{clause} is a nonempty set of literals, and
its \emph{width} is its size. A \emph{CNF} is a finite set of clauses, and a \emph{$k$-CNF} has only
clauses of width at most $k$. The \emph{length} $L$ of a CNF is its number of literal occurrences,
$L=\sum_C|C|$. For a CNF $F$ on declared variables $z_1,\dots,z_n$, the number $\#F$ counts the
satisfying assignments in $\{0,1\}^n$, and $\SAT(F)$ is the set of these assignments. We measure time
in the word-RAM model, and ``polynomial'' means polynomial in the input length.

A \emph{sample} is a sequence $S=((x_1,y_1),\dots,(x_m,y_m))$ of labeled examples. For a class
$\cH=\{h_w:w\in\{0,1\}^N\}$, the \emph{version space} of $S$ is
$\VS(S)=\{w:h_w(x_i)=y_i\text{ for all }i\}$, and the \emph{empirical error} of $w$ is
$\err_S(w)=|\{i:h_w(x_i)\ne y_i\}|/m$. The \emph{error profile} of $S$ is the generating polynomial of
the error counts,
\[
E_S(V)=\sum_{w\in\{0,1\}^N}V^{\,m\cdot\err_S(w)}=\sum_{j=0}^{m}c_jV^j ,
\]
so the coefficient $c_j$ is the number of descriptions that misclassify exactly $j$ examples. For a
distribution $\cD$ on labeled examples, $\err_\cD(w)=\Pr_{(x,y)\sim\cD}[h_w(x)\ne y]$ and
$\opt=\min_w\err_\cD(w)$. A \emph{proper} learner outputs a description $w$. It is an
\emph{$(\eps,\delta)$-agnostic learner} if $\err_\cD(w)\le\opt+\eps$ with probability at least
$1-\delta$, and an \emph{$(\eps,\delta)$-PAC learner} if this holds whenever $\opt=0$. We use three
standard sample sizes.

\begin{fact}[Sample sizes; see~\cite{BEHW87,BEHW89,SSBD14}]\label[fact]{fact:samples}
Let $\cH$ have description length $N$ and VC dimension $d\ge1$. There are absolute constants
$C_0,C_B\ge1$ such that the following hold with probability at least $1-\delta$ over a sample of $m$
independent examples from $\cD$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Occam.} If $\opt=0$ and $m\ge\mOcc:=(N\ln2+\ln(1/\delta))/\eps$, then every
$w\in\VS(S)$ has $\err_\cD(w)\le\eps$.
\item \emph{Realizable VC bound.} If $\opt=0$ and $m\ge\mVC:=C_B(d\log(2/\eps)+\log(2/\delta))/\eps$,
then every $w\in\VS(S)$ has $\err_\cD(w)\le\eps$.
\item \emph{Uniform convergence.} If $m\ge\mUC:=C_0(d+\ln(1/\delta))/\eps^2$, then every $w$ has
$|\err_S(w)-\err_\cD(w)|\le\eps/2$. Thus every minimizer of $\err_S$ is $\eps$-optimal.
\end{enumerate}
\end{fact}

\subsection{Local hypothesis classes}\label{sec:local}

\begin{definition}[Local class]\label[definition]{def:local}
Let $N,\kappa\ge1$. A \emph{$\kappa$-local class} $\cH$ on a domain $\cX$ assigns to every $x\in\cX$ a
set $R(x)\subseteq[N]$ with $|R(x)|\le\kappa$ and a predicate $f_x:\{0,1\}^{R(x)}\to\{0,1\}$, both
computable in time polynomial in $N$ and the length of $x$. A \emph{description} $w\in\{0,1\}^N$ defines
the hypothesis $h_w(x)=f_x(w|_{R(x)})$, and $\cH=\{h_w:w\in\{0,1\}^N\}$. We call $N$ the
\emph{description length} and $\kappa$ the \emph{locality}.
\end{definition}

Because $|\cH|\le2^N$, the VC dimension of a class with description length $N$ is at most $N$. The
following classes are local on sparse data. In each of them, $R(x)$ is determined by the support of
$x$, and a sign vector $\sigma\in\{\pm1\}^n$ is described by the bits $w_i=(1+\sigma_i)/2$.

\begin{example}[Models on sparse data]\label[example]{ex:local}
Let $\cX_k=\{x\in\{-1,0,1\}^n:|\supp(x)|\le k\}$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Literal disjunctions} $\LD_k$ on $\cX_k$: $h_\sigma(x)=1$ if and only if $x_i=\sigma_i$ for
some $i\in\supp(x)$. Here $N=n$ and $\kappa=k$. A sample of positive examples is a $k$-CNF: the example
$x$ is the clause $\bigvee_{i\in\supp(x)}(\sigma_i=x_i)$.
\item \emph{Binarized perceptrons} $\BP_k$ on $\cX_k$: $h_\sigma(x)=\ind[\langle\sigma,x\rangle\ge0]$.
Here $N=n$ and $\kappa=k$.
\item \emph{$b$-bit linear threshold models} on $k$-sparse integer data, with weights in
$\{-2^{b-1},\dots,2^{b-1}-1\}$ and a fixed threshold. Here $N=bn$ and $\kappa=bk$.
\item \emph{Quantized embedding models.} Each token of a vocabulary $[n]$ has an embedding in
$\{0,1\}^b$. An input is a sequence of at most $k$ tokens, and the output is a fixed polynomial-time
function of their embeddings. Here $N=bn$ and $\kappa=bk$. Factorization machines with binary factors
are a special case.
\item \emph{Sparse parities}: $h_w(x)=\langle w,x\rangle\bmod 2$ on $\{x\in\{0,1\}^n:|x|\le k\}$. Here
$N=n$ and $\kappa=k$.
\item \emph{Two-layer binarized networks} with $r$ hidden units on $\cX_k$:
$h(x)=\ind[\sum_{j\le r}a_j\,\mathrm{sgn}(\langle u_j,x\rangle)\ge0]$ with $u_j\in\{\pm1\}^n$,
$a\in\{\pm1\}^r$ and $\mathrm{sgn}(0)=1$. Here $N=rn+r$ and $\kappa=rk+r$.
\end{enumerate}
\end{example}

\subsection{The new algorithms}\label{sec:imported}

We use the two refutations of ETH only through the following three statements. The first counts the
solutions of $k$-CNFs for every $k$. The second does so in polynomial space. The third contracts
sparse tensor networks over a truncated polynomial ring.

\begin{fact}[{\cite[Main Theorem and Corollary~11]{Cla26}}]\label[fact]{fact:claude}
There are an absolute constant $C_1$ and a deterministic algorithm with the following property. Given
a $k$-CNF, for any $k\ge1$, with $M\ge2$ clauses in which $n\ge4$ variables occur, the algorithm
computes the number of satisfying assignments of these $n$ variables in time at most
\[
\min\Bigl\{2^{C_1kM/\sqrt{\log M}},\ 2^{C_1k^2n\log\log n/\sqrt{\log n}}\Bigr\}.
\]
\end{fact}

\begin{fact}[{\cite[Theorem~1.1]{OAI26}}]\label[fact]{fact:oai}
For each fixed $k\ge2$ there is a deterministic algorithm that, given a $k$-CNF $F$ on $n\ge20$
declared variables with $M$ clauses, computes $\#F$ in $(n+M)^{O_k(1)}2^{O_k(n\log\log n/\sqrt{\log
n})}$ bit operations and $(n+M)^{O_k(1)}$ bits of space.
\end{fact}

A \emph{Boolean tensor network} is a bipartite multigraph $G$ in which every edge carries one bit.
Every vertex $v$ has an ordered list $\partial v$ of incident edges and a \emph{tensor} $\psi_v$, which
assigns a ring element to each Boolean assignment of $\partial v$. The \emph{contraction} of $G$ is
$\sum_{x\in\{0,1\}^{E(G)}}\prod_v\psi_v(x|_{\partial v})$. For integers $P,\ell\ge1$ let
\[
\Ring_{P,\ell}=(\Z/2^{P}\Z)[V]/(V^{\ell}).
\]

\begin{fact}[{\cite[Theorem~D.1]{OAI26}}, specialized]\label[fact]{fact:contract}
For every polynomial $p$ there is a constant $c_p$ with the following property. Let $s\ge2$, and let
$G$ be a bipartite Boolean tensor network with at most $s$ edges, at most $s$ vertices, maximum degree
at most $\lceil s^{9/10}\rceil$, and tensor entries in $\Ring_{P,\ell}$ with $P,\ell\le s$. Let $|G|$
be the bit length of the description of $G$, and suppose that each entry can be computed from it in
time $p(s+|G|)$. Then the contraction of $G$ can be computed deterministically in
$(s+|G|)^{c_p}\cdot2^{c_p s/\sqrt{\log s}}$ bit operations and $(s+|G|)^{c_p}$ bits of space.
\end{fact}

Theorem~D.1 of~\cite{OAI26} allows $O(s)$ edges, polynomially many vertices and more expensive
entries; we use only the special case above. The bound of \cref{fact:claude} is checked in
Lean~\cite{Cla26}. The Lean formalization of~\cite{OAI26} certifies Theorem~1.1 with the weaker rate
$(\log\log n)^2/\sqrt{\log n}$ and does not cover Theorem~D.1~\cite{OAI26lean}. Every result in this paper
that uses these statements holds verbatim with any improved rate. If \#$k$-SAT on $n$ variables takes time $2^{\rho(k,n)\,n}$, then
every exponent $\kappa^2N\log\log N/\sqrt{\log N}$ below becomes $\rho(\kappa,N)\,N$. The same holds for
the rate $1/\sqrt{\log s}$ of \cref{fact:contract}.

\subsection{The engine: sparse sum-products and error profiles}\label{sec:engine}

A \emph{factor graph} $\Phi$ over a commutative ring $\Ring$ consists of $n$ Boolean variables and a
finite family $\cF$ of \emph{factors}. Each factor $f$ has a \emph{scope} $I_f\subseteq[n]$ and a
\emph{table} $\psi_f:\{0,1\}^{I_f}\to\Ring$. The \emph{partition function} of $\Phi$ is
\[
Z(\Phi)=\sum_{x\in\{0,1\}^n}\ \prod_{f\in\cF}\psi_f(x|_{I_f}).
\]
The \emph{arity} of $\Phi$ is $\max_f|I_f|$, its \emph{size} is $\|\Phi\|=\sum_f|I_f|$, and the
\emph{degree} of a variable is the number of scopes that contain it. We write $|\Phi|$ for the bit length of
the description of $\Phi$. The next theorem is the engine of
all our algorithms. It turns \cref{fact:contract} into a statement about factor graphs.

\begin{restatable}[Sparse sum-product]{theorem}{thmsumproduct}\label{thm:sumproduct}
Let $\Phi$ be a factor graph over $\Ring_{P,\ell}$ of arity at most $a$, whose table entries can be
computed in polynomial time. Let $s$ be an integer with $s\ge\max\{4\|\Phi\|,P,\ell,2\}$ and
$a\le s^{9/10}$. Then $Z(\Phi)$ can be computed deterministically in time
$\poly(s+|\Phi|)\cdot2^{O(s/\sqrt{\log s})}$ and space $\poly(s+|\Phi|)$. The constants depend only on
the polynomial that bounds the time to evaluate one table entry.
\end{restatable}

\begin{proof}[Proof sketch]
Factors with empty scope are constants, and we multiply them in at the end. Every other factor
becomes a vertex of a tensor network. Every variable becomes a tree of equality tensors of degree at
most~$3$, whose leaves are the occurrences of the variable. A subdivision of every edge makes the network
bipartite. The result has at most $4\|\Phi\|$ edges and vertices, maximum degree $\max\{a,3\}$, and the
same contraction up to a factor~$2$ for each variable in no scope. \Cref{fact:contract} then applies.
\Cref{app:engine} gives the details.
\end{proof}

We use two rings. In the \emph{counting ring} $\Ring_{P,1}=\Z/2^P\Z$, a partition function whose value
is a nonnegative integer below $2^P$ is computed exactly. In the \emph{profile ring} $\Ring_{P,\ell}$,
tables with entries in $\{1,V\}$ make $Z(\Phi)$ a generating function. If $\ell$ exceeds the number of
factors, the coefficient of $V^j$ counts the assignments that pick the entry $V$ in exactly $j$
factors. Theorem~D.1 of~\cite{OAI26} allows truncation orders $\ell>1$, and its proof uses them. With
entries in $\{1,V\}$, a truncation order larger than the number of factors records every value of a
sparse objective at once, and this turns counting into optimization. Counting assignments by their
weight goes back to Williams' algorithm for Max-2-CSP~\cite{Wil05}. The first use is the error profile of a
sample.

\begin{restatable}[Exact error profiles]{lemma}{lemprofile}\label[lemma]{lem:profile}
Let $\cH$ be $\kappa$-local with description length $N$, let $S$ be a sample of size $m$, and let
$s=\max\{4\kappa m,\,m+1,\,\kappa^2\}$. The error profile $E_S$ can be computed exactly and
deterministically in time $\poly(N,m)\cdot2^{O(s/\sqrt{\log s})}$. The same holds for the error profile
of the descriptions that extend any given partial assignment.
\end{restatable}

\begin{proof}[Proof sketch]
Only the set $R(S)=\bigcup_iR(x_i)$ of description bits matters, and $|R(S)|\le\kappa m$. Build a factor
graph on the variables $R(S)$ over $\Ring_{P,\ell}$ with $P=|R(S)|+1$ and $\ell=m+1$. Example $i$
becomes a factor with scope $R(x_i)$ and with table $1$ where $f_{x_i}$ agrees with $y_i$ and $V$ where it
does not. An assignment with $j$ errors contributes $V^j$, and $j\le m<\ell$, so nothing is truncated.
No coefficient exceeds $2^{|R(S)|}<2^P$. So the partition function is the profile of the restricted
descriptions, and $E_S$ is $2^{N-|R(S)|}$ times it. \Cref{thm:sumproduct} applies with this $s$
(\cref{app:engine}).
\end{proof}

\subsection{Hypotheses that survive}\label{sec:hyp}

The new algorithms need bounded clause width, or linear total size. The hypotheses below concern
the opposite regime, and the new algorithms do not contradict
\cref{hyp:cnfseth,hyp:sharpcnfseth,hyp:cnfeth,hyp:maxsat}. \Cref{cor:sparsemaxsat} refutes
\cref{hyp:sparsemaxsat}, and \cref{hyp:leneth} is false for $C<1/2$ and open for $C\ge1/2$. We state all
hypotheses for randomized algorithms with error probability at most $1/3$.

\begin{hypothesis}[CNF-SETH]\label[hypothesis]{hyp:cnfseth}
For every $\gamma>0$ there is $c>0$ such that satisfiability of CNF formulas with $n$ variables and at
most $n^c$ clauses, of arbitrary width, cannot be decided in time $O(2^{(1-\gamma)n})$.
\end{hypothesis}

\begin{hypothesis}[\#CNF-SETH]\label[hypothesis]{hyp:sharpcnfseth}
The same statement for computing the number of satisfying assignments.
\end{hypothesis}

\begin{hypothesis}[CNF-ETH]\label[hypothesis]{hyp:cnfeth}
There are $c,\rho>0$ such that satisfiability of CNF formulas with $n$ variables and at most $n^c$
clauses cannot be decided in time $O(2^{\rho n})$.
\end{hypothesis}

\Cref{hyp:cnfseth} implies the form ``no algorithm runs in time $2^{(1-\gamma)n}\poly(M)$'' considered
in~\cite{CDL+16} for instances with $M$ clauses. Indeed, an algorithm of that form runs in time
$O(2^{(1-\gamma/2)n})$ whenever $M\le n^c$. The converse implication is open, because the hard instances of
the latter form might need superpolynomially many clauses. We need the polynomial bound, because the
width reduction of \cref{lem:widthred} branches on clauses. Cygan et al.~\cite{CDL+16} already noted that
SETH could fail while CNF-SAT stays hard; the refutation of ETH realizes the first half of this scenario.
All three hypotheses are monotone in $c$, so we may assume $c\ge1$. \Cref{hyp:cnfseth} implies
\cref{hyp:sharpcnfseth}, because counting decides satisfiability, and it implies \cref{hyp:cnfeth} with
$\rho=1/2$.

\begin{hypothesis}[Max-3-SAT Hypothesis; randomized form of~{\cite[Hypothesis~2.2]{LVWW18}}]\label[hypothesis]{hyp:maxsat}
For every $\gamma>0$, the maximum number of simultaneously satisfiable clauses of a $3$-CNF on $n$
variables cannot be computed in time $O(2^{(1-\gamma)n})$.
\end{hypothesis}

\begin{hypothesis}[Sparse Max-SAT Hypotheses~{\cite[Hypotheses~3 and~4]{AVW20}}]\label[hypothesis]{hyp:sparsemaxsat}
For every $\gamma>0$ there is $c>0$ such that Max-3-SAT on $n$ variables and $cn$ clauses cannot be
solved in time $O(2^{(1-\gamma)n})$. For every $\gamma>0$ there is $c>0$ such that Max-2-SAT on $n$
variables and $cn$ clauses cannot be solved in time $O(2^{(\omega/3-\gamma)n})$, where $\omega$ is the
exponent of matrix multiplication.
\end{hypothesis}

A $3$-CNF on $n$ variables has fewer than $8n^3$ clauses, so \cref{hyp:maxsat} concerns instances of
polynomial size. Bringmann, Cassis, Fischer and K\"unnemann~\cite{BCFK22} base their fine-grained
approximability classification on the Max-3-SAT hypotheses. The last hypothesis measures satisfiability
by formula length, at the rate that the new algorithms make natural.

\begin{hypothesis}[Length form of ETH at rate $C$]\label[hypothesis]{hyp:leneth}
For $C>0$, the hypothesis $\lenETH{C}$ states that no randomized algorithm with error probability at
most $1/3$ decides satisfiability of every CNF formula of length $L$ in time $2^{L/(\log L)^C}$, for all
sufficiently large $L$.
\end{hypothesis}

A CNF of length $L$ becomes an equisatisfiable $3$-CNF with at most $2L$ variables and at most $L$
clauses when we split long clauses with fresh variables. \Cref{fact:claude} decides it in time
$2^{3C_1L/\sqrt{\log L}}$. So $\lenETH{C}$ is false for $C<1/2$ and open for $C\ge1/2$. It states that the
new algorithms are optimal up to polylogarithmic factors in the exponent. Before 2026, the fastest
algorithms for SAT parameterized by length ran in time $2^{cL}$ with $c\approx0.089$~\cite{Hir00,Wah05,CL09,PX23},
and ETH made $2^{\Omega(L)}$ the truth. The form of the hypothesis is not new. Stearns and Hunt~\cite{SH90}
measured SAT by the length of the instance. Chen, Rothblum, Tell and Yogev~\cite{CRTY23} studied the
hypothesis that 3-SAT has no randomized algorithm that runs in time $2^{n/\polylog n}$ in the input
length $n$. The hypothesis $\lenETH{C}$ is the instance of this form with an explicit rate, calibrated so that
the new algorithms refute it exactly for $C<1/2$.

\section{The locality transition}\label{sec:locality}

This section proves the first transition. Consistency for $\kappa$-local classes is $\kappa$-SAT. So it
is subexponential for slowly growing $\kappa$, and as hard as CNF-SAT at $\kappa=\Theta(\log N)$.
Throughout, $\cH$ is a $\kappa$-local class with description length $N$. Let $g(n)=n\log\log
n/\sqrt{\log n}$ for $n\ge16$ and $g(n)=1$ for $n<16$, which is nondecreasing, and let
\[
T_\kappa(N)=\min\bigl\{2^N,\ 2^{C_1\kappa^2g(N)}\bigr\}
\]
with $C_1$ from \cref{fact:claude}.

\subsection{Version spaces are \texorpdfstring{$\kappa$}{kappa}-CNFs}\label{sec:vscnf}

\begin{lemma}[Version spaces are $\kappa$-CNFs]\label[lemma]{lem:vscnf}
Given a sample $S$ of size $m$, one can compute in time $\poly(N,m)\cdot2^\kappa$ a $\kappa$-CNF
$\Gamma_S$ on the variables $w_1,\dots,w_N$ with at most $m2^\kappa$ clauses such that
$\VS(S)=\SAT(\Gamma_S)$.
\end{lemma}

\begin{proof}
An example $(x,y)$ rules out exactly the patterns $\alpha\in\{0,1\}^{R(x)}$ with $f_x(\alpha)\ne y$. For
each such pattern, let $C_{x,\alpha}$ be the clause on $\{w_i:i\in R(x)\}$ that is false exactly when
$w|_{R(x)}=\alpha$. Let $\Gamma_S$ be the set of all clauses $C_{x_i,\alpha}$. Then $w$ satisfies $\Gamma_S$ if
and only if $f_{x_i}(w|_{R(x_i)})=y_i$ for every $i$. Each clause has width at most $\kappa$, and
$\Gamma_S$ takes $m2^\kappa$ evaluations of predicates. The only exception is an example with
$R(x)=\emptyset$ whose constant predicate disagrees with its label. Then $\VS(S)=\emptyset$, and we
output the unsatisfiable CNF $\{(w_1),(\neg w_1)\}$.
\end{proof}

The sample defines the map $w\mapsto(h_w(x_i))_{i\le m}$. Each output bit of this map reads at most
$\kappa$ input bits, and the version space is the preimage of the label vector. \Cref{lem:vscnf} is the
encoding that~\cite[Corollary~C.2]{OAI26} uses to count, find and sample preimages of maps with constant
output locality. For constant $\kappa$, parts~\ref{it:count}--\ref{it:pac} of the next theorem are these
statements in learning terms.

\subsection{The realizable transfer theorem}\label{sec:realizable}

\begin{restatable}[Realizable transfer]{theorem}{thmrealizable}\label{thm:realizable}
Let $\cH$ be $\kappa$-local with description length $N$, and let $S$ be a sample of size $m$.
\begin{enumerate}[label=(\alph*)]
\item\label{it:count} \emph{Counting.} The number $|\VS(S)|$ can be computed deterministically in time
$\poly(N,m)\cdot2^\kappa\cdot T_\kappa(N)$.
\item\label{it:sample} \emph{Sampling.} If $\VS(S)\ne\emptyset$, a uniformly random element of $\VS(S)$
can be generated exactly in the same time, given uniform random integers in $\{0,\dots,M-1\}$ at cost
$\poly(\log M)$. With fair coins only, the same bound holds for the expected time of a Las Vegas
algorithm.
\item\label{it:pac} \emph{Proper PAC learning.} For all $\eps,\delta\in(0,1)$, the class $\cH$ is
properly $(\eps,\delta)$-PAC learnable from $\lceil\mOcc\rceil$ examples by an algorithm that is
deterministic after sampling and runs in the same time.
\item\label{it:halving} \emph{Online learning.} In the realizable mistake-bound model, the halving
algorithm makes at most $N$ mistakes, and round $t$ takes time $\poly(N,t)\cdot2^\kappa\cdot
T_\kappa(N)$.
\end{enumerate}
All four run in time $\poly(N,m)\cdot2^{o(N)}$ when $\kappa=o((\log N)^{1/4}/\sqrt{\log\log N})$.
\end{restatable}

\begin{proof}[Proof sketch]
\Cref{lem:vscnf} turns the version space into a $\kappa$-CNF. \Cref{fact:claude} counts its solutions in
time $2^{C_1\kappa^2g(N)}$ independently of the number of clauses, and brute force gives the bound $2^N$.
Sampling follows from counting by self-reducibility~\cite{JVV86}: fix the bits one at a time, each
with probability proportional to the number of solutions that extend the choice. Learning follows from
the Occam bound, and halving from counting the two possible version spaces. \Cref{app:locality} gives
the details.
\end{proof}

The threshold $(\log N)^{1/4}/\sqrt{\log\log N}$ is the range in which the bound of~\cite{Cla26} is
subexponential~\cite[Appendix~D]{Cla26}. The bound is uniform in $\kappa$ because its constant does not
depend on $k$.

Counting the version space is the computational core of several classical learners. These include the
halving algorithm~\cite{BF72,Lit88} and query-by-committee~\cite{SOS92,FSST97}, which needs samples from the
version space. They also include the Gibbs algorithm, which predicts with a uniformly random consistent
hypothesis.
Part~\ref{it:count} also gives the Bayes-optimal prediction under the uniform prior, which is the halving
prediction. For local classes all of these become subexponential. For constant $\kappa\ge2$,
\cref{fact:oai} gives the same conclusions in polynomial space, with $2^{O_\kappa(N\log\log
N/\sqrt{\log N})}$ in place of $T_\kappa(N)$.

Approximate counting suffices for halving~\cite{GRS93}, and hit-and-run sampling makes query-by-committee
efficient on convex version spaces~\cite{GNT05}. For local classes, approximation does not help: any
approximate count decides whether the version space is empty, which is $\kappa$-SAT by
\cref{thm:equivalence}; see also~\cite{HMP04}. So \cref{thm:realizable} is optimal up to the rate of SAT.
Gibbs learning of binary perceptrons is a classical model of statistical physics~\cite{Gyo90,SST92}, in
which the data are random and dense. When there are few examples per weight, efficient algorithms exist
there~\cite{ALS22}. SAT and \#SAT
encodings of binarized networks also serve to verify them, by counting inputs rather than
weights~\cite{NKR+18,BSS+19}, and to train them exactly~\cite{TIC+19}.

\subsection{Learning is equivalent to bounded-width SAT}\label{sec:equivalence}

The transfer theorem is tight in a strong sense: proper learning of local classes is fine-grained
equivalent to bounded-width SAT. \Cref{lem:vscnf} gives one direction. A padding gadget gives the
other.

\begin{restatable}[Perceptron gadget]{lemma}{lemgadget}\label[lemma]{lem:gadget}
Let $k\ge1$ and $p=\max\{1,k-2\}$. Given a $k$-CNF $F$ on $z_1,\dots,z_N$ with $M$ clauses, none of them
tautological, one can compute in polynomial time a sample $S_F$ of $M+p$ examples in $\{-1,0,1\}^{N+p}$,
all labeled $1$ and each with support of size at most $\max\{2k-2,2\}$, with the following property. A
sign vector $\sigma$ is consistent with $S_F$ as a binarized perceptron if and only if
$\sigma_{N+1}=\dots=\sigma_{N+p}=1$ and the assignment $z_i=\ind[\sigma_i=1]$ satisfies $F$. In particular,
$|\VS_{\BP}(S_F)|=\#F$.
\end{restatable}

The smallest case shows how the gadget works. Take $k=3$ and the clause $C=z_1\vee\neg z_2\vee z_3$.
There is one padding coordinate, and the example of $C$ is $x_C=e_1-e_2+e_3+e_{N+1}$. A pinning example
$e_{N+1}$ forces $\sigma_{N+1}=1$. Then $\langle\sigma,x_C\rangle=2t-2$, where $t$ is the number of literals
of $C$ that the assignment makes true. So $x_C$ is classified positive exactly when $C$ is satisfied. In
general, a clause of width $r\ge2$ uses $r-2$ padding coordinates with entry $+1$, a unit clause uses one
padding coordinate with entry $-1$, and the same identity holds (\cref{app:locality}).

\begin{restatable}[Locality equivalence]{theorem}{thmequivalence}\label{thm:equivalence}
Let $\kappa,k\ge1$, and let $T$ and $T'$ be nondecreasing time bounds.
\begin{enumerate}[label=(\roman*)]
\item If \#$\kappa$-SAT on $n$ variables with $M$ clauses can be solved in time $T(n,M)$, then for every
$\kappa$-local class the version space of a sample of size $m$ can be counted in time
$T(N,m2^\kappa)+\poly(N,m)\cdot2^\kappa$.
\item If version spaces of $\BP_{2k}$ samples of size $m$ in dimension $n$ can be counted
(respectively, decided nonempty) in time $T'(n,m)$, then \#$k$-SAT (respectively, $k$-SAT) on $N$
variables with $M$ clauses can be solved in time $T'(N+k,M+k)+\poly(N,M)$.
\item If $\BP_{2k}$ in dimension $n$ has a proper $(\eps,1/3)$-PAC learner that runs in time
$T'(n,1/\eps)$, then $k$-SAT on $N$ variables with $M$ clauses has a randomized algorithm with
one-sided error that runs in time $T'(N+k,\,2(M+k))\cdot\poly(N,M)$.
\end{enumerate}
\end{restatable}

\begin{proof}[Proof sketch]
Part (i) is \cref{lem:vscnf}. For (ii), delete tautological clauses and apply \cref{lem:gadget}. For
(iii), run the learner on the uniform distribution over the $M+p$ examples of $S_F$ with accuracy
$\eps=1/(2(M+k))$. All errors are multiples of $1/(M+p)>\eps$, so an $\eps$-accurate output is consistent
with every example and encodes a satisfying assignment, which we check (\cref{app:locality}).
\end{proof}

Up to a factor $2$ in the locality and an additive $k$ in the dimension, the exponential-time
complexity of consistency and of proper learning to inverse-polynomial accuracy for $\kappa$-local
classes \emph{is} that of $\kappa$-SAT. So any improvement for $k$-SAT, in the rate or in the dependence on
$k$, transfers verbatim to \cref{thm:realizable}, and any improvement for learning transfers back to
$k$-SAT.

\subsection{Hardness at logarithmic locality}\label{sec:barrier}

Bounded-width SAT is subexponential, but SAT with clauses of width $\Theta(\log n)$ is as hard as CNF-SAT
with polynomially many clauses. The tool is the width reduction of Schuler~\cite{Sch05}, in the
form of Calabro, Impagliazzo and Paturi~\cite{CIP06} that preserves solution counts. We need it with
explicit constants.

\begin{restatable}[Width-reduction transfer]{lemma}{lemwidthred}\label[lemma]{lem:widthred}
Let $\rho\in(0,1]$, $c\ge1$, $K_0=2(c+1)/\rho$ and $K'=2K_0$. Suppose that $k$-SAT (respectively,
\#$k$-SAT) on $n$ variables with $k\le K'\log n$ and at most $n^{2c}$ clauses can be solved in time
$O(2^{\rho n})$ with error probability at most $1/3$. Then CNF-SAT (respectively, \#CNF-SAT) on $n$
variables with at most $n^c$ clauses can be solved in time $O(2^{\rho n}\poly(n))$ with error
probability at most $1/3$.
\end{restatable}

\begin{proof}[Proof sketch]
Let $k=\lfloor K_0\log n\rfloor$. Branch on a clause wider than $k$: either replace it by its first $k$
literals, or set these $k$ literals to false. The leaves partition the solutions~\cite{CIP06}. Let
$M\le n^c$ be the number of clauses. A leaf reached with $r$ branches of the second kind has at most
$n-kr$ free variables, and at most $\binom{M+r}{r}$ leaves have this form. Solving each leaf in
time $2^{\rho(n-kr)}$ costs $\sum_r\binom{M+r}{r}2^{\rho(n-kr)}\le2^{\rho n}(1+2^{-\rho k})^{M+n/k}$,
which is $O(2^{\rho n})$ for this choice of $k$. Leaves with few variables are solved by brute force
(\cref{app:widthred}).
\end{proof}

\begin{restatable}{corollary}{corlogsat}\label[corollary]{cor:logsat}
\begin{enumerate}[label=(\alph*)]
\item Under \cref{hyp:cnfseth}, for every $\gamma\in(0,1)$ there are $K',c'$ such that $k$-SAT with
$k\le K'\log n$ cannot be solved in time $O(2^{(1-\gamma)n})$, even on instances with at most $n^{c'}$
clauses. The same holds for counting under \cref{hyp:sharpcnfseth}.
\item Under \cref{hyp:cnfeth}, there are $K',c',\rho>0$ such that $k$-SAT with $k\le K'\log n$ and at
most $n^{c'}$ clauses cannot be solved in time $O(2^{\rho n})$.
\end{enumerate}
\end{restatable}

The same corollary limits how a future $k$-SAT algorithm can trade the dependence on $k$ against the
rate. No such limit was known for $2^{o(n)}$ algorithms; earlier results concern $k$-dependence of
$2^{(1-\Omega(1/k))n}$ algorithms~\cite{IP01,VW21}.

\begin{corollary}[The $k$-dependence of $k$-SAT algorithms]\label[corollary]{cor:kdep}
Assume \cref{hyp:cnfseth}. Let $\mu,\nu\ge0$ and $C'>0$ be constants. Suppose that a single algorithm,
given $k$ and a $k$-CNF on $n$ variables with at most $n^{c}$ clauses, runs in time
$2^{C'k^\mu n(\log\log n)^{O(1)}/(\log n)^\nu}$ for every constant $c$. Then $\mu\ge\nu$.
\end{corollary}

\begin{proof}
Take $K'$ and $c'$ from \cref{cor:logsat}(a) for $\gamma=1/2$. For $k=\lfloor K'\log n\rfloor$ and
instances with at most $n^{c'}$ clauses, the time is at most $2^{C'K'^\mu n(\log n)^{\mu-\nu}(\log\log
n)^{O(1)}}$. If $\mu<\nu$, this is $O(2^{n/2})$, which contradicts \cref{cor:logsat}(a).
\end{proof}

The bound of~\cite{Cla26} has $\mu=2$ and $\nu=1/2$. So a $k$-SAT algorithm with rate $1/\log n$, that is
$\nu=1$, must have exponent at least linear in $k$. In terms of learning, an algorithm with exponent
$k^\mu n/(\log n)^\nu$ makes learning subexponential for $\kappa\ll(\log N)^{\nu/\mu}$, and CNF-SETH caps this
threshold at $\log N$.

\begin{restatable}[Hardness at logarithmic locality]{theorem}{thmbarrier}\label{thm:barrier}
Assume \cref{hyp:cnfseth}. For every $\gamma\in(0,1)$ there are constants $K$ and $c_\gamma$ with the
following properties. No randomized algorithm decides in time $O(2^{(1-\gamma)n})$ whether a sample of
size at most $n^{c_\gamma}$ in dimension $n$ is consistent with some binarized perceptron on $\lceil
K\log n\rceil$-sparse data. No proper $(n^{-c_\gamma},1/3)$-PAC learner for $\BP_{\lceil K\log n\rceil}$
runs in time $O(2^{(1-\gamma)n})$. Under \cref{hyp:sharpcnfseth}, the same holds for counting version spaces. Under
\cref{hyp:cnfeth}, there are $K,\rho>0$ with the same statements for time $O(2^{\rho n})$.
\end{restatable}

\begin{proof}[Proof sketch]
Take a $k$-CNF with $k=\lfloor K'\log N\rfloor$ from \cref{cor:logsat}, and apply \cref{lem:gadget}. The
sample has dimension $n\le N+k$ and sparsity $2k\le K\log n$. An algorithm in time $O(2^{(1-\gamma)n})$
would solve the formula in time $O(2^{(1-\gamma/2)N})$ (\cref{app:locality}).
\end{proof}

\begin{restatable}[The data-sparsity transition]{corollary}{corsparsity}\label[corollary]{cor:sparsity}
Consider binarized perceptrons on $k$-sparse data in dimension $n$, with samples of polynomial size.
\begin{enumerate}[label=(\alph*)]
\item If $k=o((\log n)^{1/4}/\sqrt{\log\log n})$, then consistency, version-space counting, uniform
sampling, and proper PAC learning at any accuracy take time $\poly(m)\cdot2^{o(n)}$.
\item Under \cref{hyp:cnfseth}, for every $\gamma\in(0,1)$ there are $K$ and $c_\gamma$ such that for
$k\ge K\log n$, consistency and proper PAC learning to accuracy $n^{-c_\gamma}$ cannot be done in time
$O(2^{(1-\gamma)n})$. Under \cref{hyp:sharpcnfseth}, the same holds for version-space counting.
\end{enumerate}
The same dichotomy holds for literal disjunctions $\LD_k$. There, a sample of positive examples is
literally a $k$-CNF, and (b) follows from \cref{cor:logsat} without a gadget.
\end{restatable}

Part (a) holds for every class of \cref{ex:local}, with $k$ replaced by the locality. Part (b) does
not. Sparse parities are $k$-local, but their consistency problem is linear algebra over $\mathbb F_2$
and takes polynomial time. Locality makes subexponential algorithms possible. Hardness at logarithmic
locality needs predicates $f_x$ that can encode clauses, as those of $\BP$ and $\LD$ can.

\subsection{Constant accuracy moves the threshold to \texorpdfstring{$\sqrt{\log N}$}{sqrt(log N)}}\label{sec:moderate}

\Cref{thm:realizable} pays $\kappa^2\log\log N$ in the exponent because it handles every sample, and the
version space of an arbitrary sample is an arbitrary $\kappa$-CNF. A PAC learner needs only $\mVC$
examples. The engine of \cref{sec:engine} charges for the total size $\kappa m$ of the sample instead of
the number of variables. At constant accuracy this trades the factor $\kappa\log\log N$ for a constant.

\begin{restatable}[Sample-sensitive realizable learning]{theorem}{thmmoderate}\label{thm:moderate}
Let $\cH$ be $\kappa$-local with description length $N$ and VC dimension $d\ge1$, and let
$\eps,\delta\in(0,1)$. With $m=\lceil\mVC\rceil$ examples, $\cH$ is properly $(\eps,\delta)$-PAC
learnable by an algorithm that is deterministic after sampling and runs in time
\[
\poly(N,m)\cdot\exp\Bigl(O\Bigl(\frac{\kappa\,(d\log(2/\eps)+\log(2/\delta))}{\eps\sqrt{\log(2d/\eps)}}+\kappa^2\Bigr)\Bigr).
\]
For constant $\eps$ and $\delta$ the time is $2^{O(\kappa N/\sqrt{\log N}+\kappa^2)}$, which is $2^{o(N)}$
whenever $\kappa=o(\sqrt{\log N})$.
\end{restatable}

\begin{proof}[Proof sketch]
Draw the sample. With probability one it is consistent with a target, so the coefficient of $V^0$ in
its error profile is positive. Fix the bits that the sample reads one at a time, each to a value that
keeps this coefficient positive (\cref{lem:profile}). The result is consistent, and \cref{fact:samples}(b)
bounds its error. The engine runs with $s=O(\kappa m+\kappa^2)$ and $\log s\ge\log(2d/\eps)$
(\cref{app:locality}).
\end{proof}

So proper PAC learning takes time $2^{o(N)}$ whenever $\kappa\log(2/\eps)/\eps=o(\sqrt{\log N})$ and $\delta$ is
constant. At inverse-polynomial accuracy, the window $(\log N)^{1/4}\lesssim\kappa\lesssim\log N$ is the window of
$k$-SAT itself (\cref{thm:equivalence}). Its lower end is where the $k^2$ in the exponent
of~\cite{Cla26} stops giving subexponential time. Its upper end is where width reduction makes CNF-SETH
apply. At constant accuracy the subexponential range reaches $\kappa=o(\sqrt{\log N})$, and
\cref{sec:constacc} shows that there, for constant $\kappa$, the exponent $N/\polylog N$ is the truth.

\section{The accuracy transition}\label{sec:accuracy}

Counting is not enough for agnostic learning. An agnostic learner must find a hypothesis with the
fewest errors, and a private learner must weigh every hypothesis by its error. Both tasks need the
error profile, which the engine computes exactly (\cref{lem:profile}). This section turns the profile
into learners. It then shows that the accuracy decides which form of SAT governs learning: SAT by
formula length at constant accuracy, and Max-3-SAT at inverse-polynomial accuracy. Throughout,
$\cH$ is $\kappa$-local with description length $N$.

\subsection{Exact ERM and proper agnostic learning}\label{sec:agnostic}

\begin{restatable}[Exact ERM]{theorem}{thmerm}\label{thm:erm}
For a $\kappa$-local class and any sample $S$ of size $m$, a minimizer of $\err_S$, the number of
minimizers and the entire error profile can be computed in time $\poly(N,m)\cdot2^{O(s/\sqrt{\log
s})}$, where $s=\max\{4\kappa m,m+1,\kappa^2\}$. In particular, for constant $\kappa$ and $m=O(N)$, exact
ERM takes time $2^{O(N/\sqrt{\log N})}$.
\end{restatable}

\begin{proof}[Proof sketch]
\Cref{lem:profile} gives the profile, and its lowest nonzero coefficient gives the minimum number $j^*$
of errors. To find a minimizer, fix the bits that the sample reads one at a time, each to a value for
which the profile of the restricted descriptions still has a nonzero coefficient at $V^{j^*}$. Such a
value exists, because the profile is the sum of the profiles of the two restrictions
(\cref{app:accuracy}).
\end{proof}

For $3$-local classes the engine is optimal up to polylogarithmic factors in the exponent, already for
consistency. The reason is that a CNF is a sample of positive examples of literal disjunctions.

\begin{restatable}[Consistency is SAT by length]{corollary}{corermlen}\label[corollary]{cor:ermlen}
Assume $\lenETH{C}$, and let $\theta>0$. No randomized algorithm with error probability at most $1/3$
decides in time $2^{m/(\log m)^{C+\theta}}$ whether a sample of $m$ positive examples of $\LD_3$ is
consistent. So for $3$-local classes, \cref{thm:erm} is optimal up to a factor $(\log m)^{C-1/2+\theta}$ in the
exponent.
\end{restatable}

\begin{proof}[Proof sketch]
Split the clauses of a CNF of length $L$ into clauses of width at most $3$ with fresh variables. The result
has at most $L$ clauses, and each clause is a positive example of $\LD_3$ (\cref{ex:local}(a)). So $m\le L$,
and the sample is consistent if and only if the CNF is satisfiable (\cref{app:accuracy}).
\end{proof}

\begin{restatable}[Agnostic transfer]{theorem}{thmagnostic}\label{thm:agnostic}
Let $\cH$ be $\kappa$-local with description length $N$ and VC dimension $d$, and let
$\eps,\delta\in(0,1)$. Exact ERM on $m=\lceil\mUC\rceil$ examples is a proper $(\eps,\delta)$-agnostic
learner, and it runs deterministically after sampling in time
\[
\poly(N,m)\cdot\exp\Bigl(O\Bigl(\frac{\kappa(d+\log(1/\delta))}{\eps^2\sqrt{\log(2d/\eps)}}+\kappa^2\Bigr)\Bigr).
\]
If $\kappa/\eps^2=o(\sqrt{\log N})$ and $\delta$ is constant, the time is $2^{o(N)}$.
\end{restatable}

\begin{proof}[Proof sketch]
By \cref{fact:samples}(c), every minimizer of $\err_S$ is $\eps$-optimal with probability at least
$1-\delta$. \Cref{thm:erm} finds one with $s=O(\kappa m+\kappa^2)$, and $s\ge4\kappa m\ge2d/\eps$ gives
$\log s\ge\log(2d/\eps)$ (\cref{app:accuracy}).
\end{proof}

This bound depends on the VC dimension through $d/\eps^2$, not on $N$. For local classes whose
descriptions are much longer than their VC dimension, the learner is polynomial in $N$ and
subexponential in $d/\eps^2$.

The proof of \cref{thm:erm} never uses that the constraints come from a hypothesis class. It solves
sparse Max-CSP exactly, and this refutes a hypothesis from fine-grained approximability.

\begin{restatable}[Sparse Max-CSP]{corollary}{cormaxcsp}\label[corollary]{cor:maxcsp}
Let $\Phi$ be a Boolean constraint system on $n$ variables with $M$ constraints of arity at most $k$.
For every $j$, the number of assignments that violate exactly $j$ constraints can be computed in time
$\poly(n,M)\cdot2^{O(s/\sqrt{\log s})}$, where $s=\max\{4kM,n+1,M+1,k^2\}$. In particular, for every
constant $c$, Max-$3$-SAT with $n$ variables and at most $cn$ clauses can be solved in time
$2^{O((1+c)n/\sqrt{\log n})}$. With positive integer clause weights at most $W$, the same holds with
$s=\max\{4kM,n+1,WM+1,k^2\}$, and Max-$3$-SAT takes time $2^{O((1+cW)n/\sqrt{\log n})}$.
\end{restatable}

\begin{corollary}\label[corollary]{cor:sparsemaxsat}
Both Sparse Max-SAT Hypotheses of Alman and Vassilevska Williams (\cref{hyp:sparsemaxsat}) are false.
\end{corollary}

\begin{proof}
Let $c>0$. By \cref{cor:maxcsp}, Max-3-SAT and Max-2-SAT with $cn$ clauses can be solved
deterministically in time $2^{O((1+c)n/\sqrt{\log n})}$. This is $O(2^{n/2})$, and $1/2<1-\gamma$ and
$1/2<\omega/3-\gamma$ for $\gamma=1/10$, because $\omega\ge2$. So for $\gamma=1/10$ no $c$ satisfies either
requirement of \cref{hyp:sparsemaxsat}.
\end{proof}

Before 2026, the best algorithms for Max-SAT with $cn$ clauses saved a factor $2^{n/O(c^{1/3}\log^{7/3}c)}$
over brute force~\cite{ACW16}, and Max-2-SAT took time $2^{\omega n/3}$~\cite{Wil05}. Alman and Vassilevska
Williams~\cite{AVW20} posed \cref{hyp:sparsemaxsat} as a basis for lower bounds on OV graphs.
Bringmann, Cassis, Fischer and K\"unnemann~\cite{BCFK22} showed that the sparse Max-3-SAT hypothesis
implies all hardness results of their fine-grained approximability classification. Most of those results
also follow from hypotheses about clique detection in hypergraphs~\cite{BCFK22}, which the new
algorithms do not affect. \Cref{cor:sparsemaxsat} also follows from Theorem~1.1 of~\cite{OAI26}. One applies it to a CNF encoding of
a linear-size threshold circuit for the number of satisfied clauses, as in the proof of its
Corollary~1.2.
The error profile gives it directly, together with the number of optimal assignments and the whole
distribution of the number of violated clauses.

\subsection{The exact exponential mechanism}\label{sec:expmech}

The profile also gives the exponential mechanism of McSherry and Talwar~\cite{MT07} exactly, and with
it the generic private learner of Kasiviswanathan et al.~\cite{KLN+11}.

\begin{restatable}[Exact private learning]{theorem}{thmexpmech}\label{thm:expmech}
Let $\cH$ be $\kappa$-local and $\epsdp>0$. On a sample $S$ of size $m$, one can sample $w$ with
probability proportional to $\exp(-\epsdp\,m\,\err_S(w)/2)$ in time
$\poly(N,m)\cdot2^{O(s/\sqrt{\log s})}$, where $s=\max\{4\kappa m,m+1,\kappa^2\}$, given exact samples
from explicitly given distributions on $\{0,\dots,m\}$. This is the exponential mechanism, and it is
$\epsdp$-differentially private. Without exact sampling, the output distribution is within statistical
distance $\eta$ of the mechanism for any $\eta\ge2^{-\poly(N,m)}$, and the output is
$(\epsdp,(1+e^{\epsdp})\eta)$-differentially private. With
$m=O\bigl((N+\log(1/\delta))\max\{1/(\eps\epsdp),1/\eps^2\}\bigr)$, the output is $\eps$-optimal with
probability at least $1-\delta$~\cite{KLN+11}, and the time is, up to polynomial factors,
\[
\exp\Bigl(O\Bigl(\frac{\kappa\,(N+\log(1/\delta))}{\eps\min\{\eps,\epsdp\}\sqrt{\log N}}\Bigr)\Bigr).
\]
\end{restatable}

\begin{proof}[Proof sketch]
Descriptions that agree on the bits read by the sample have the same score. So it suffices to sample an
error count $j$ with probability proportional to $c_je^{-\epsdp j/2}$, then a uniform description with
exactly $j$ errors, by self-reduction on the restricted profiles (\cref{app:accuracy}).
\end{proof}

So for local classes the exponential mechanism over the whole class, the canonical but inefficient
generic private learner, runs in time $2^{o(N)}$ when $\kappa/(\eps\min\{\eps,\epsdp\})=o(\sqrt{\log N})$
and $\log(1/\delta)=O(N)$. Its output distribution is the Gibbs posterior at inverse temperature
$\epsdp/2$. So \cref{thm:expmech} is also exact posterior sampling over discrete weights, and one posterior
sample is differentially private~\cite{WFS15}. Implementations of the exponential mechanism without the
loss $\eta$ are studied in~\cite{Ilv20,CKS20}. The time grows with the sample size, and private sample
complexity can be much smaller than $N$~\cite{BNS13}. The polynomial-time barriers for private
learning~\cite{DNR+09,Ull16,BZ16} are not affected by subexponential algorithms.

\subsection{Constant accuracy is SAT by length}\label{sec:constacc}

At constant accuracy the parameter that governs learning changes. Exact consistency is SAT
parameterized by the number of variables (\cref{thm:equivalence}). Constant-accuracy learning is SAT
parameterized by the \emph{length} of the formula. In one direction the bridge is the Occam bound. In the
other it is a probabilistically checkable proof of quasi-linear size.

\begin{fact}[Short PCPs~\cite{Din07,BS08}]\label[fact]{fact:pcp}
There are absolute constants $q$, $\beta$ and $c_V$ and a deterministic polynomial-time verifier with
the following behavior on a CNF $F$ of length $L\ge2$. The verifier picks a seed $\tau$ uniformly from a
set $\Omega_F$ of size at most $c_VL(\log L)^\beta$. From $F$ and $\tau$ it computes a set $Q_\tau$ of at
most $q$ positions of a proof $\pi$ of length at most $q|\Omega_F|$, and a predicate $D_\tau$ on these
positions. It accepts if and only if $D_\tau(\pi|_{Q_\tau})=1$. If $F$ is satisfiable, some proof is
accepted for every seed. If $F$ is unsatisfiable, every proof is rejected for at least half of the
seeds.
\end{fact}

Dinur~\cite{Din07} proves $\mathrm{SAT}\in\mathrm{PCP}_{1/2,1}[\log(n\,\polylog n),O(1)]$ by gap
amplification of the PCPs of Ben-Sasson and Sudan~\cite{BS08}, where $n$ is the input bit length. For a
CNF of length $L$ we have $n=O(L\log L)$, and $\beta$ absorbs the difference. Her verifier reads $O(1)$
symbols over a constant alphabet. Reading their binary encodings gives the non-adaptive form above,
and deleting unqueried positions bounds the proof length.

\begin{restatable}[Short PCPs as $\LD_3$ samples]{lemma}{lempcpld}\label[lemma]{lem:pcp2ld}
Let $\eps_0=1/(q2^{q+2})$ and $c_q=2q2^qc_V$. There is a deterministic polynomial-time reduction that
maps a CNF $F$ of length $L\ge2$ to a list $S^{\mathrm{pcp}}_F$ of positive examples of $\LD_3$ in
dimension $N\le c_qL(\log L)^\beta$, with the following property. Let $\cD_F$ be the uniform
distribution over the entries of $S^{\mathrm{pcp}}_F$. If $F$ is satisfiable, then $\opt(\cD_F)=0$. If $F$
is unsatisfiable, then $\opt(\cD_F)\ge2\eps_0$.
\end{restatable}

\begin{proof}[Proof sketch]
Every rejected pattern of every seed becomes a clause of width at most $q$ on the proof bits. A chain of
fresh variables splits this clause into clauses of width $3$, and each $3$-clause becomes a positive
example of $\LD_3$ (\cref{ex:local}(a)). A proof that the verifier always accepts extends to an
assignment that satisfies every chain. If $F$ is unsatisfiable, every assignment falsifies, for at
least half of the seeds, some clause in the chain of that seed. Each seed contributes at most $q2^q$
entries, which gives the gap $2\eps_0$ (\cref{app:accuracy}).
\end{proof}

\begin{restatable}[Hardness at constant accuracy]{theorem}{thmconstacc}\label{thm:constacc}
If $\LD_3$ has a proper realizable $(\eps_0,1/3)$-PAC learner that runs in time $T(N)$, with $T$
nondecreasing, then satisfiability of CNF formulas of length $L$ can be decided with one-sided error
$1/3$ in time $T(c_qL(\log L)^\beta)\cdot\polylog(L)+\poly(L)$. Consequently, under $\lenETH{C}$, no
proper realizable $(\eps_0,1/3)$-PAC learner for $\LD_3$, and so no proper $(\eps_0,1/3)$-agnostic
learner, runs in time $2^{N/(\log N)^{C+\beta+1}}$.
\end{restatable}

\begin{proof}[Proof sketch]
Run the learner on $\cD_F$ with a clock, and accept if and only if it outputs, in time, a hypothesis with
error below $2\eps_0$ on $S^{\mathrm{pcp}}_F$. \Cref{lem:pcp2ld} makes this correct. A time bound
$2^{N/(\log N)^{C+\beta+1}}$ at $N\le c_qL(\log L)^\beta$ gives $2^{L/(\log L)^C}$ for SAT
(\cref{app:accuracy}).
\end{proof}

For realizable learning the Occam bound gives the converse, so the two problems have the same
complexity up to polylogarithmic factors in the exponent.

\begin{restatable}[Constant accuracy is SAT by length]{corollary}{corsatlen}\label[corollary]{cor:satlen}
Fix a constant $\kappa\ge3$, and let $T$ and $T'$ be nondecreasing.
\begin{enumerate}[label=(\alph*)]
\item If satisfiability of CNF formulas of length $L$ can be decided in time $T(L)$ with error at most
$1/3$, then every $\kappa$-local class is properly $(\eps,\delta)$-PAC learnable in time
$O(N\log(N/\delta))\cdot T(\kappa2^\kappa m+N)+\poly(N,m)$, where $m=\lceil(N\ln2+\ln(2/\delta))/\eps\rceil$.
\item Conversely, a proper realizable $(\eps_0,1/3)$-PAC learner for $\LD_3$ that runs in time $T'(N)$
decides satisfiability of CNF formulas of length $L$ in time
$T'(c_qL(\log L)^\beta)\cdot\polylog(L)+\poly(L)$.
\end{enumerate}
With the new algorithms, (a) gives time $2^{O_{\kappa,\eps,\delta}(N/\sqrt{\log N})}$. Under
$\lenETH{C}$, (b) gives the lower bound $2^{N/(\log N)^{C+\beta+1}}$ for every $\eps\le\eps_0$. A SAT
algorithm with exponent $L/f(L)$ yields learners with exponent $O(N/f(\Theta(N)))$, and a learner with
exponent $N/f(N)$ yields SAT algorithms with exponent $O(L(\log L)^\beta/f(\Theta(L(\log L)^\beta)))$.
\end{restatable}

So at a constant accuracy $\eps\le\eps_0$, the exponent of proper learning of $\LD_3$, realizable or
agnostic, lies between $N/(\log N)^{C+\beta+1}$ under $\lenETH{C}$ (\cref{thm:constacc}) and
$O(N/\sqrt{\log N})$ (\cref{thm:agnostic}). Both bounds are $N/\polylog N$. The same reduction replaces
Gap-ETH.

\begin{restatable}[Gap-3-SAT under $\lenETH{C}$]{corollary}{corgapsat}\label[corollary]{cor:gapsat}
Assume $\lenETH{C}$. No randomized algorithm with error probability at most $1/3$ runs in time
$2^{n/(\log n)^{C+\beta+1}}$ and distinguishes satisfiable $3$-CNF clause multisets from those in which
every assignment violates at least a $2\eps_0$ fraction of the clauses. Here $n$ is the number of
variables plus the number of clauses, and no bound on the number of occurrences of a variable is
assumed.
\end{restatable}

Consider a lower bound proved from Gap-ETH by a reduction of size $O(n)$ that works for every constant
gap and accepts such instances. Under $\lenETH{C}$ it holds with exponent $n/(\log n)^{C+\beta+1}$ in place of
$\Omega(n)$. A reduction with larger blowup loses correspondingly more. The route from ETH to gap hardness
through nearly-linear PCPs is standard~\cite{DKM19,GKMR21,Man23,BMVY25}. Since the refutation, Manurangsi
takes this route from Almost-ETH~\cite{Man26}, which gives only bounds of the form $2^{n^{1-\gamma}}$. The point
of \cref{cor:gapsat} is that $\lenETH{C}$ gives $2^{n/\polylog n}$, which matches the learners of
\cref{thm:agnostic}.

\subsection{Hardness at inverse-polynomial accuracy}\label{sec:accbarrier}

At inverse-polynomial accuracy, proper agnostic learning is as hard as exact ERM on a sample of
polynomial size. In that regime the Max-3-SAT Hypothesis applies, and the exponent jumps to
$(1-o(1))N$.

\begin{restatable}[Hardness at inverse-polynomial accuracy]{theorem}{thmaccbarrier}\label{thm:accbarrier}
Assume \cref{hyp:maxsat}. For every $\gamma>0$, no randomized proper $(\eps,1/3)$-agnostic learner for
$\LD_3$ in dimension $n$ with $\eps=1/(8n^3)$ runs in time $O(2^{(1-\gamma)n})$.
\end{restatable}

\begin{proof}[Proof sketch]
Remove tautological clauses from a $3$-CNF. Each of the $M<8n^3$ remaining clauses becomes a positive
example of $\LD_3$, and the error of $\sigma$ under the uniform distribution is the fraction of clauses that
$\sigma$ violates. All errors are multiples of $1/M>\eps$, so an $\eps$-optimal output is an optimal
assignment (\cref{app:accuracy}).
\end{proof}

For $3$-local classes, \cref{thm:erm} solves exact ERM on samples of size $m=o(N\sqrt{\log N})$ in time
$2^{o(N)}$. Under \cref{hyp:maxsat}, exact ERM on samples of size $\Theta(N^3)$ needs time $2^{(1-o(1))N}$.
Approximate ERM is unaffected, because one can subsample to size $O(N/\eps^2)$. Exact optimization,
however, becomes harder as the sample grows. This complements the phenomenon of Daniely, Linial and
Shalev-Shwartz~\cite{DLSS13}, where more data makes \emph{improper} learning easier.

\section{The treewidth transition}\label{sec:treewidth}

Exact inference in graphical models is the computation of learning closest to \#SAT. It computes
partition functions for maximum-likelihood estimation, marginals for prediction, and minimum-energy
assignments for decoding. The textbook algorithms all take time exponential in the treewidth:
variable elimination, junction trees, recursive conditioning, and compilation into decision diagrams
or d-DNNF; for \#SAT see~\cite{SS10}.

Kwisthout, Bodlaender and van der Gaag~\cite{KB09,KBG10} derived from ETH, through the treewidth lower
bounds of Marx~\cite{Mar10}, that bounded treewidth is necessary for efficient inference. ETH is false, so
their quantitative bound has lost its proof. The qualitative statement survives. Chandrasekaran, Srebro
and Harsha~\cite{CSH08} show that no family of graphs of unbounded treewidth admits inference in time
polynomial in the treewidth unless NP has polynomial-size circuits, and the grid-minor bounds that they
assume are now theorems~\cite{CC16}. This section settles the quantitative question for Boolean models of
bounded degree and arity. Treewidth-based algorithms take time $2^{\Theta(\tw)}$. They are not optimal for
models whose size is close to their treewidth, where the truth is $2^{\tw/\polylog\tw}$ under $\lenETH{C}$.
They are optimal again for models that may be polynomially larger.

\subsection{Subexponential inference for bounded-degree models}\label{sec:inference}

\begin{restatable}[Inference]{theorem}{thminference}\label{thm:inference}
Let $\Phi$ be a factor graph on $n$ Boolean variables with nonempty scopes, arity at most $a$, size
$\|\Phi\|$, and $|\cF|$ factors.
\begin{enumerate}[label=(\alph*)]
\item If all tables have nonnegative integer entries below $2^b$, then $Z(\Phi)$ and, if $Z(\Phi)>0$, the
marginal $\Pr[x_i=1]$ for every $i$ can be computed exactly in time $\poly(|\Phi|)\cdot2^{O(s/\sqrt{\log
s})}$, where $s=\max\{4\|\Phi\|,\ n+b|\cF|+1,\ a^2\}$.
\item If the factors carry integer energies in $\{0,\dots,b'\}$, then the minimum total energy, a
minimizer, and the number of minimizers can be computed in time $\poly(|\Phi|)\cdot2^{O(s/\sqrt{\log
s})}$, where $s=\max\{4\|\Phi\|,\ n+1,\ b'|\cF|+1,\ a^2\}$.
\end{enumerate}
For constant degree, arity, $b$ and $b'$, all of these take time $2^{O(n/\sqrt{\log n})}$.
\end{restatable}

\begin{proof}[Proof sketch]
For (a), use the counting ring with $P=n+b|\cF|+1$, which exceeds the bit length of $Z(\Phi)$; a marginal
is a ratio of two partition functions. For (b), use the profile ring with table $V^{E_f}$ for the factor
$f$ with energy $E_f$, and recover a minimizer by self-reduction as in \cref{thm:erm}
(\cref{app:treewidth}).
\end{proof}

\subsection{Separation from elimination and compilation}\label{sec:separation}

Every bounded-degree expander has treewidth $\Theta(n)$~\cite{GM09}. On such graphs the classical exact
methods are exponentially slower than \cref{thm:inference}.

\begin{restatable}[Separation]{corollary}{corseparation}\label[corollary]{cor:separation}
Let $(G_n)$ be a family of $n$-vertex graphs of maximum degree $\Delta=O(1)$ with $\tw(G_n)=\Omega(n)$, for
example bounded-degree expanders. Let $\Phi_n$ be the hardcore model on $G_n$: one variable per vertex
and the factor $\ind[\neg(x_u\wedge x_v)]$ on every edge, so that $Z(\Phi_n)$ counts independent sets.
\begin{enumerate}[label=(\alph*)]
\item The partition function $Z(\Phi_n)$ and all marginals can be computed in time
$2^{O(n/\sqrt{\log n})}$.
\item Variable elimination along any order, and junction-tree propagation over any tree decomposition,
with explicitly stored tables, take time $2^{\Omega(n)}$.
\item Every structured DNNF that represents the CNF $\bigwedge_{uv\in E(G_n)}(\neg x_u\vee\neg x_v)$ has size
$2^{\Omega(n)}$~\cite{ACMS20}. This includes every structured d-DNNF and every OBDD.
\end{enumerate}
\end{restatable}

For suitable expanders of degree $3$, Bova, Capelli, Mengel and Slivovsky~\cite{BCMS14} prove that
\emph{every} DNNF for this CNF has size $2^{\Omega(n)}$. This covers decision-DNNF, which captures the traces of
DPLL-based exact model counters~\cite{BLRS13}.

Contraction along one tree decomposition is the standard way to evaluate tensor networks and weighted
model counts~\cite{MS08,KCMR19,DDV19}, and it costs $2^{\Theta(\tw)}$. The algorithm of \cref{thm:inference}
is a signed sum of tensor networks contracted in different orders~\cite{Cla26}, or a polynomial
interpolation~\cite{OAI26}. In either form it lies outside every model of computation that fixes one
elimination order or one vtree. The preprint~\cite{Cla26} already identifies its sums with partition
functions of pairwise Markov random fields with nonnegative weights. It also notes that expanders defeat
every fixed tree of cuts, and it places its algorithm outside the contraction-tree model of Austrin, Kaski
and Kubjas~\cite{AKK22}. The statements for marginals and minimum energy, the separation from structured
DNNF, and the lower bounds below are new.

On models whose size is close to their treewidth, \cref{thm:inference} is optimal up to polylogarithmic
factors in the exponent. The reason is that OR-chains (\cref{lem:chain} below) turn a CNF of length $L$
into a model with at most $4L$ variables and treewidth at most $L+2$.

\begin{restatable}[Inference is SAT by length]{corollary}{corinflen}\label[corollary]{cor:inflen}
Assume $\lenETH{C}$, and let $\theta>0$. No randomized algorithm with error probability at most $1/3$
decides whether the partition function of a $0/1$ factor graph of arity and degree at most $3$ is
positive in time $2^{\tw/(\log\tw)^{C+\theta}}\poly(n)$, or in time $2^{n/(\log n)^{C+\theta}}$. For $C<1$, no
algorithm runs in time $2^{O(\tw/\log\tw)}\poly(n)$.
\end{restatable}

So under $\lenETH{C}$ the exponent of exact inference on such models lies between $\tw/(\log\tw)^{C+o(1)}$ and
$O(n/\sqrt{\log n})$. The second statement answers, for Boolean models and under this hypothesis, whether
the $\tw/\log\tw$ of the ETH-based bound can be beaten: it cannot.

\subsection{Treewidth is necessary again for large models}\label{sec:inflower}

Treewidth algorithms are optimal again once the model may have many more variables than its
treewidth. Lokshtanov, Marx and Saurabh~\cite{LMS18tw} proved such bounds for graph problems from CNF-SAT
without sparsification. For Maximum Independent Set, which is MAP inference in the hardcore model, their
bound is $(2-\gamma)^{\tw}$. \Cref{thm:inflower} adds the counting version under \#CNF-SETH, for models of
bounded arity and degree given with a path decomposition. The reduction copies each variable along a
path. Every clause is then checked by a chain of local OR gates, while only the current copies stay in the
bag.

\begin{restatable}[OR-chains with copying]{lemma}{lemchain}\label[lemma]{lem:chain}
Given a CNF $F$ on $N$ variables with $M$ clauses of total length $L$, one can compute in polynomial
time a factor graph $\Phi_F$ with $0/1$ tables, arity and maximum degree at most $3$, and at most $N+3L$
variables, together with a path decomposition of width at most $N+2$, such that $Z(\Phi_F)=\#F$.
\end{restatable}

\begin{restatable}[Inference lower bound]{theorem}{thminflower}\label{thm:inflower}
Assume \cref{hyp:sharpcnfseth}. For every $\gamma>0$ there is $c$ such that no algorithm that is given a
$0/1$ factor graph of arity at most $3$ and degree at most $4$ with $n$ variables, together with a path
decomposition of width $t$, computes its partition function in time $O(2^{(1-\gamma)t})$, even when
$n\le5t^{c+1}$ and the treewidth is at least $\sqrt t/2$. Under \cref{hyp:cnfseth}, the same holds for
deciding whether the partition function is positive, and so for MAP inference.
\end{restatable}

\begin{proof}[Proof sketch]
Apply \cref{lem:chain} to a CNF with $N$ variables and at most $N^c$ clauses, after deleting tautological
clauses. Then add a disjoint $\lceil\sqrt N\rceil\times\lceil\sqrt N\rceil$ grid with the all-ones factor on
each edge. The grid multiplies the partition function by a known power of $2$ and makes the treewidth at
least $\sqrt N$, while the width stays $t=N+2$ and $n\le5N^{c+1}$ (\cref{app:treewidth}).
\end{proof}

\begin{restatable}[The treewidth transition]{corollary}{cortwtransition}\label[corollary]{cor:twtransition}
Consider Boolean models of bounded degree and arity, with small nonnegative integer weights.
\begin{enumerate}[label=(\alph*)]
\item If $n\le\tw\cdot(\log\tw)^{1/2-\theta}$ for some $\theta>0$, exact inference takes time $2^{o(\tw)}$,
and treewidth-based algorithms are not optimal.
\item Under \cref{hyp:sharpcnfseth}, for every $\gamma>0$ no algorithm runs in time
$2^{(1-\gamma)\tw}\poly(n)$ on all such models. This already holds for models with $n\le\tw^{O(1)}$
variables. So treewidth-based algorithms are optimal up to $\gamma$ in the exponent once polynomially many
variables are allowed.
\end{enumerate}
\end{restatable}

Between the two regimes, when $n$ ranges from $\tw\sqrt{\log\tw}$ to $\tw^{O(1)}$, the complexity is
open. It is the complexity of \#SAT on formulas whose length lies between $N\sqrt{\log N}$ and $N^{O(1)}$
in the number $N$ of variables. The correspondence is tight in both directions. A $0/1$ factor graph of
arity $a$ with $|\cF|$ factors is a CNF with at most $2^a|\cF|$ clauses of width at most $a$: it has one
clause for each zero entry of each table. Conversely, \cref{lem:chain} turns a CNF of length $L$, in which
every variable occurs, into a $0/1$ factor graph of arity and degree $3$ with at most $4L$ variables. So
exact inference in bounded-degree $0/1$ models with $n$ variables has the complexity of \#SAT for formulas
of length $\Theta(n)$. Any improvement of the rate $1/\sqrt{\log n}$ in \cref{thm:inference} for such models
is an improvement of the rate of \#SAT as a function of formula length.

\section{Learning theory after ETH: a ledger}\label{sec:ledger}

Two kinds of statements need a new basis: the hypotheses, and the lower bounds proved from them.
This section takes stock of both. \Cref{tab:hyp} records the hypotheses, \cref{sec:transfer} gives the
rule by which ETH-based bounds transfer, and \cref{tab:learning} applies it to the conditional lower
bounds of learning theory.

\subsection{Hypotheses}\label{sec:hyp-ledger}

\begin{table}[h]
\centering\small
\begin{tabular}{@{}L{5.9cm}L{2.6cm}L{6.1cm}@{}}
\toprule
Hypothesis & Status & Reason\\
\midrule
ETH and SETH ($k$-SAT form)~\cite{IP01}, randomized ETH, \#ETH~\cite{DHM+14}, \#SETH, NSETH~\cite{CGI+16}, Gap-ETH~\cite{Din16,MRa17} & false & each implies ETH~\cite{OAI26,Cla26}\\
Sparse Max-3-SAT and Max-2-SAT~\cite{AVW20} & false & \cref{cor:sparsemaxsat}\\
Gap Densest $k$-Subgraph on bounded-degree graphs~\cite{GKMR21} & false & \cref{prop:dks}\\
3SUM, APSP, Exact Triangle, Zero-, Min- and Max-Weight $k$-Clique & false & truly subquadratic 3SUM and truly subcubic APSP~\cite{AVW26}\\
$\lenETH{C}$ (\cref{hyp:leneth}) & false for $C<\frac12$, open for $C\ge\frac12$ & SAT of length $L$ takes time $2^{O(L/\sqrt{\log L})}$\\
Almost-ETH~\cite{Man26}, Weak ETH~\cite{Aar26} & open & implied by $\lenETH{C}$ for every $C$\\
CNF-SETH, \#CNF-SETH, CNF-ETH & open & hard instances need superlinearly many clauses (\cref{prop:sparsecnf}); width $O(\log n)$ suffices (\cref{lem:widthred})\\
Max-3-SAT (\cref{hyp:maxsat}) & open & superlinear size; Max-SAT does not sparsify\\
OV in dimension $\polylog n$ & open & implied by CNF-SETH~\cite{Wil05}\\
OV in dimension $c\log n$~\cite{GIKW19} & open & no longer known to follow from a hypothesis about SAT (\cref{prop:sparsecnf})\\
Unweighted $k$-Clique, Set Cover, Hitting Set~\cite{AVW16}, planted clique, $k\times k$ permutation clique~\cite{LMS18s} & open & not statements about bounded-width SAT with linearly many clauses\\
\bottomrule
\end{tabular}
\caption{Fine-grained hypotheses after the refutation of ETH.}
\label{tab:hyp}
\end{table}

The hard instances of CNF-SETH must have superlinearly many clauses. This follows from the duality
between clause width and clause density of Calabro, Impagliazzo and Paturi~\cite{CIP06} together with the
new algorithms.

\begin{restatable}[Sparse CNF-SAT is subexponential]{proposition}{propsparsecnf}\label[proposition]{prop:sparsecnf}
For all constants $c,\eps'>0$, the number of satisfying assignments of a CNF formula with $n$ variables
and at most $cn$ clauses of arbitrary width can be computed in time $O(2^{\eps'n})$.
\end{restatable}

\begin{proof}[Proof sketch]
Branch with the procedure of \cref{lem:widthred} for a large constant $k$. There are at most
$(n+1)(e(ck+1))^{n/k}=2^{O(n\log(ck)/k)}$ leaves, each a $k$-CNF, and \cref{fact:claude} counts each leaf in
time $2^{o(n)}$ (\cref{app:ledger}).
\end{proof}

Williams' reduction~\cite{Wil05} turns CNF-SAT with $n$ variables and $M$ clauses into Orthogonal Vectors
with $2^{n/2}$ vectors in dimension $M$. Through sparsification, SETH thus implied that OV needs time
$n^{2-o(1)}$ already in dimension $c\log n$. By \cref{prop:sparsecnf}, this route now starts from a false
statement. With polynomially many clauses, the same reduction shows that CNF-SETH implies the hardness of
OV in dimension $\polylog n$.

Two weaker replacements of ETH appeared within a day of the refutation. Weak ETH asks for time
$2^{n^{1-o(1)}}$ for 3-SAT~\cite{Aar26}, and Almost-ETH excludes time $2^{n^{1-\gamma}}$ for every constant
$\gamma>0$~\cite{Man26}. Both are implied by $\lenETH{C}$, and both suffice for bounds with polynomial slack,
such as the hardness of approximating Densest $k$-Subgraph in~\cite{Man26}. Composed with a quasi-linear
PCP, they give only bounds of the form $2^{N^{1-\gamma}}$. The hypothesis $\lenETH{C}$ is the fine-grained
version. It measures the instance by its length for two reasons. Tseitin transformations and quasi-linear
PCPs change the length only by polylogarithmic factors, and the new algorithms run in time
$2^{O(L/\sqrt{\log L})}$ in the length.

\subsection{How lower bounds transfer}\label{sec:transfer}

Consider a lower bound proved from ETH by a reduction that maps a $3$-CNF of length $L$, in time
polynomial in its output, to an equivalent instance of size $N$ with parameter $k$. A CNF of length $L$
becomes a $3$-CNF of length at most $3L$ by splitting clauses, so the reduction applies to every CNF. Assume
that $k\log N\le L(\log L)^\beta$ and $L\le(k\log N)^{O(1)}$. An algorithm that solves the target in time
$N^{k/g}$ then decides SAT of length $L$ in time $2^{O(L(\log L)^\beta/g)}+2^{O(L(\log L)^\beta/k)}$, where the
second term pays for the reduction. Under $\lenETH{C}$, for every $\theta>0$, no algorithm therefore solves the
target in time $N^{k/(\log(k\log N))^{C+\beta+\theta}}$. The bound is meaningful when $k\ge(\log(k\log
N))^{C+\beta+\theta}$; for smaller $k$ its exponent is below $1$. In the same way, a bound $2^{\Omega(n)}$ proved by
a reduction of size $n\le L(\log L)^\beta$ becomes $2^{n/(\log n)^{C+\beta+\theta}}$. The lower bounds of learning
theory then fall into six groups. \Cref{tab:learning} lists examples of each.
\begin{table}[!t]
\centering\small
\begin{tabular}{@{}L{4.7cm}L{2.3cm}c L{6.6cm}@{}}
\toprule
Lower bound & Original hypothesis & Group & Status and surviving hypothesis\\
\midrule
VC and Littlestone dimension, $n^{\log^{1-o(1)}n}$~\cite{MR17} & randomized ETH & 1 & unchanged under Almost-ETH\\
Robust proper halfspaces with margin~\cite{DKM19} & randomized ETH & 1 & unchanged under Almost-ETH\\
Training $k\ge2$ ReLUs, $2^{o(1/\eps)}$~\cite{GKMR21} & Gap-ETH & 2 & $2^{(1/\eps)/\polylog(1/\eps)}$ under $\lenETH{C}$\\
Decision trees with queries~\cite{KST23focs} & ETH & 2 & $2^{\sqrt N/\polylog N}$ under $\lenETH{C}$\\
Sample--time tradeoffs~\cite{BKST25} & randomized ETH & 2 & $2^{n/\polylog n}$ under $\lenETH{C}$\\
Proper decision trees, $n^{\tilde\Omega(\log\log s)}$~\cite{KST23soda} & randomized ETH & 3 & superpolynomial under $\lenETH{C}$ only for small $C$\\
Partial MCSP and MFSP~\cite{Ila20,Ila21} & ETH & 3, 4 & as above; unchanged under permutation hardness~\cite{LMS18s}\\
Proper $k$-juntas, $n^{k-o(1)}$~\cite{KST23soda} & randomized SETH & 4 & unchanged under CNF-SETH~\cite{PW10}\\
ReLU training, $n^{\Omega(d)}$~\cite{FHN22} & ETH & 4 & unchanged under the unweighted $k$-Clique hypothesis\\
Adversarially robust halfspaces~\cite{DKM20} & Gap-ETH & 5 & no replacement known\\
Kernel ERM, network gradients, $n^{2-o(1)}$~\cite{BIS17} & SETH & 6 & unchanged under CNF-SETH for $d=\polylog n$\\
Attention with entries $\Theta(\sqrt{\log n})$~\cite{AS23,AS24grad} & SETH & 6 & unchanged under low-dimensional OV\\
VC dimension, $2^{\Omega(|V|)}$~\cite{FGMT25} & ETH, via 3-coloring & -- & basis lost; the source problem is subexponential\\
Training one ReLU, $2^{o(1/\eps^2)}$~\cite{GKMR21} & bounded-degree Densest $k$-Subgraph & -- & basis lost; the source problem is subexponential (\cref{prop:dks}); $2^{(1/\eps)^{1/9-o(1)}}$ under Almost-ETH (\cref{prop:relu})\\
Viterbi algorithm, $Tn^{2-o(1)}$~\cite{BT17} & APSP, Max-Weight $k$-Clique & -- & basis lost; both hypotheses are false~\cite{AVW26}\\
Inference needs bounded treewidth~\cite{KB09,KBG10} & ETH & -- & $2^{\tw/\polylog\tw}$ under $\lenETH{C}$ (\cref{cor:inflen}); $2^{(1-\gamma)\tw}$ under \#CNF-SETH once $n=\tw^{O(1)}$ (\cref{thm:inflower})\\
Permutation problems, $2^{\Omega(k\log k)}$~\cite{LMS18s,CFG+17} & ETH & -- & basis lost; a hypothesis of its own (\cref{sec:permutation})\\
Proper $k$-term DNF & CNF-SETH & -- & $2^{(1/2-\gamma)n}$ (\cref{prop:dnf})\\
\bottomrule
\end{tabular}
\caption{Conditional lower bounds of learning theory and their status. The groups refer to
\cref{sec:transfer}.}
\label{tab:learning}
\end{table}
\begin{enumerate}[label=(\arabic*)]
\item \emph{Bounds with built-in slack survive under Almost-ETH.} Bounds of the form $n^{\log^{1-o(1)}n}$ or
$2^{n^{1-o(1)}}$ need only Almost-ETH, and so they survive under $\lenETH{C}$. Examples are the hardness of
computing the VC and Littlestone dimensions~\cite{MR17} and of robust proper learning of halfspaces with a
margin~\cite{DKM19}. The hardness of proper learning of decision trees in~\cite{ABF+08} also has a hypothesis
of this form.
\item \emph{Bounds from near-linear reductions lose a polylogarithmic factor in the exponent.} This covers the
exact training of ReLU networks and the training of two or more ReLUs~\cite{GKMR21}, proper learning of
decision trees with queries~\cite{KST23focs}, whose $\tilde O(n^2)$ reduction gives $2^{\sqrt N/\polylog N}$, the
computational--statistical tradeoffs of~\cite{BKST25}, and the ETH-based inapproximability of the VC
dimension~\cite{Man23}. Bounds proved from Gap-ETH through a near-linear PCP join this group through
\cref{cor:gapsat}. The route from ETH through nearly-linear PCPs is the one used in~\cite{DKM19,GKMR21,Man23};
the new point is that its hypothesis survives.
\item \emph{Bounds whose parameter is $O(\log\log N)$ keep almost nothing.} Examples are the bounds
$n^{\tilde\Omega(\log\log s)}$ for proper learning of decision trees of size $s$~\cite{KST23soda} and
$N^{\Omega(\log\log N)}$ for partial MCSP and MFSP~\cite{Ila20,Ila21}. Under $\lenETH{C}$ they keep only a
$(\log\log N)^{-C-O(1)}$ fraction of their exponent, so they remain superpolynomial only for small $C$.
\item \emph{Bounds from other hypotheses survive verbatim.} Consistency and proper learning of $k$-juntas
need time $n^{k-o(1)}$ under CNF-SETH, because $k$-Dominating Set, which needs this time under
CNF-SETH~\cite{PW10}, is a special case of $k$-junta consistency. Label the indicator of each closed
neighborhood $1$ and the all-zero example $0$. A junta on a set $J$ separates each neighborhood from the
zero example only if $J$ meets the neighborhood, so $J$ dominates the graph; conversely, the disjunction of
a dominating set is consistent. ReLU training is W[1]-hard in the dimension $d$ and needs time $n^{\Omega(d)}$
under the hypothesis that unweighted $k$-Clique has no $n^{o(k)}$ algorithm~\cite{FHN22}. The inapproximability of the VC
dimension also follows from planted-clique hypotheses~\cite{Man23}. The bounds for partial MCSP survive if
one takes the hardness of $k\times k$ Permutation Clique, $2^{\Omega(k\log k)}$, as a hypothesis of its
own~\cite{LMS18s}.
\item \emph{Bounds from parameterized gap hypotheses have no replacement yet.} Gap-ETH gave $n^{o(k)}$ lower
bounds for parameterized label cover, which underlie the bounds of~\cite{DKM20,KST24focs}. \Cref{cor:gapsat}
gives gap hardness without a parameter, and re-deriving these bounds is open.
\item \emph{Polynomial-time bounds through Orthogonal Vectors keep their statement but change their basis.}
These are $n^{2-o(1)}$ bounds stated under SETH, and the new algorithms give nothing subquadratic for OV.
Bounds whose proofs need sparsification, typically through OV in dimension $\Theta(\log n)$, now rest on the
low-dimensional OV hypothesis alone. They include the thresholds for fast attention and its gradients at
entries of size $\sqrt{\log n}$~\cite{AS23,AS24grad} and its tensor version~\cite{AS24tensor}, the transition for
Gaussian kernel density estimation~\cite{AA22}, the dichotomy for linear algebra on geometric
graphs~\cite{ACSS20}, and the hardness of approximate nearest neighbors and maximum inner
product~\cite{Rub18,ARW17}. Bounds proved for every $d=\omega(\log n)$ by reductions polynomial in $d$, such as
those for kernel methods and neural-network ERM~\cite{BIS17}, self-attention~\cite{KWH23} and hierarchical
clustering~\cite{ACH19}, hold under CNF-SETH for $d=\polylog n$, through the reduction of~\cite{Wil05} with
polynomially many clauses. Bounds stated under \#SETH, such as the tight treewidth bounds for counting
list homomorphisms~\cite{FMR22}, survive under \#CNF-SETH exactly when their reductions start from CNF-SAT
without sparsification. Bounds based on unweighted $k$-Clique are unaffected.
\end{enumerate}

Two more bounds have lost their basis. The bound for the Viterbi algorithm~\cite{BT17} rests on APSP and
Max-Weight $k$-Clique. Alman and Vassilevska Williams~\cite{AVW26} refute both, along with 3SUM, in the same month
as the refutation of ETH and by a different method, an algorithm for thin matrix products. The single-ReLU bound
of~\cite{GKMR21} rests on a hypothesis about Densest $k$-Subgraph on bounded-degree graphs, a sparse problem, and
\cref{sec:relu} shows that this hypothesis is false.

\subsection{The dense side: juntas and DNF}\label{sec:dnf}

Juntas are the canonical non-local class: whether a description selects a variable affects the label
of every example. The lower bound for juntas in group~(4) therefore fits the locality principle. Proper
DNF learning shows the same contrast inside one reduction. Pitt and Valiant~\cite{PV88} reduce graph
$k$-coloring to $k$-term DNF consistency in dimension $n$, with one coordinate for each vertex. Graph
$k$-coloring is now subexponential~\cite[Corollary~1.3]{OAI26}, so the instances of this reduction are
easy. The same reduction applied to \emph{hypergraphs} with edges of unbounded size survives: under
CNF-SETH, consistency for $k$-term DNF in dimension $n$ needs time $2^{(1/2-\gamma)n}$
(\cref{prop:dnf} in \cref{app:ledger}).

\subsection{The single-ReLU bound}\label{sec:relu}

Goel, Klivans, Manurangsi and Reichman~\cite{GKMR21} train one ReLU with weights in the unit ball to additive
error $\eps$ in time $2^{O(1/\eps^2)}\poly(n,m)$. They prove that time $2^{o(1/\eps^2)}\poly(n,m)$ is impossible under
their Hypothesis~1: for every constant $C\ge1$ there are $\delta>0$ and $d$ such that no algorithm in time
$O(2^{\delta N})$ distinguishes, on graphs with $N$ vertices and maximum degree $d$, whether the densest
$k$-vertex subgraph has at least $\xi$ edges or fewer than $\xi/C$ edges.

This hypothesis is false. Tracking the size of a vertex set and the number of edges inside it takes two
counters. One of them fits into the truncated ring of \cref{fact:contract}. A Kronecker substitution of the
other would need truncation order $\Theta(N^2)$, beyond the range of that theorem. Instead, we evaluate the second
counter at the integer points $0,\dots,D$ and recover its coefficients by interpolation. For $t\ge1$, dividing by
$t!$ costs fewer than $t$ bits of $2$-adic precision, and the precision allowed by \cref{fact:contract} is linear.

\begin{restatable}[Two counters]{lemma}{lemcounters}\label[lemma]{lem:counters}
Let $\Phi$ be a factor graph on $n$ Boolean variables, of arity at most $a$, whose table entries are $0$ or
monomials $V^{e}U^{r}$ with integers $e,r\ge0$, computable in polynomial time. For an assignment $x$ that
avoids the entries $0$, let $A(x)$ and $B(x)$ be the sums of the exponents $e$ and $r$ over the factors. Suppose
that $A(x)<\ell$ and $B(x)\le D$ for all such $x$, and let $s$ be an integer with
$s\ge\max\{4\|\Phi\|,n+D+1,\ell,2\}$ and $a\le s^{9/10}$. Then the number $c_{i,j}$ of such $x$ with $A(x)=i$ and
$B(x)=j$ can be computed deterministically, for all $i$ and $j$, in time
$\poly(s+|\Phi|)\cdot2^{O(s/\sqrt{\log s})}$.
\end{restatable}

\begin{proof}[Proof sketch]
For each $u\in\{0,\dots,D\}$, replace $U$ by $u$ and compute the partition function over $\Ring_{P,\ell}$ with
$P=n+D+1$ by \cref{thm:sumproduct}. The coefficient of $V^i$ is $g_i(u)$ modulo $2^P$, where
$g_i(u)=\sum_jc_{i,j}u^j$. In the basis of falling factorials, $g_i=\sum_tb_t\,u(u-1)\cdots(u-t+1)$ with integers
$b_t$, and the $t$-th forward difference of $g_i$ at $0$ is $t!\,b_t$. By Legendre's formula, $2^{t}$ does not divide
$t!$ for $t\ge1$, so $b_t$ is determined modulo $2^{n+1}$. The $c_{i,j}$ are integer combinations of the $b_t$, and
$0\le c_{i,j}\le2^n$ (\cref{app:ledger}).
\end{proof}

\begin{restatable}[Densest $k$-Subgraph]{proposition}{propdks}\label[proposition]{prop:dks}
Given a graph with $N\ge1$ vertices and $M$ edges, the number of $k$-vertex subsets that induce exactly $j$
edges can be computed, for all $k$ and $j$, deterministically in time
$\poly(N+M)\cdot2^{O(s/\sqrt{\log s})}$ with $s=4(N+2M)$, and a densest $k$-vertex subset can be found in the same
time. On graphs of maximum degree $d=O(1)$ the time is $2^{O(N/\sqrt{\log N})}$, and it is $2^{o(N)}$ for
$d=o(\sqrt{\log N})$. Hence Hypothesis~1 of~\cite{GKMR21} is false.
\end{restatable}

\begin{proof}[Proof sketch]
Each vertex is a variable with the table $(1,U)$, and each edge a factor with the entry $V$ on $(1,1)$ and $1$
elsewhere. Then $A(x)$ is the number of edges inside the chosen set and $B(x)$ is its size, and
\cref{lem:counters} applies with $\ell=M+1$ and $D=N$ (\cref{app:ledger}).
\end{proof}

The same lemma gives the joint error profile of a sample split into two parts, in the time of \cref{lem:profile}
up to a constant in $s$. So it gives exact empirical risk minimization for local classes under a bound on the
errors on one part, as in Neyman--Pearson classification or under a constraint for a protected group.
Concurrently, Bhattacharjee~\cite{Bha26} carries several counters through the interpolation algorithm
of~\cite{OAI26} over $\mathbb Q$, at the rate $(\log\log n)^2/\sqrt{\log n}$, which also allows polynomially large
weights. That route gives the joint profile of size and cut~\cite[Corollary~6.4]{Bha26}, and, with the edge factor
above, the counts of \cref{prop:dks} at that rate; \cite{Bha26} does not consider Densest $k$-Subgraph or ReLUs.

So the bound for one ReLU has lost its proof, and with it the separation between proper and improper agnostic
learning of one ReLU in~\cite{GKMR21}. Two statements remain: the reduction of~\cite{GKMR21} from Densest
$k$-Subgraph with its rate made explicit, and a weaker bound from their reduction from Set Cover, which has
polynomial size and inverse-polynomial additive gap.

\begin{restatable}[One ReLU after the refutation]{proposition}{proprelu}\label[proposition]{prop:relu}
Let $C_*$ be the constant gap used in the proof of~\cite[Theorem~3]{GKMR21}. Consider algorithms that train one
ReLU with weights in the unit ball to additive error $\eps$, for all given $\eps>0$.
\begin{enumerate}[label=(\alph*)]
\item If, for some $a>0$ and some constants $d$ and $\lambda>0$, no algorithm distinguishes the two cases of the gap
problem above with $C=C_*$ and $k\ge\lambda N$ in time $2^{N/(\log N)^a}$, then for every $\theta>0$ no such training
algorithm runs in time $2^{(1/\eps^2)/(\log(1/\eps))^{a+\theta}}\poly(n,m)$.
\item Under Almost-ETH, no such training algorithm runs in time $2^{(1/\eps)^{\alpha}}\poly(n,m)$, for any
$\alpha<1/9$.
\end{enumerate}
\end{restatable}

\begin{proof}[Proof sketch]
For~(a), the reduction of~\cite{GKMR21} maps a graph with $N$ vertices and degree $d$, with $k\ge\lambda N$, to an
instance of size $\poly(N)$ with $\eps=\Theta_{d,\lambda}(1/\sqrt N)$. For~(b), a 3-CNF on $n_0$ variables is a Set
Cover instance of polynomial size, and the reduction of~\cite{GKMR21} from Set Cover, normalized to the unit ball, has
an additive gap of $\Omega(n_0^{-9})$ (\cref{app:ledger}).
\end{proof}

By \cref{prop:dks}, the hypothesis of part~(a) fails for $a<1/2$. It is open for $a\ge1/2$, and it stands on its own:
the hardness of approximating Densest $k$-Subgraph from hypotheses about SAT~\cite{Man26} excludes polynomial time,
not time $2^{N/\polylog N}$. The restriction to $k\ge\lambda N$ comes from the reduction, whose gap shrinks with $k$;
\cite{GKMR21} treat $k=o(N)$ by enumerating subsets, which takes time $2^{o(N)}$ but not $2^{N/\polylog N}$. Whether
one ReLU can be trained in time $2^{o(1/\eps^2)}\poly(n,m)$ is now open (\cref{prob:relu}).

\section{Related work}\label{sec:related}

\paragraph{The refutation.}
The two refutations~\cite{OAI26,Cla26} appeared within days of each other. Within a day, Aaronson~\cite{Aar26}
and Manurangsi~\cite{Man26} proposed the replacements Weak ETH and Almost-ETH, which have polynomial slack.
Chen~\cite{Che26} applied the contraction theorem of~\cite{OAI26} to the smallest grammar problem.
Concurrently with this paper, Bhattacharjee~\cite{Bha26} ran the interpolation algorithm of~\cite{OAI26} over
commutative $\mathbb Q$-algebras, with consequences for sparse Max-SAT, partition functions and codes; its error
profiles overlap with \cref{lem:profile} and its joint profiles with \cref{lem:counters}, at a slightly weaker rate.
In the same month, by a different method,
Alman and Vassilevska Williams~\cite{AVW26} refuted the 3SUM and APSP hypotheses.

\paragraph{Fine-grained hypotheses.}
ETH and SETH are due to Impagliazzo and Paturi~\cite{IP01}, and the sparsification lemma to Impagliazzo,
Paturi and Zane~\cite{IPZ01}. The duality between clause width and clause density is due to Calabro,
Impagliazzo and Paturi~\cite{CIP06}. The CNF form of SETH and the problems equivalent to it are studied
in~\cite{CDL+16,PW10}, the counting versions in~\cite{DHM+14}, NSETH in~\cite{CGI+16}, and Gap-ETH
in~\cite{Din16,MRa17,CCK+20}. The Max-SAT hypotheses are from~\cite{LVWW18,AVW20}, and the classification
of~\cite{BCFK22} builds on them. Hypotheses with polylogarithmic slack in the input length appear
in~\cite{CRTY23}, and the measurement of SAT by instance length goes back to~\cite{SH90}. Before 2026, the
best algorithms for SAT by length~\cite{Hir00,Wah05,CL09,PX23}, by number of clauses~\cite{CXZ21}, and for
\#SAT~\cite{IMP12,CW21} saved constant or $1/O(k)$ factors in the exponent. The Super-Strong
ETH~\cite{VW21} conjectured that the saving $1/O(k)$ for $k$-SAT was optimal. Quasi-linear PCPs are due to
Ben-Sasson and Sudan and to Dinur~\cite{BS08,Din07}; Bafna, Minzer, Vyas and Yun obtain small
soundness~\cite{BMVY25}.

\paragraph{Hardness of learning.}
NP-hardness of proper learning goes back to Pitt and Valiant~\cite{PV88} and Blum and
Rivest~\cite{BR92}; see also~\cite{ABF+08}. Recent conditional bounds concern decision
trees~\cite{KST23soda,KST23focs,KST24focs}, MCSP and learning programs~\cite{Ila20,Ila21,Hir22}, and neural
networks~\cite{GKMR21,FHN22}. Others concern the VC dimension~\cite{MR17,Man23,FGMT25}, robust learning of
halfspaces~\cite{DKM19,DKM20}, parameterized learning~\cite{AKL07,BGS23}, and computational--statistical
tradeoffs~\cite{BKST25}. Decision trees can be learned properly with queries in time
$n^{O(\log\log n)}$~\cite{BLQT21}, and training neural networks is $\exists\mathbb R$-complete~\cite{AKM21,BHJ+23}.
ETH-based bounds also exist for unsupervised learning, for example for nonnegative matrix
factorization~\cite{AGKM12} and for $k$-means and $k$-median clustering in low
dimension~\cite{CdMRR18,CKSS26}; the transfer rule of \cref{sec:transfer} applies to them. Daniely, Linial
and Shalev-Shwartz~\cite{DLSS13} studied halfspaces on sparse data and showed that more data can speed up
improper learning; we study the complementary exponential-time regime of proper learning. SETH-based
quadratic bounds in machine learning
include~\cite{BIS17,KWH23,AS23,AS24grad,AS24tensor,AY25,ACSS20,AA22,Rub18,ARW17,ACH19}. \Cref{sec:ledger}
classifies these results.

\paragraph{Counting, inference and permutations.}
The halving algorithm goes back to Barzdin and Freivald and to Littlestone~\cite{BF72,Lit88}, and
query-by-committee to Seung, Opper and Sompolinsky and to Freund et al.~\cite{SOS92,FSST97}. Sampling by
self-reducibility is due to Jerrum, Valiant and Vazirani~\cite{JVV86}. Approximate counting gives efficient
halving for total orders~\cite{GRS93} and efficient query-by-committee for convex version
spaces~\cite{GNT05}. Counting assignments by their weight goes back to Williams' algorithm for
Max-2-CSP~\cite{Wil05}. The exponential mechanism is due to McSherry and Talwar~\cite{MT07}, and its use as a
generic private learner to Kasiviswanathan et al.~\cite{KLN+11}. Treewidth lower bounds for inference are
in~\cite{CSH08,KB09,KBG10}, building on Marx~\cite{Mar10}. CNF-SAT-based treewidth lower bounds for graph
problems are in~\cite{LMS18tw}, and tight treewidth bounds for counting list homomorphisms are stated under
\#SETH in~\cite{FMR22}. Knowledge compilation needs size $2^{\Omega(\tw)}$ for structured DNNF~\cite{ACMS20}
and $2^{\Omega(n)}$ for every DNNF on suitable expanders~\cite{BCMS14,BCMS16}. Tree-decomposition contraction
is the standard way to evaluate tensor networks~\cite{MS08,KCMR19,DDV19}; the contraction-tree lower bounds
of~\cite{AKK22} are discussed in~\cite{Cla26}. Learning to order is Feedback Arc Set~\cite{CSS99}, which has a
$2^n$ dynamic program~\cite{BFK+12}, and permutation problems have $2^{\Omega(k\log k)}$ lower bounds from
ETH~\cite{LMS18s,CFG+17}.

\section{The permutation obstacle and open problems}\label{sec:outlook}

\subsection{The permutation obstacle}\label{sec:permutation}

Everything above concerns classes with discrete descriptions. With real-valued parameters, a local
class on sparse data can encode a different kind of problem.

\begin{restatable}[ERM for halfspaces on difference vectors]{proposition}{propfas}\label[proposition]{prop:fas}
Let $G=([n],A)$ be a digraph with nonnegative arc weights $\mathrm{wt}$. Consider the sample
$S_G=\{(e_i-e_j,1):(i,j)\in A\}$, in which the example of the arc $(i,j)$ has weight $\mathrm{wt}(i,j)$, and
homogeneous halfspaces $h_w(x)=\ind[\langle w,x\rangle>0]$ with $w\in\R^n$. Then the minimum over $w$ of
the weighted error $\sum_{(i,j)\in A}\mathrm{wt}(i,j)\,\ind[h_w(e_i-e_j)=0]$ is the minimum weight of a
feedback arc set of $G$.
\end{restatable}

This is the classical connection between learning to order and Feedback Arc Set~\cite{CSS99}, in the
language of halfspaces. The correctly classified arcs satisfy $w_i>w_j$, so they form an acyclic set.
Conversely, a topological order of the arcs outside a feedback arc set gives a $w$ that classifies all of
them correctly (\cref{app:ledger}). With negative examples as well, ERM becomes a weak-order variant of
Feedback Arc Set, and the discussion below applies to it unchanged.

Feedback Arc Set has a $2^n\poly(n)$ dynamic program~\cite{BFK+12}. An algorithm in time $(2-\gamma)^n$ is a
long-standing open problem, while $(1+\eps)$-approximation is possible in time
$(2-\gamma_\eps)^n$~\cite{BFIS25}. The classical ETH-based lower bound for Feedback Arc Set came from linear
reductions from bounded-width problems, so it now has no basis. Yet no $2^{o(n)}$ algorithm follows from
the new algorithms. The ETH-based $2^{\Omega(k\log k)}$ lower bounds for permutation
problems~\cite{LMS18s,CFG+17} have lost their basis as well, and they now stand as a hypothesis of their
own. Bounds for Hamiltonicity derived from CNF-SAT survive~\cite{CKN18}, while sparse and undirected
instances of Hamiltonicity and the Traveling Salesperson Problem beat $2^n$~\cite{BHKK12,Bjo14}. For rank
aggregation, Kemeny's rule and Feedback Arc Set on tournaments take time
$2^{O(\sqrt{\mathrm{OPT}})}$~\cite{KaSc10}.

The natural Boolean encodings of Feedback Arc Set use either $\Theta(n\log n)$ bits or $\Theta(n^2)$ bits. The
first records the positions in an order, which gives locality $\Theta(\log n)$. The second records the
pairwise orders, with transitivity constraints. Hamiltonian Cycle and the Traveling Salesperson Problem
behave in the same way. In the language of this paper, real-valued parameters turn ERM on sparse data
into a \emph{permutation problem}, whose natural encodings have logarithmic locality. That is the open
window of the first transition, where neither the new algorithms nor CNF-SETH decide the complexity.

\subsection{Open problems}\label{sec:open}

\begin{problem}[The locality window]\label{prob:window}
Consistency for $\kappa$-local classes is subexponential for $\kappa\ll(\log N)^{1/4}$ and CNF-SETH-hard for
$\kappa\gg\log N$ (\cref{thm:realizable,thm:barrier}). By \cref{thm:equivalence}, closing this window is the
same as determining the complexity of $k$-SAT for $k=(\log n)^{\Theta(1)}$. Can \#$k$-SAT with $k=\sqrt{\log
n}$ be solved in time $2^{o(n)}$?
\end{problem}

\begin{problem}[Constant accuracy beyond $\sqrt{\log N}$]\label{prob:constacc}
At a constant accuracy $\eps\le\eps_0$ and locality $\kappa\le(\log N)^{1/2-\theta}$, the exponent of proper
learning is $O(N/(\log N)^\theta)$ (\cref{thm:moderate}), and under $\lenETH{C}$ it is at least
$N/(\log N)^{C+\beta+1}$ for $\LD_3$ (\cref{thm:constacc}). For $\kappa\ge\sqrt{\log N}$, is it still $N/\polylog
N$, or does it reach $(1-o(1))N$ at $\kappa=K\log N$? A $(1-o(1))N$ lower bound at constant accuracy needs
gap hardness on instances with $(1+o(1))N$ variables.
\end{problem}

\begin{problem}[The agnostic window]\label{prob:agnostic}
For constant $\kappa$, the exponent of proper agnostic learning is $O(N/\sqrt{\log N})$ at constant accuracy
(\cref{thm:agnostic}), at least $N/\polylog N$ there under $\lenETH{C}$ (\cref{thm:constacc}), and
$(1-o(1))N$ at accuracy $N^{-3}/8$ under the Max-3-SAT Hypothesis (\cref{thm:accbarrier}). How does it grow
for $\eps=N^{-c}$ with $0<c<3$?
\end{problem}

\begin{problem}[The treewidth window]\label{prob:treewidth}
Determine the complexity of exact inference for bounded-degree models with $\tw\sqrt{\log\tw}\le n\le\tw^{O(1)}$
(\cref{cor:twtransition}). By \cref{sec:inflower}, this is the complexity of \#SAT on formulas with $N$
variables and length between $N\sqrt{\log N}$ and $N^{O(1)}$.
\end{problem}

\begin{problem}[Permutations]\label{prob:fas}
Can Feedback Arc Set, that is, ERM for real-valued homogeneous halfspaces on positive examples of the form
$e_i-e_j$, be solved in time $2^{o(n)}$? Even time $(2-\gamma)^n$ is open~\cite{BFIS25}. Does a hypothesis
about permutation problems, such as the one of~\cite{LMS18s}, follow from a hypothesis about SAT?
\end{problem}

\begin{problem}[Improper learning]\label{prob:improper}
The new algorithms evaluate signed sums of tensor networks and low-degree interpolants. Do such
representations, used as \emph{hypothesis classes}, give new improper learners for dense classes, as
polynomial threshold functions did for DNF~\cite{KS04}?
\end{problem}

\begin{problem}[One ReLU]\label{prob:relu}
Training one ReLU with weights in the unit ball to additive error $\eps$ takes time
$2^{O(1/\eps^2)}\poly(n,m)$~\cite{GKMR21}, and under Almost-ETH it needs time $2^{(1/\eps)^{1/9-o(1)}}$
(\cref{prop:relu}). What is the exponent of $1/\eps$?
\end{problem}

\subsection{Conclusion}\label{sec:conclusion}

The refutation of ETH is a statement about sparse, bounded-width structure, and learning inherits it
through locality. Accuracy decides which form of SAT governs learning: consistency is SAT by the number of
variables, and constant-accuracy learning is SAT by the length of the formula. Where examples are dense,
where agnostic learning must reach inverse-polynomial accuracy, and where a model may be polynomially
larger than its treewidth, the surviving hypotheses keep the old exponents. The boundary lies at
logarithmic locality, between fixed-width and unbounded-width SAT, and the permutation problems of
learning to order lie inside it.

\newcommand{\etalchar}[1]{$^{#1}$}

\clearpage
\appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\section{Roadmap of the appendix}\label{app:roadmap}

The appendix contains the full proofs of the results of the main text, in the order of the sections, and
ends with a table of notation. Three short results are proved where they are stated: \cref{lem:vscnf},
\cref{cor:kdep} and \cref{cor:sparsemaxsat}. \Cref{fig:dependency} shows how the results depend on each
other.

\Cref{app:engine} builds the engine. It writes a factor graph as a tensor network (\cref{lem:fg2tn}). The
contraction theorem of~\cite{OAI26} then gives the sparse sum-product theorem (\cref{thm:sumproduct}), and
this theorem gives the exact error profiles (\cref{lem:profile}). Later sections use these results for
sample-sensitive learning, ERM, the exponential mechanism and inference.

\Cref{app:locality} proves \cref{thm:A}. \Cref{app:transfer} proves the realizable transfer
(\cref{thm:realizable}). \Cref{app:gadget} builds the perceptron gadget (\cref{lem:gadget}) and proves that
proper learning is equivalent to bounded-width SAT (\cref{thm:equivalence}). \Cref{app:widthred} reduces
CNF-SAT to $k$-SAT with $k=O(\log n)$ (\cref{lem:widthred}). \Cref{app:loghard} uses this reduction to
prove the hardness at logarithmic locality (\cref{thm:barrier}) and the data-sparsity transition
(\cref{cor:sparsity}). \Cref{app:moderate} proves sample-sensitive realizable learning
(\cref{thm:moderate}), which moves the threshold to $\sqrt{\log N}$ at constant accuracy.

\Cref{app:accuracy} proves \cref{thm:B}. \Cref{app:erm} computes exact ERM from the error profile
(\cref{thm:erm}) and then treats consistency by length (\cref{cor:ermlen}), agnostic learning
(\cref{thm:agnostic}) and sparse Max-CSP (\cref{cor:maxcsp}). \Cref{app:expmech} proves exact private
learning with the exponential mechanism (\cref{thm:expmech}). \Cref{app:pcp} turns a short PCP into an
$\LD_3$ sample (\cref{lem:pcp2ld}). This gives the hardness at constant accuracy (\cref{thm:constacc}), the
two-way reduction between learning at constant accuracy and SAT by length (\cref{cor:satlen}) and Gap-3-SAT
under $\lenETH{C}$ (\cref{cor:gapsat}). \Cref{app:accbarrier} proves the hardness at inverse-polynomial
accuracy (\cref{thm:accbarrier}).

\Cref{app:treewidth} proves \cref{thm:C}. It starts with exact inference (\cref{thm:inference}) and its
separation from elimination and compilation (\cref{cor:separation}). OR-chains with copied variables
(\cref{lem:chain}) then give inference by length (\cref{cor:inflen}) and the lower bound under \#CNF-SETH
(\cref{thm:inflower}). The section ends with the treewidth transition (\cref{cor:twtransition}).

\Cref{app:ledger} contains the proofs for the ledger and the permutation obstacle. The branching procedure
of \cref{app:widthred} and the counting algorithm of~\cite{Cla26} show that sparse CNF-SAT is subexponential
(\cref{prop:sparsecnf}), and \cref{prop:dnf} gives the bound for proper $k$-term DNF learning under
CNF-SETH. The two-counter lemma (\cref{lem:counters}) gives the counts for Densest $k$-Subgraph, which
refute the hypothesis behind the single-ReLU bound (\cref{prop:dks}). \Cref{prop:relu} records what remains
of that bound, and \cref{prop:fas} shows that ERM for halfspaces on difference vectors is weighted Feedback
Arc Set.

\Cref{app:notation} lists the global symbols and where each one is defined.

\paragraph{How to read the proofs.}
We write the proofs in the structured style of Lamport~\cite{Lam95,Lam12}. A proof is a list of numbered
steps, and $\pflab{k}{j}$ is the $j$-th step at level $k$. Each step states a claim, and a proof of the
claim follows it. This proof is a short paragraph or a list of steps at the next level. The last step of
each list, \textsc{q.e.d.}, proves the goal of the list from the earlier steps. \textsc{Assume} and
\textsc{Prove} state the hypothesis and the goal of a step, \textsc{Let} introduces a symbol, and
\textsc{Case} marks one case of a case split. A reader who wants only the main idea can read the level-1
steps and skip their proofs. Each restated result keeps its number from the main text.

\begin{figure}[t]
\centering
\IfFileExists{figs/fig_dependency.pdf}{\includegraphics[width=\linewidth]{figs/fig_dependency.pdf}}{\fbox{dependency graph}}
\caption{Dependencies between the results. An arrow from $X$ to $Y$ means that the proof of $Y$ cites $X$,
after transitive reduction. Dashed frames mark imported theorems, thick frames mark the main theorems,
and hypotheses are not drawn. \Cref{thm:accbarrier}, \cref{prop:relu} and \cref{prop:fas} use no other
result of this paper.}
\label{fig:dependency}
\end{figure}
\newpage

\section{Proofs for Section~\ref{sec:prelim}: the engine}\label{app:engine}

\begin{lemma}[Factor graphs as tensor networks]\label[lemma]{lem:fg2tn}
Let $\Phi$ be a factor graph of arity at most $a$ whose scopes are all nonempty, and let $u$ be the
number of variables in no scope. There is a bipartite Boolean tensor network $G_\Phi$ with at most
$4\|\Phi\|$ edges, at most $4\|\Phi\|$ vertices and maximum degree at most $\max\{a,3\}$, such that
$Z(\Phi)=2^{u}\cdot\mathrm{contraction}(G_\Phi)$. Every entry of $G_\Phi$ is either an entry of some table
$\psi_f$ or an element of $\{0,1\}$. The network can be built in time polynomial in the size of $\Phi$.
\end{lemma}

\begin{proof}[Proof of \cref{lem:fg2tn}]
\begin{steps}
\step{1}{1} \Let $G'$ be the following tensor network. Each factor $f$ is a vertex with one edge
(a \emph{port}) for each variable of $I_f$ and with tensor $\psi_f$. Each variable $v$ of degree
$\deg(v)\ge1$ gets a \emph{gadget} attached to its $\deg(v)$ ports:
\begin{itemize}
\item if $\deg(v)=1$, one vertex with the unary tensor $(1,1)$;
\item if $\deg(v)=2$, one vertex with the binary equality tensor;
\item if $\deg(v)\ge3$, a tree with $\deg(v)-2$ vertices of degree $3$, each with the ternary equality
tensor, whose $\deg(v)$ leaf edges are the ports of $v$ and which has $\deg(v)-3$ internal edges.
\end{itemize}
Then, for every variable $v$ and every assignment of its ports, the sum over the internal edges of its
gadget of the product of the gadget tensors is $1$ if all ports of $v$ carry the same bit, and $0$
otherwise.
\pf For $\deg(v)\le2$ this is the definition of the tensor. For $\deg(v)\ge3$, a product of ternary
equality tensors is nonzero only if every gadget vertex sees one bit on all three of its edges. The tree
is connected, so then all its edges carry one bit. Conversely, the constant assignment gives the product
$1$. So the sum is $1$ if the ports agree and $0$ otherwise.

\step{1}{2} $Z(\Phi)=2^u\cdot\mathrm{contraction}(G')$.
\pf By \sref{1}{1}, an assignment of the ports contributes to the contraction only if, for every
variable, all ports of the variable carry the same bit, and then it contributes exactly once. These
assignments correspond bijectively to the assignments $x$ of the $n-u$ variables that lie in some
scope, and their product is $\prod_f\psi_f(x|_{I_f})$. Each variable in no scope contributes the factor
$2$ to $Z(\Phi)$.

\step{1}{3} Subdividing every edge of $G'$ by a new vertex with the binary equality tensor gives a
bipartite network $G_\Phi$ with the same contraction.
\pf A new vertex forces its two edges to carry the same bit, so the assignments with nonzero product
correspond bijectively to those of $G'$, with the same product. Old vertices form one side and new
vertices the other.

\step{1}{4} The network $G_\Phi$ has at most $4\|\Phi\|$ edges, at most $4\|\Phi\|$ vertices, and maximum
degree at most $\max\{a,3\}$.
\pf A variable $v$ has $\deg(v)$ ports and at most $\deg(v)$ internal edges, so $G'$ has at most
$2\|\Phi\|$ edges, and $G_\Phi$ has at most $4\|\Phi\|$. The network $G'$ has $|\cF|\le\|\Phi\|$ factor
vertices, because every scope is nonempty, and at most $\sum_v\deg(v)=\|\Phi\|$ gadget vertices. The
subdivision adds at most $2\|\Phi\|$ vertices. Factor vertices have degree $|I_f|\le a$, gadget vertices
have degree at most $3$, and subdivision vertices have degree $2$.

\qedstep{1}{5}
\pf By \sref{1}{2}, \sref{1}{3} and \sref{1}{4}. All entries are table entries or bits, and the
construction takes polynomial time.
\end{steps}
\end{proof}

\thmsumproduct*

\begin{proof}[Proof of \cref{thm:sumproduct}]
\begin{steps}
\step{1}{1} \Let $\cF_0$ be the factors with empty scope, and let $\Phi'$ be $\Phi$ without them. Then
$Z(\Phi)=\bigl(\prod_{f\in\cF_0}\psi_f\bigr)\cdot Z(\Phi')$.
\pf A factor with empty scope contributes the same constant to every term.

\step{1}{2} \Case $\|\Phi'\|=0$. Then $Z(\Phi')=2^n$, and the theorem holds.
\pf Without factors every assignment contributes $1$.

\step{1}{3} \Case $\|\Phi'\|\ge1$. Then the network $G_{\Phi'}$ of \cref{lem:fg2tn} satisfies the
hypotheses of \cref{fact:contract} with the given $s$.
\pf It has at most $4\|\Phi'\|\le s$ edges and vertices. Here $s\ge4$, so $\lceil s^{9/10}\rceil\ge4$, and the
degree bound $\max\{a,3\}\le\lceil s^{9/10}\rceil$ follows from $a\le s^{9/10}$. The ring is $\Ring_{P,\ell}$
with $P,\ell\le s$. Each entry is a table entry, computable in polynomial time, or a bit. The
description of $G_{\Phi'}$ has polynomial size.

\qedstep{1}{4}
\pf In the first case use \sref{1}{2}. In the second, \cref{fact:contract} computes the contraction
of $G_{\Phi'}$ in time $\poly(s+|\Phi|)\cdot2^{O(s/\sqrt{\log s})}$ and polynomial space, by \sref{1}{3}.
Multiply by $2^u$ (\cref{lem:fg2tn}) and by the constants of \sref{1}{1} in $\Ring_{P,\ell}$.
\end{steps}
\end{proof}

\lemprofile*

\begin{proof}[Proof of \cref{lem:profile}]
\begin{steps}
\step{1}{1} \Let $R(S)=\bigcup_iR(x_i)$ and $n_S=|R(S)|\le\kappa m$. For $u\in\{0,1\}^{R(S)}$, \Let $\mathrm{mis}(u)$ be
the number of examples that a description extending $u$ misclassifies. Then $\mathrm{mis}(u)$ is well defined,
and $E_S(V)=2^{N-n_S}\sum_uV^{\mathrm{mis}(u)}$.
\pf The label $h_w(x_i)$ depends only on $w|_{R(x_i)}$, and $R(x_i)\subseteq R(S)$. Each $u$ has $2^{N-n_S}$
extensions.

\step{1}{2} \Let $\Phi_S$ be the factor graph on the variables $R(S)$ over $\Ring_{P,\ell}$ with
$P=n_S+1$ and $\ell=m+1$ and with one factor for each example $i$: scope $R(x_i)$, and table $1$ at the
patterns $\alpha$ with $f_{x_i}(\alpha)=y_i$ and $V$ elsewhere. Then $Z(\Phi_S)$ determines the integer
polynomial $\sum_uV^{\mathrm{mis}(u)}$.
\pf Each $u$ contributes $V^{\mathrm{mis}(u)}$. Because $\mathrm{mis}(u)\le m<\ell$, no term is truncated. Each coefficient is at
most $2^{n_S}<2^P$, so its residue modulo $2^P$ determines it.

\step{1}{3} The factor graph $\Phi_S$ satisfies the hypotheses of \cref{thm:sumproduct} with
$s=\max\{4\kappa m,m+1,\kappa^2\}$.
\pf The size is $\|\Phi_S\|\le\kappa m$, so $4\|\Phi_S\|\le s$. Also $P\le\kappa m+1\le s$, $\ell=m+1\le s$, and
$s\ge2$. The arity is at most $\kappa\le s^{1/2}\le s^{9/10}$. The entries take polynomial time.

\step{1}{4} Fixing a set of description bits to given values preserves \sref{1}{1}--\sref{1}{3}.
\pf Fixed bits in $R(S)$ restrict scopes and tables, and factors whose scope becomes empty are
constants (\cref{thm:sumproduct}). Each fixed bit outside $R(S)$ halves the factor $2^{N-n_S}$. Sizes,
$P$ and $\ell$ do not grow.

\qedstep{1}{5}
\pf By \sref{1}{2}--\sref{1}{4}, \cref{thm:sumproduct} computes the restricted profile in time
$\poly(N,m)\cdot2^{O(s/\sqrt{\log s})}$. Multiply by the power of $2$ from \sref{1}{1}.
\end{steps}
\end{proof}

\section{Proofs for Section~\ref{sec:locality}: the locality transition}\label{app:locality}

\subsection{Realizable transfer}\label{app:transfer}

\thmrealizable*

\begin{proof}[Proof of \cref{thm:realizable}]
\begin{steps}
\step{1}{1} For every $\kappa$-CNF $\Gamma$ on $w_1,\dots,w_N$ with $M'$ clauses, the number $\#\Gamma$ can
be computed deterministically in time $\poly(N,M')\cdot2^\kappa\cdot T_\kappa(N)$.
\begin{steps}
\step{2}{1} \Let $N'$ be the number of variables that occur in $\Gamma$. Then $\#\Gamma=2^{N-N'}\cdot\#'\Gamma$,
where $\#'\Gamma$ counts the satisfying assignments of the occurring variables.
\pf Each variable that does not occur doubles the count.
\step{2}{2} \Case $N'<16$ or $M'\le1$. Brute force over $2^{N'}$ assignments computes $\#'\Gamma$ in time
$\poly(N,M')\cdot2^{\max\{16,\kappa\}}$.
\pf If $M'\le1$, all occurring variables lie in one clause, so $N'\le\kappa$.
\step{2}{3} \Case $N'\ge16$ and $M'\ge2$. Then $\#'\Gamma$ can be computed in time
$\poly(N,M')\cdot T_\kappa(N)$.
\pf \Cref{fact:claude} with $k=\kappa$ and $n=N'\ge4$ takes time at most
$2^{C_1\kappa^2g(N')}\le2^{C_1\kappa^2g(N)}$, because $g$ is nondecreasing. Brute force takes time
$2^{N'}\poly(M')\le2^N\poly(M')$. Run the faster of the two.
\qedstep{2}{4}
\pf The two cases are exhaustive. Combine them with \sref{2}{1}.
\end{steps}

\step{1}{2} Part~\ref{it:count} holds.
\pf Build $\Gamma_S$ by \cref{lem:vscnf}, with $M'\le m2^\kappa$ clauses, and apply \sref{1}{1}.

\step{1}{3} Part~\ref{it:sample} holds.
\begin{steps}
\step{2}{1} \Let the algorithm fix $w_1,\dots,w_N$ in order. If $w_1,\dots,w_{i-1}$ are fixed to
$b_1,\dots,b_{i-1}$, it computes, for $b\in\{0,1\}$, the number $c_b$ of elements of $\VS(S)$ that extend
$(b_1,\dots,b_{i-1},b)$, and it sets $w_i=b$ with probability $c_b/(c_0+c_1)$.
\step{2}{2} Each count $c_b$ takes time $\poly(N,m)\cdot2^\kappa\cdot T_\kappa(N)$.
\pf The count $c_b$ is $\#\Gamma$ for $\Gamma_S$ plus at most $N$ unit clauses, which is a $\kappa$-CNF
because $\kappa\ge1$. Apply \sref{1}{1}.
\step{2}{3} Every $w\in\VS(S)$ is output with probability $1/|\VS(S)|$.
\pf The probability is a telescoping product of the ratios $c_{w_i}/(c_0+c_1)$, whose first denominator is
$|\VS(S)|$ and whose last numerator is $1$.
\qedstep{2}{4}
\pf By \sref{2}{2} and \sref{2}{3}, with $2N$ counts. The choice of $w_i$ takes one uniform integer $U$
below $c_0+c_1\le2^N$, and sets $w_i=0$ if and only if $U<c_0$. With fair coins, rejection sampling draws
such an integer with an expected number of $O(N)$ coins.
\end{steps}

\step{1}{4} Part~\ref{it:pac} holds.
\pf Draw $m=\lceil\mOcc\rceil$ examples. In the realizable case $\VS(S)\ne\emptyset$. Run the procedure of
\sref{1}{3}, but set $w_i$ to any $b$ with $c_b>0$; the result lies in $\VS(S)$. By
\cref{fact:samples}(a), its error is at most $\eps$ with probability at least $1-\delta$.

\step{1}{5} Part~\ref{it:halving} holds.
\pf In round $t$, with the examples $S_{t-1}$ of earlier rounds, compute
$c_b=|\VS(S_{t-1}\cup\{(x_t,b)\})|$ for $b\in\{0,1\}$ by part~\ref{it:count}, and predict a label $b$
with the larger count. After a mistake the version space keeps at most half of its elements. It starts
with at most $2^N$ elements, and in the realizable model it never becomes empty. So there are at most
$N$ mistakes.

\step{1}{6} If $\kappa=o((\log N)^{1/4}/\sqrt{\log\log N})$, then $2^\kappa\cdot T_\kappa(N)=2^{o(N)}$.
\pf Here $\kappa^2g(N)/N=\kappa^2\log\log N/\sqrt{\log N}=o(1)$, and $\kappa=o(N)$.

\qedstep{1}{7}
\pf By \sref{1}{2}--\sref{1}{6}.
\end{steps}
\end{proof}

\subsection{The perceptron gadget and the equivalence}\label{app:gadget}

\lemgadget*

\begin{proof}[Proof of \cref{lem:gadget}]
\begin{steps}
\step{1}{1} \Let the coordinates $1,\dots,N$ be \emph{variable coordinates} and $N+1,\dots,N+p$
\emph{padding coordinates}. \Let $S_F$ consist of the \emph{pinning examples} $e_{N+j}$ for $j\le p$ and,
for each clause $C$ with $r=|C|$ literals, the example $x_C$ defined as follows. On the variable
coordinates, $x_C$ has entry $+1$ at $i$ if $z_i\in C$, entry $-1$ if $\neg z_i\in C$, and $0$ elsewhere. On
the padding coordinates, $x_C$ has entry $+1$ at $N+1,\dots,N+r-2$ if $r\ge2$, entry $-1$ at $N+1$ if
$r=1$, and $0$ elsewhere. All labels are $1$.
\pf The clause is not tautological, so its $r$ literals are on $r$ distinct variables, and $x_C$ is well
defined. It uses at most $\max\{1,k-2\}=p$ padding coordinates.

\step{1}{2} Every example has support of size at most $\max\{2k-2,2\}$.
\pf A clause of width $r\ge2$ gives support $r+(r-2)\le2k-2$, a clause of width $1$ gives support $2$, and
a pinning example has support $1$.

\step{1}{3} A pinning example $e_{N+j}$ is consistent with $\sigma$ if and only if $\sigma_{N+j}=1$.
\pf Its label is $1$ and $\langle\sigma,e_{N+j}\rangle=\sigma_{N+j}$.

\step{1}{4} \Assume $\sigma_{N+1}=\dots=\sigma_{N+p}=1$. \Let $z_i=\ind[\sigma_i=1]$, and \Let $t$ be the number
of literals of $C$ that $z$ makes true. \Prove $\langle\sigma,x_C\rangle=2t-2$.
\pf On a variable coordinate of $C$, the product of the entry of $x_C$ and $\sigma_i$ is $+1$ for a true
literal and $-1$ for a false one, so the variable part is $t-(r-t)=2t-r$. The padding part is $r-2$: it
is a sum of $r-2$ ones if $r\ge2$, and it is $-1=r-2$ if $r=1$.

\qedstep{1}{5}
\pf By \sref{1}{3} and \sref{1}{4}, $\sigma$ is consistent with $S_F$ if and only if its padding is pinned
and $2t-2\ge0$, that is $t\ge1$, for every clause. This means that $z$ satisfies $F$. The map from pinned
$\sigma$ to $z$ is a bijection onto $\{0,1\}^N$, so $|\VS_{\BP}(S_F)|=\#F$. The construction takes polynomial
time, and \sref{1}{2} bounds the supports.
\end{steps}
\end{proof}

\thmequivalence*

\begin{proof}[Proof of \cref{thm:equivalence}]
\begin{steps}
\step{1}{1} Part (i) holds.
\pf \Cref{lem:vscnf} builds the $\kappa$-CNF $\Gamma_S$ on $N$ variables with at most $m2^\kappa$ clauses in
time $\poly(N,m)\cdot2^\kappa$, and $|\VS(S)|=\#\Gamma_S$. The assumed algorithm counts it in time
$T(N,m2^\kappa)$, because $T$ is nondecreasing.

\step{1}{2} Part (ii) holds.
\pf Let $F$ be a $k$-CNF on $N$ variables with $M$ clauses. Deleting tautological clauses changes neither
$\#F$ nor satisfiability. \Cref{lem:gadget} gives a sample of at most $M+k$ examples in dimension
$N+p\le N+k$, with supports of size at most $\max\{2k-2,2\}\le2k$, whose version space has size $\#F$. Count
it, or decide whether it is nonempty, in time $T'(N+k,M+k)$.

\step{1}{3} Part (iii) holds.
\begin{steps}
\step{2}{1} \Let $F$ be a $k$-CNF on $N$ variables with $M$ clauses, without tautological clauses, and
\Let $S_F$ be the sample of \cref{lem:gadget}, with $M+p\le M+k$ examples. \Let $\cD$ be the uniform
distribution on $S_F$. Run the learner on $\cD$ with $\eps=1/(2(M+k))$, simulating each example draw in
polynomial time, for at most $T'(N+k,2(M+k))$ steps. If it does not halt in time, reject; otherwise check
whether the output encodes a satisfying assignment.
\step{2}{2} If $F$ is satisfiable, the algorithm accepts with probability at least $2/3$.
\pf By \cref{lem:gadget}, $\cD$ is realizable. With probability at least $2/3$, the output $\sigma$ has
$\err_\cD(\sigma)\le\eps<1/(M+p)$. Errors under $\cD$ are multiples of $1/(M+p)$, so $\sigma$ is consistent with
every example, and by \cref{lem:gadget} it encodes a satisfying assignment.
\step{2}{3} If $F$ is unsatisfiable, the algorithm rejects.
\pf No assignment passes the check.
\qedstep{2}{4}
\pf By \sref{2}{2} and \sref{2}{3}, the error is one-sided. The learner runs in dimension $N+p\le N+k$
with $1/\eps=2(M+k)$, and each step costs at most $\poly(N,M)$ for the simulation.
\end{steps}

\qedstep{1}{4}
\pf By \sref{1}{1}--\sref{1}{3}.
\end{steps}
\end{proof}

\subsection{Width reduction}\label{app:widthred}

We use the branching procedure of Schuler~\cite{Sch05} in the form of~\cite[Section~3.2]{CIP06}. For
$k\ge1$, the procedure $\textsc{Reduce}_k(F)$ works as follows on a CNF $F$ without tautological
clauses. After every assignment it deletes satisfied clauses and removes false literals; no step creates
a tautological clause.
\begin{itemize}
\item If $F$ contains the empty clause, stop; this leaf contributes nothing. If $F$ has no clause of
width larger than $k$, output $F$ as a leaf.
\item Otherwise let $C$ be the first clause of width larger than $k$, and let $C'\subset C$ consist of its
first $k$ literals. Recurse on the \emph{left branch} $F_{\mathrm L}=(F\setminus\{C\})\cup\{C'\}$ and on
the \emph{right branch} $F_{\mathrm R}$, which is $F$ with the $k$ literals of $C'$ set to false.
\end{itemize}

\begin{claim}\label[claim]{cl:partition}
The satisfying assignments of $F$ are the disjoint union of those of $F_{\mathrm L}$ and of those of
$F_{\mathrm R}$ extended by the assignment that falsifies $C'$.
\end{claim}

\begin{proof}[Proof of \cref{cl:partition}]
\begin{steps}
\step{1}{1} Every satisfying assignment $x$ of $F$ lies in exactly one of the two sets.
\pf If $x$ satisfies $C'$, then $x$ satisfies $F_{\mathrm L}$, and $x$ does not falsify $C'$. If $x$
falsifies $C'$, then $x$ does not satisfy $F_{\mathrm L}$, and its restriction satisfies $F_{\mathrm R}$.
\step{1}{2} Every element of the two sets satisfies $F$.
\pf $F_{\mathrm L}$ implies $F$ because $C'\subseteq C$. An assignment that satisfies $F_{\mathrm R}$ and
falsifies $C'$ satisfies every clause of $F$.
\qedstep{1}{3}
\pf By \sref{1}{1} and \sref{1}{2}.
\end{steps}
\end{proof}

By induction, $\#F$ is the sum over the leaves of the number of satisfying assignments of the leaf
formula over the variables that are still free at the leaf, and $F$ is satisfiable if and only if some
leaf formula is.

\begin{claim}\label[claim]{cl:leaves}
Let $F$ have $n$ variables and $m$ clauses. Every leaf is reached along a path with at most $m$ left
branches and $r\le\lfloor n/k\rfloor$ right branches, and its formula is a $k$-CNF on at most $n-kr$
variables. At most $\binom{m+r}{r}$ leaves have exactly $r$ right branches.
\end{claim}

\begin{proof}[Proof of \cref{cl:leaves}]
\begin{steps}
\step{1}{1} Every path has at most $m$ left branches.
\pf A left branch replaces a clause of width larger than $k$ by one of width $k$. Right branches and
simplifications never widen or create a clause. So the number of clauses of width larger than $k$
drops at every left branch and never grows.
\step{1}{2} A path with $r$ right branches has $r\le n/k$, and its leaf has at most $n-kr$ free variables.
\pf Each right branch fixes $k$ free variables.
\step{1}{3} At most $\binom{m+r}{r}$ leaf paths have exactly $r$ right branches.
\pf Pad each such path with trailing left branches to length $m+r$. No leaf path is a prefix of another,
so two distinct paths with the same padding would be a prefix of one another. So the padding is
injective into the words of length $m+r$ with $r$ right branches.
\qedstep{1}{4}
\pf By \sref{1}{1}--\sref{1}{3}; a leaf formula has no clause of width larger than $k$.
\end{steps}
\end{proof}

\lemwidthred*

\begin{proof}[Proof of \cref{lem:widthred}]
\begin{steps}
\step{1}{1} \Let $F$ have $n$ variables and $m\le n^c$ clauses, none of them tautological, and \Let
$k=\lfloor K_0\log n\rfloor$. Run $\textsc{Reduce}_k(F)$, and solve each leaf as follows. A leaf with
$n'\ge\sqrt n$ free variables is solved by the assumed algorithm, repeated $O(n)$ times with a majority
vote, or the most frequent answer for counting. A leaf with $n'<\sqrt n$ free variables is solved by brute
force. Combine the leaf answers by \cref{cl:partition}.
\pf Deleting tautological clauses changes neither satisfiability nor the count. Small $n$ is handled by
brute force.

\step{1}{2} The assumed algorithm applies to every leaf with $n'\ge\sqrt n$, and each repeated run has
error probability at most $2^{-2n}$.
\pf Here $\log n'\ge\frac12\log n$, so the width is $k\le K_0\log n\le K'\log n'$. The number of clauses is at
most $m\le n^c\le n'^{2c}$. Repetition with a majority vote reduces the error to $2^{-2n}$.

\step{1}{3} The large leaves cost $O(n)\cdot\sum_{r}\binom{m+r}{r}O(2^{\rho(n-kr)})\le O(n)\cdot e\cdot2^{\rho n}$ in
total.
\pf By \cref{cl:leaves}, $\binom{m+r}{r}\le\binom{m+\lfloor n/k\rfloor}{r}$, and the binomial theorem gives
\[
\sum_{r=0}^{\lfloor n/k\rfloor}\binom{m+r}{r}2^{\rho(n-kr)}\le2^{\rho n}\bigl(1+2^{-\rho k}\bigr)^{m+n/k}
\le2^{\rho n}\exp\bigl((m+n/k)\,2^{-\rho k}\bigr)\le e\cdot2^{\rho n}.
\]
The last step uses $k\ge K_0\log n-1$, so $2^{-\rho k}\le2n^{-\rho K_0}=2n^{-2(c+1)}$, and
$2(m+n/k)n^{-2(c+1)}\le2(n^c+n)n^{-2c-2}\le1$ for $n\ge2$.

\step{1}{4} The tree has at most $2^{(\rho/2+o(1))n}$ leaves, and the small leaves cost $O(2^{\rho n})$ in total.
\pf By \cref{cl:leaves}, the number of leaves is at most
\[
\sum_{r\le n/k}\binom{m+r}{r}\le(n+1)\binom{m+\lfloor n/k\rfloor}{\lfloor n/k\rfloor}\le(n+1)\Bigl(\frac{e(m+n/k)}{n/k}\Bigr)^{n/k}
\le(n+1)\,(2ekn^{c})^{n/k}.
\]
Its logarithm is at most $\frac{n}{K_0\log n-1}(c\log n+\log(2ek))+\log(n+1)=(c/K_0+o(1))\,n\le(\rho/2+o(1))\,n$,
because $c/K_0=c\rho/(2(c+1))\le\rho/2$. Each small leaf costs $2^{\sqrt n}\poly(n)$.

\step{1}{5} All leaf answers are correct with probability at least $1-2^{-n}$.
\pf By \sref{1}{2}, \sref{1}{4} and a union bound over at most $2^n$ leaves.

\qedstep{1}{6}
\pf The tree has at most twice as many nodes as leaves, each with $\poly(n,m)$ work. With \sref{1}{3} and
\sref{1}{4}, the total time is $O(2^{\rho n}\poly(n))$. By \sref{1}{5} and \cref{cl:partition}, the
combined answer is correct with probability at least $1-2^{-n}\ge2/3$.
\end{steps}
\end{proof}

\subsection{Hardness at logarithmic locality}\label{app:loghard}

\corlogsat*

\begin{proof}[Proof of \cref{cor:logsat}]
\begin{steps}
\step{1}{1} Part (a) holds.
\pf Let $c$ be the constant that \cref{hyp:cnfseth} gives for $\gamma/2$, and put $c'=2c$ and
$\rho=1-\gamma$; let $K'$ be as in \cref{lem:widthred}. An $O(2^{(1-\gamma)n})$ algorithm for $k\le K'\log n$
and at most $n^{c'}$ clauses would, by \cref{lem:widthred}, solve CNF-SAT with at most $n^c$ clauses in
time $O(2^{(1-\gamma)n}\poly(n))\subseteq O(2^{(1-\gamma/2)n})$, which contradicts \cref{hyp:cnfseth}. The
counting statement follows in the same way from \cref{hyp:sharpcnfseth}.
\step{1}{2} Part (b) holds.
\pf Let $c,\rho_0$ be the constants of \cref{hyp:cnfeth}, and put $c'=2c$ and $\rho=\rho_0/2$. An
$O(2^{\rho n})$ algorithm would solve CNF-SAT with at most $n^c$ clauses in time
$O(2^{\rho n}\poly(n))\subseteq O(2^{\rho_0n})$.
\qedstep{1}{3}
\pf By \sref{1}{1} and \sref{1}{2}.
\end{steps}
\end{proof}

\thmbarrier*

\begin{proof}[Proof of \cref{thm:barrier}]
\begin{steps}
\step{1}{1} \Let $K',c'$ be given by \cref{cor:logsat}(a) for $\gamma/2$, and \Let $K=2K'+2$ and
$c_\gamma=c'+2$. \Let $F$ be a $k$-CNF on $N$ variables with $k=\lfloor K'\log N\rfloor$ and at most $N^{c'}$
clauses, and \Let $S_F$ be the sample of \cref{lem:gadget}, in dimension $n=N+p$.
\step{1}{2} The sample $S_F$ is a $\BP_{\lceil K\log n\rceil}$ sample of size at most $n^{c_\gamma}$, and
$n\le N+K'\log N$.
\pf The sparsity is at most $2k\le K\log n$, the size is at most $N^{c'}+k\le n^{c'}+n\le n^{c'+2}$, and
$p\le k$.
\step{1}{3} A consistency test in time $O(2^{(1-\gamma)n})$ contradicts \cref{cor:logsat}(a).
\pf It decides $F$ in time $O(2^{(1-\gamma)(N+K'\log N)})+\poly(N)\subseteq O(2^{(1-\gamma/2)N})$.
\step{1}{4} A proper $(n^{-c_\gamma},1/3)$-PAC learner in time $O(2^{(1-\gamma)n})$ contradicts
\cref{cor:logsat}(a).
\pf The argument of \cref{thm:equivalence}(iii) needs an accuracy below $1/(M+p)$, and
$n^{-c_\gamma}\le1/(2(n^{c'}+n))\le1/(2(M+k))$. It gives a one-sided randomized algorithm for $F$ with the
time bound of \sref{1}{3}.
\step{1}{5} The counting and CNF-ETH statements hold.
\pf Use \cref{thm:equivalence}(ii) with the counting part of \cref{cor:logsat}(a), and
\cref{cor:logsat}(b), in the same way.
\qedstep{1}{6}
\pf By \sref{1}{3}--\sref{1}{5}.
\end{steps}
\end{proof}

\corsparsity*

\begin{proof}[Proof of \cref{cor:sparsity}]
\begin{steps}
\step{1}{1} Part (a) holds.
\pf The class $\BP_k$ is $k$-local with $N=n$, and consistency is the question whether $|\VS(S)|>0$.
Apply \cref{thm:realizable} with $\kappa=k$.
\step{1}{2} Part (b) holds.
\pf By \cref{thm:barrier}. A $\lceil K\log n\rceil$-sparse sample is also $k$-sparse for every integer
$k\ge K\log n$, so the hardness extends to all such $k$.
\step{1}{3} The statements hold for $\LD_k$.
\pf Part (a) holds as in \sref{1}{1}. For (b), a $k$-CNF without tautological clauses is a sample of
positive $\LD_k$ examples (\cref{ex:local}(a)), so \cref{cor:logsat} applies directly, and the argument of
\cref{thm:equivalence}(iii) covers learners.
\qedstep{1}{4}
\pf By \sref{1}{1}--\sref{1}{3}.
\end{steps}
\end{proof}

\subsection{Sample-sensitive realizable learning}\label{app:moderate}

\thmmoderate*

\begin{proof}[Proof of \cref{thm:moderate}]
\begin{steps}
\step{1}{1} \Let $S$ be a sample of $m=\lceil\mVC\rceil$ examples. With probability at least $1-\delta$, every
$w\in\VS(S)$ has $\err_\cD(w)\le\eps$.
\pf \Cref{fact:samples}(b).
\step{1}{2} With probability $1$, $\VS(S)\ne\emptyset$.
\pf Because $\opt=0$, some $w^*$ has $\err_\cD(w^*)=0$, so each example is consistent with $w^*$ with
probability $1$.
\step{1}{3} If $\VS(S)\ne\emptyset$, the following procedure outputs an element of $\VS(S)$ after at most
$\kappa m+1$ profile computations. Process the bits of $R(S)$ in order, and fix each to a value for which
the coefficient of $V^0$ in the profile of the descriptions that extend the current partial assignment
stays positive. Set all other bits to $0$.
\pf The coefficient is positive at the start, and at each step it is the sum of the coefficients for
the two values, so one value keeps it positive. At the end all bits of $R(S)$ are fixed, and a positive
coefficient of $V^0$ means that the fixed bits make no error. The other bits do not affect any label.
\step{1}{4} Each profile computation takes time $\poly(N,m)\cdot2^{O(s/\sqrt{\log s})}$ with
$s=\max\{4\kappa m,m+1,\kappa^2\}\le6\kappa m+\kappa^2$, and $\log s\ge\log(2d/\eps)\ge1$.
\pf The time is \cref{lem:profile}. For the bound on $\log s$: because $C_B\ge1$ and $\log(2/\eps)\ge1$, we
have $s\ge4m\ge4d/\eps\ge2d/\eps\ge2$.
\step{1}{5} The total time satisfies the displayed bound.
\pf By \sref{1}{4}, $s/\sqrt{\log s}\le(6\kappa m+\kappa^2)/\sqrt{\log(2d/\eps)}$, and
$m=O((d\log(2/\eps)+\log(2/\delta))/\eps)$. The factor $\kappa m+1$ of \sref{1}{3} is polynomial.
\step{1}{6} For constant $\eps$ and $\delta$ the time is $2^{O(\kappa N/\sqrt{\log N}+\kappa^2)}$.
\pf Here $m=O(d)$ and the exponent is $O(\kappa d/\sqrt{\log(2d/\eps)}+\kappa^2)$. The function
$x\mapsto x/\sqrt{\log x}$ is increasing for $x\ge2$, and $d\le N$, so
$d/\sqrt{\log(2d/\eps)}=O(N/\sqrt{\log N})$.
\qedstep{1}{7}
\pf By \sref{1}{1}--\sref{1}{6}. The exponent is $o(N)$ when $\kappa=o(\sqrt{\log N})$, because then also
$\kappa^2=o(\log N)$.
\end{steps}
\end{proof}

\section{Proofs for Section~\ref{sec:accuracy}: the accuracy transition}\label{app:accuracy}

\subsection{Exact ERM, agnostic learning and Max-CSP}\label{app:erm}

\thmerm*

\begin{proof}[Proof of \cref{thm:erm}]
\begin{steps}
\step{1}{1} The profile $E_S$, the minimum number $j^*$ of errors, and the number $c_{j^*}$ of minimizers can
be computed in the stated time.
\pf \Cref{lem:profile} gives $E_S=\sum_jc_jV^j$, and $j^*=\min\{j:c_j\ne0\}$.

\step{1}{2} The following procedure finds a minimizer with at most $\kappa m+1$ further profile
computations. Process the bits of $R(S)$ in order, and fix each to a value for which the profile of the
descriptions that extend the current partial assignment has a nonzero coefficient at $V^{j^*}$. Set all
other bits to $0$.
\begin{steps}
\step{2}{1} At every step some value keeps the coefficient at $V^{j^*}$ nonzero.
\pf The profile before the step is the sum of the two restricted profiles, and all coefficients are
nonnegative.
\step{2}{2} The output has exactly $j^*$ errors.
\pf At the end all bits of $R(S)$ are fixed, and a nonzero coefficient at $V^{j^*}$ means that these bits
make exactly $j^*$ errors. The other bits do not affect any label.
\qedstep{2}{3}
\pf By \sref{2}{1} and \sref{2}{2}, with one profile computation per bit of $R(S)$.
\end{steps}

\step{1}{3} For constant $\kappa$ and $m=O(N)$, the time is $2^{O(N/\sqrt{\log N})}$.
\pf Then $s=O(N)$, and $x\mapsto x/\sqrt{\log x}$ is increasing for $x\ge2$.

\qedstep{1}{4}
\pf By \sref{1}{1}--\sref{1}{3} and \cref{lem:profile}.
\end{steps}
\end{proof}

\corermlen*

\begin{proof}[Proof of \cref{cor:ermlen}]
\begin{steps}
\step{1}{1} \Let $F$ be a CNF of length $L$. \Let $F'$ arise from $F$ by replacing each clause
$(\lambda_1\vee\dots\vee\lambda_r)$ with $r\ge4$ by the chain of step \xsref{1}{3} in the proof of
\cref{lem:pcp2ld}, with fresh variables, and by deleting tautological clauses. Then $F'$ is satisfiable if
and only if $F$ is, its clauses have width at most $3$, and it has at most $L$ clauses.
\pf A satisfying assignment extends to the fresh variables of each chain, and an assignment that
falsifies a clause falsifies some clause of its chain; see steps \xsref{1}{5} and \xsref{1}{6} of the
proof of \cref{lem:pcp2ld}. A clause of width $r\ge4$ yields $r-2\le r$ clauses.
\step{1}{2} The sample $S=\{(x_C,1):C\in F'\}$ consists of $m\le L$ positive examples of $\LD_3$, and it is
consistent if and only if $F$ is satisfiable.
\pf By \cref{ex:local}(a), the hypothesis $\sigma$ labels $x_C$ positive if and only if $\sigma$ satisfies $C$.
Apply \sref{1}{1}.
\step{1}{3} An algorithm as excluded in the statement decides $F$ in time
$2^{L/(\log L)^{C+\theta}}+\poly(L)<2^{L/(\log L)^C}$ for all large $L$.
\pf The function $x\mapsto x/(\log x)^{C+\theta}$ is increasing for large $x$, $m\le L$, and the reduction
takes polynomial time.
\step{1}{4} For $\kappa=3$, \cref{thm:erm} decides consistency on $m$ examples in time
$\poly(N)\cdot2^{O(m/\sqrt{\log m})}$.
\pf Here $s=\max\{12m,m+1,9\}=O(m)$ and $\log s\ge\log m$.
\qedstep{1}{5}
\pf By \sref{1}{3}, such an algorithm contradicts $\lenETH{C}$. By \sref{1}{4}, the exponents of the upper
and the lower bound differ by a factor of at most $O((\log m)^{C-1/2+\theta})$.
\end{steps}
\end{proof}

\thmagnostic*

\begin{proof}[Proof of \cref{thm:agnostic}]
\begin{steps}
\step{1}{1} With probability at least $1-\delta$, every minimizer of $\err_S$ on $m=\lceil\mUC\rceil$
examples is $\eps$-optimal.
\pf \Cref{fact:samples}(c).
\step{1}{2} \Cref{thm:erm} finds a minimizer in time $\poly(N,m)\cdot2^{O(s/\sqrt{\log s})}$ with
$s=\max\{4\kappa m,m+1,\kappa^2\}\le6\kappa m+\kappa^2$, and $\log s\ge\log(2d/\eps)\ge1$.
\pf Because $C_0\ge1$ and $\eps<1$, we have $s\ge4\kappa m\ge4d/\eps^2\ge2d/\eps\ge2$.
\step{1}{3} The time satisfies the displayed bound.
\pf By \sref{1}{2}, $s/\sqrt{\log s}\le(6\kappa m+\kappa^2)/\sqrt{\log(2d/\eps)}$, and
$m=O((d+\log(1/\delta))/\eps^2)$.
\step{1}{4} If $\kappa/\eps^2=o(\sqrt{\log N})$ and $\delta$ is constant, the time is $2^{o(N)}$.
\begin{steps}
\step{2}{1} \Case $d\ge\sqrt N$. Then $\log(2d/\eps)\ge\frac12\log N$, and the exponent is
$O(\kappa N/(\eps^2\sqrt{\log N}))+O(\kappa^2)=o(N)$.
\pf Use $d\le N$ and $\kappa^2\le(\kappa/\eps^2)^2=o(\log N)$.
\step{2}{2} \Case $d<\sqrt N$. Then the exponent is $O(\kappa\sqrt N/\eps^2)+O(\kappa^2)=o(N)$.
\pf Use $\log(2d/\eps)\ge1$ and $\kappa/\eps^2=o(\sqrt{\log N})$.
\qedstep{2}{3}
\pf The cases are exhaustive. The factor $\poly(N,m)$ is $2^{o(N)}$, because $1/\eps^2=o(\sqrt{\log N})$.
\end{steps}
\qedstep{1}{5}
\pf By \sref{1}{1}--\sref{1}{4}.
\end{steps}
\end{proof}

\cormaxcsp*

\begin{proof}[Proof of \cref{cor:maxcsp}]
\begin{steps}
\step{1}{1} \Let $\Phi'$ be the factor graph over $\Ring_{P,\ell}$ with $P=n+1$ and $\ell=M+1$ that has, for
each constraint, a factor with entry $1$ where the constraint holds and $V$ where it fails. Then
$Z(\Phi')=\sum_jc_jV^j$, where $c_j$ is the number of assignments that violate exactly $j$ constraints.
\pf Each assignment contributes $V$ to the power of its number of violations, which is at most $M<\ell$.
Each coefficient is at most $2^n<2^P$.
\step{1}{2} \Cref{thm:sumproduct} applies with $s=\max\{4kM,n+1,M+1,k^2\}$.
\pf The size is at most $kM$, $P=n+1$, $\ell=M+1$, and the arity is at most $k\le s^{1/2}$.
\step{1}{3} Max-$3$-SAT with $M\le cn$ clauses takes time $2^{O((1+c)n/\sqrt{\log n})}$.
\pf Here $s\le\max\{12cn,n+1,cn+1,9\}\le(12c+1)n+10$ and $\log s\ge\log n$. The maximum number of satisfied
clauses is $M-\min\{j:c_j\ne0\}$.
\step{1}{4} The weighted statements hold.
\pf Give a violated clause $C$ the entry $V^{\mathrm{wt}(C)}$ and take $\ell=WM+1$, which exceeds every
total violated weight. Then $s=\max\{4kM,n+1,WM+1,k^2\}$, and for Max-$3$-SAT $s\le(12c+cW+1)n+10$.
\qedstep{1}{5}
\pf By \sref{1}{1}--\sref{1}{4}.
\end{steps}
\end{proof}

\subsection{The exponential mechanism}\label{app:expmech}

\thmexpmech*

\begin{proof}[Proof of \cref{thm:expmech}]
\begin{steps}
\step{1}{1} \Let $R(S)$, $n_S$ and $\mathrm{mis}(u)$ be as in the proof of \cref{lem:profile}. It suffices to sample
$u\in\{0,1\}^{R(S)}$ with probability proportional to $e^{-\epsdp \mathrm{mis}(u)/2}$ and to fill the other bits
uniformly at random.
\pf The score of $w$ is $m\cdot\err_S(w)=\mathrm{mis}(w|_{R(S)})$, and every $u$ has $2^{N-n_S}$ extensions.
\step{1}{2} The following procedure samples $u$ exactly. Compute the restricted profile
$\sum_jc'_jV^j$ with $c'_j=|\{u:\mathrm{mis}(u)=j\}|$. Sample $j$ with probability proportional to
$c'_je^{-\epsdp j/2}$. Then sample $u$ uniformly from $\{u:\mathrm{mis}(u)=j\}$: fix the bits of $R(S)$ one at a time,
each with probability proportional to the coefficient of $V^j$ in the two restricted profiles.
\pf The second stage outputs each $u$ with $\mathrm{mis}(u)=j$ with probability $1/c'_j$, by the telescoping
argument of \cref{thm:realizable}. So $u$ has probability $c'_{\mathrm{mis}(u)}e^{-\epsdp \mathrm{mis}(u)/2}/(Z'c'_{\mathrm{mis}(u)})$, where
$Z'=\sum_jc'_je^{-\epsdp j/2}$.
\step{1}{3} The mechanism is $\epsdp$-differentially private.
\pf Changing one example changes the score of every $w$ by at most $1$, and the exponential mechanism
with weights $e^{-\epsdp\cdot\mathrm{score}/2}$ for a score of sensitivity $1$ is $\epsdp$-differentially
private~\cite{MT07}.
\step{1}{4} An output distribution within statistical distance $\eta$ of the mechanism, on every
sample, is $(\epsdp,(1+e^{\epsdp})\eta)$-differentially private, and it can be produced in time
$\poly(N,m,\log(1/\eta))$ times the cost of the profiles.
\pf For neighboring samples $S,S'$ and every event $E$, with $\mu_S$ the exact mechanism,
$\Pr[E\mid S]\le\mu_S(E)+\eta\le e^{\epsdp}\mu_{S'}(E)+\eta\le e^{\epsdp}\Pr[E\mid S']+(1+e^{\epsdp})\eta$. All
probability in \sref{1}{2} can be computed to any precision in time polynomial in $N$, $m$ and the number of bits, so fair coins approximate each choice
within any desired distance.
\step{1}{5} With the stated $m$, the output is $\eps$-optimal with probability at least $1-\delta$.
\pf This is the accuracy guarantee of the exponential mechanism over a class of size at most
$2^N$~\cite{KLN+11}.
\step{1}{6} With the stated $m$, the time is as displayed.
\pf We may take $m\ge N\ge\kappa$. Then $s\le5\kappa m$ and $\log s\ge\log N$, so the exponent is
$O(\kappa m/\sqrt{\log N})$, and $\max\{1/(\eps\epsdp),1/\eps^2\}=1/(\eps\min\{\eps,\epsdp\})$. The procedure of
\sref{1}{2} uses at most $n_S+1$ profile computations (\cref{lem:profile}).
\qedstep{1}{7}
\pf By \sref{1}{1}--\sref{1}{6}.
\end{steps}
\end{proof}

\subsection{Short PCPs and constant accuracy}\label{app:pcp}

\lempcpld*

\begin{proof}[Proof of \cref{lem:pcp2ld}]
\begin{steps}
\step{1}{1} \Case some seed $\tau$ has $Q_\tau=\emptyset$ and $D_\tau=0$. Then the list
$((e_1,1),(-e_1,1))$ in dimension $1$ has the required property.
\pf The seed $\tau$ rejects every proof, so $F$ is unsatisfiable by completeness. Every $\sigma$ labels
exactly one of $e_1,-e_1$ positive, so every hypothesis has error $1/2\ge2\eps_0$.

\step{1}{2} \Case no seed rejects any pattern. Then the list $((e_1,1))$ has the required property.
\pf Every proof is accepted for every seed, so $F$ is satisfiable by soundness, and $\sigma_1=1$ has error
$0$.

\step{1}{3} \Case neither of the above. \Let $S^{\mathrm{pcp}}_F$ be built as follows. For every seed $\tau$
and every pattern $\alpha$ on $Q_\tau$ with $D_\tau(\alpha)=0$, \Let $C_{\tau,\alpha}$ be the clause on the proof
variables that is false exactly at $\alpha$. Replace each $C_{\tau,\alpha}=(\lambda_1\vee\dots\vee\lambda_t)$ with
$t\ge4$ by the chain
\[
(\lambda_1\vee\lambda_2\vee\zeta_1),\ (\neg\zeta_1\vee\lambda_3\vee\zeta_2),\ \dots,\
(\neg\zeta_{t-4}\vee\lambda_{t-2}\vee\zeta_{t-3}),\ (\neg\zeta_{t-3}\vee\lambda_{t-1}\vee\lambda_t)
\]
with fresh variables $\zeta_1,\dots,\zeta_{t-3}$ for this clause, and keep clauses of width at most $3$.
Each resulting clause $C$ becomes the positive example $x_C$ of $\LD_3$, with entry $+1$ at positive and
$-1$ at negative literals, and $S^{\mathrm{pcp}}_F$ lists these examples, one entry per occurrence.
\pf In this case every seed with $Q_\tau=\emptyset$ accepts, so every clause $C_{\tau,\alpha}$ is nonempty. It
has width at most $q$ and no complementary literals, so each $x_C$ is well defined, and by
\cref{ex:local}(a) the hypothesis $\sigma$ labels $x_C$ positive if and only if $\sigma$ satisfies $C$.

\step{1}{4} The list has at most $q2^q|\Omega_F|$ entries, and its dimension is
$N\le2q2^q|\Omega_F|\le c_qL(\log L)^\beta$.
\pf There are at most $2^q|\Omega_F|$ clauses $C_{\tau,\alpha}$. Each produces at most $q$ entries and at most $q$
fresh variables, and the proof has at most $q|\Omega_F|$ positions (\cref{fact:pcp}).

\step{1}{5} If $F$ is satisfiable, then $\opt(\cD_F)=0$.
\pf Let $\pi$ be a proof that is accepted for every seed. Then $\pi$ satisfies every $C_{\tau,\alpha}$. In a
chain, pick a true literal $\lambda_j$, and put $\zeta_i=1$ for $i\le j-2$ and $\zeta_i=0$ for $i\ge j-1$. The
first clause holds by $\lambda_j$ if $j\le2$ and by $\zeta_1$ otherwise. A middle clause
$(\neg\zeta_i\vee\lambda_{i+2}\vee\zeta_{i+1})$ holds by $\neg\zeta_i$ if $i\ge j-1$, by $\zeta_{i+1}$ if $i\le j-3$, and by
$\lambda_j$ if $i=j-2$. The last clause holds by $\neg\zeta_{t-3}$ if $j\le t-2$ and by $\lambda_j$ otherwise. So
$\pi$ extends to a hypothesis with no errors.

\step{1}{6} If $F$ is unsatisfiable, then every hypothesis has error at least $2\eps_0$.
\pf Let $\sigma$ assign all $N$ variables, and let $\pi$ be its restriction to the proof positions. The
verifier rejects $\pi$ for at least $|\Omega_F|/2$ seeds. For each of them, $C_{\tau,\alpha}$ with
$\alpha=\pi|_{Q_\tau}$ is false under $\sigma$. Its chain then contains a clause that is false under $\sigma$:
if all its clauses were true while all $\lambda_j$ are false, the chain would force
$\zeta_1=\dots=\zeta_{t-3}=1$ and falsify its last clause. Distinct seeds own disjoint entries. So
$\sigma$ errs on at least $|\Omega_F|/2$ of at most $q2^q|\Omega_F|$ entries, an error of at least
$1/(q2^{q+1})=2\eps_0$.

\qedstep{1}{7}
\pf The three cases are exhaustive, and \sref{1}{1}, \sref{1}{2} and \sref{1}{4}--\sref{1}{6} give the
property in each. The verifier runs in polynomial time, $|\Omega_F|$ is polynomial in $L$, and there are
at most $2^q$ patterns per seed.
\end{steps}
\end{proof}

\thmconstacc*

\begin{proof}[Proof of \cref{thm:constacc}]
\begin{steps}
\step{1}{1} \Let the algorithm compute $S^{\mathrm{pcp}}_F$ by \cref{lem:pcp2ld} and run the learner on
$\cD_F$ for at most $T(N)$ steps, simulating each example draw in time $\polylog(L)$. If the learner
does not halt in time, the algorithm rejects. Otherwise it computes the exact error of the output $\sigma$
on $S^{\mathrm{pcp}}_F$ and accepts if and only if the error is below $2\eps_0$.

\step{1}{2} If $F$ is satisfiable, the algorithm accepts with probability at least $2/3$.
\pf By \cref{lem:pcp2ld}, $\cD_F$ is realizable. With probability at least $2/3$ the learner halts in time
with an output of error at most $\eps_0<2\eps_0$.

\step{1}{3} If $F$ is unsatisfiable, the algorithm rejects.
\pf By \cref{lem:pcp2ld}, every hypothesis has error at least $2\eps_0$.

\step{1}{4} The algorithm runs in time $T(c_qL(\log L)^\beta)\cdot\polylog(L)+\poly(L)$.
\pf By \cref{lem:pcp2ld}, $N\le c_qL(\log L)^\beta$, and $T$ is nondecreasing. A uniform entry of a list of
polynomial length takes $\polylog(L)$ time to draw.

\step{1}{5} Under $\lenETH{C}$, no realizable learner runs in time $T(N)=2^{N/(\log N)^{C+\beta+1}}$.
\pf Let $N_L=c_qL(\log L)^\beta$. Because $\log N_L\ge\log L$, we get
$T(N_L)\le2^{c_qL/(\log L)^{C+1}}$, and $T(N_L)\polylog(L)+\poly(L)<2^{L/(\log L)^C}$ for all large $L$. The
function $T$ is nondecreasing for large $N$. By \sref{1}{2}--\sref{1}{4}, such a learner would contradict
$\lenETH{C}$.

\qedstep{1}{6}
\pf By \sref{1}{2}--\sref{1}{5}. An agnostic learner is in particular a realizable one.
\end{steps}
\end{proof}

\corsatlen*

\begin{proof}[Proof of \cref{cor:satlen}]
\begin{steps}
\step{1}{1} Part (a) holds.
\begin{steps}
\step{2}{1} \Let $S$ be a sample of $m$ examples. With probability at least $1-\delta/2$, every
$w\in\VS(S)$ has error at most $\eps$.
\pf \Cref{fact:samples}(a) with $\delta/2$.
\step{2}{2} The version space is $\SAT(\Gamma_S)$ for a CNF $\Gamma_S$ of length at most $\kappa2^\kappa m$.
\pf \Cref{lem:vscnf}.
\step{2}{3} A self-reduction finds an element of $\SAT(\Gamma_S)$ with $N$ satisfiability decisions on
CNFs of length at most $\kappa2^\kappa m+N$, all correct with probability at least $1-\delta/2$.
\pf Fix $w_1,\dots,w_N$ in order: set $w_i=0$ if $\Gamma_S$ with the fixed values and $w_i=0$ as unit
clauses is satisfiable, and $w_i=1$ otherwise. In the realizable case $\SAT(\Gamma_S)\ne\emptyset$ with
probability $1$. Repeat each decision $O(\log(N/\delta))$ times and take the majority, so that each is
wrong with probability at most $\delta/(2N)$.
\qedstep{2}{4}
\pf By \sref{2}{1}--\sref{2}{3} and a union bound, the output is $\eps$-accurate with probability at least
$1-\delta$, within the stated time.
\end{steps}

\step{1}{2} Part (b) holds.
\pf \Cref{thm:constacc}.

\step{1}{3} The stated consequences hold.
\pf With the new algorithms, $T(L)=2^{3C_1L/\sqrt{\log L}}$ (\cref{sec:hyp}), and
$\kappa2^\kappa m+N=O_{\kappa,\eps,\delta}(N)$. The lower bound is \sref{1}{2} with \cref{thm:constacc}. The
transfer of exponents follows from (a) with $L=\Theta(N)$ and from (b) with $N=\Theta(L(\log L)^\beta)$.

\qedstep{1}{4}
\pf By \sref{1}{1}--\sref{1}{3}.
\end{steps}
\end{proof}

\corgapsat*

\begin{proof}[Proof of \cref{cor:gapsat}]
\begin{steps}
\step{1}{1} \Let $F$ be a CNF of length $L$, and let $S^{\mathrm{pcp}}_F$ be the list of \cref{lem:pcp2ld},
read as a multiset of clauses of width at most $3$. Its size is $n\le2c_qL(\log L)^\beta$, it is satisfiable if
$F$ is, and otherwise every assignment violates at least a $2\eps_0$ fraction of its clauses.
\pf By \cref{lem:pcp2ld}, with step \xsref{1}{4} of its proof for the size.
\step{1}{2} An algorithm as excluded in the statement decides $F$ in time
$2^{2c_qL/(\log L)^{C+1}}+\poly(L)<2^{L/(\log L)^C}$ for all large $L$.
\pf Let $n_L=2c_qL(\log L)^\beta\ge n$. The function $x\mapsto x/(\log x)^{C+\beta+1}$ is increasing for large
$x$, and $\log n_L\ge\log L$, so $n/(\log n)^{C+\beta+1}\le n_L/(\log n_L)^{C+\beta+1}\le2c_qL/(\log L)^{C+1}$ for
large $n$; for bounded $n$ the time is $O(1)$.
\qedstep{1}{3}
\pf The bound of \sref{1}{2} contradicts $\lenETH{C}$.
\end{steps}
\end{proof}

\subsection{Hardness at inverse-polynomial accuracy}\label{app:accbarrier}

\thmaccbarrier*

\begin{proof}[Proof of \cref{thm:accbarrier}]
\begin{steps}
\step{1}{1} \Let $F$ be a $3$-CNF on $n$ variables, and \Let $F'$ be $F$ without its $t_0$ tautological
clauses. Then $F'$ has $M\le2n+2n^2+\frac43n^3<8n^3$ clauses, and a maximum assignment for $F'$ satisfies
the maximum number of clauses of $F$.
\pf Tautological clauses are always satisfied. There are at most $\binom nj2^j$ non-tautological
clauses of width $j$.
\step{1}{2} \Let $\cD$ be uniform on $\{(x_C,1):C\in F'\}$, where $x_C$ has entry $+1$ at positive and $-1$
at negative literals of $C$. Then $\err_\cD(\sigma)$ is the fraction of clauses of $F'$ that $\sigma$ violates.
\pf By \cref{ex:local}(a), $h_\sigma(x_C)=1$ if and only if $\sigma$ satisfies $C$.
\step{1}{3} Every output with $\err_\cD(\sigma)\le\opt+\eps$ is an optimal assignment for $F'$.
\pf All errors are multiples of $1/M$, and $1/M>1/(8n^3)=\eps$.
\qedstep{1}{4}
\pf By \sref{1}{1}--\sref{1}{3}, a learner in time $O(2^{(1-\gamma)n})$, with each example draw simulated in time $\poly(n)$, computes in time $O(2^{(1-\gamma)n}\poly(n))\subseteq O(2^{(1-\gamma/2)n})$ the maximum number of
satisfied clauses of $F$, namely $t_0$ plus the number of clauses of $F'$ that its output satisfies,
with error probability at most $1/3$. This contradicts \cref{hyp:maxsat} for $\gamma/2$. If $F'$ is empty, the answer is
$t_0$.
\end{steps}
\end{proof}

\section{Proofs for Section~\ref{sec:treewidth}: the treewidth transition}\label{app:treewidth}

\thminference*

\begin{proof}[Proof of \cref{thm:inference}]
\begin{steps}
\step{1}{1} Part (a) holds for $Z(\Phi)$.
\pf Each term of $Z(\Phi)$ is a product of $|\cF|$ entries below $2^b$, so $0\le Z(\Phi)<2^{n+b|\cF|}$. Apply
\cref{thm:sumproduct} over the counting ring $\Ring_{P,1}$ with $P=n+b|\cF|+1$. The hypotheses hold with
the given $s$, because $a\le s^{1/2}\le s^{9/10}$.

\step{1}{2} Part (a) holds for the marginals.
\pf $\Pr[x_i=1]=Z(\Phi\mid x_i=1)/Z(\Phi)$, where $\Phi\mid x_i=1$ restricts the tables that contain $x_i$.
A factor whose scope becomes empty is a constant (\cref{thm:sumproduct}). The size and $P$ do not grow.

\step{1}{3} Part (b) holds.
\pf Use the profile ring with $P=n+1$ and $\ell=b'|\cF|+1$, and give the factor $f$ with energy $E_f$ the
table $V^{E_f}$. The partition function is $\sum_jc_jV^j$, where $c_j$ counts the assignments of total energy
$j\le b'|\cF|<\ell$, and $c_j\le2^n<2^P$. The minimum energy is $\min\{j:c_j\ne0\}$, and the number of
minimizers is its coefficient. A minimizer follows by the self-reduction in the proof of \cref{thm:erm},
with $n+1$ computations.

\step{1}{4} For constant degree $\Delta$, arity, $b$ and $b'$, the time is $2^{O(n/\sqrt{\log n})}$.
\pf Then $|\cF|\le\|\Phi\|\le\Delta n$, so $s=O(n)$, and $s\ge n+1$ gives $\log s\ge\log n$.

\qedstep{1}{5}
\pf By \sref{1}{1}--\sref{1}{4}.
\end{steps}
\end{proof}

\corseparation*

\begin{proof}[Proof of \cref{cor:separation}]
\begin{steps}
\step{1}{1} Part (a) holds.
\pf The model has degree $\Delta$, arity $2$ and $0/1$ tables. Apply \cref{thm:inference}.
\step{1}{2} Part (b) holds.
\pf Every elimination order has induced width at least $\tw(G_n)$. So some elimination step multiplies
factors whose scopes together contain at least $\tw(G_n)+1$ variables, and tabulating their product takes
time $2^{\tw(G_n)}$. Likewise, every tree decomposition has a bag of size at least $\tw(G_n)+1$, and
junction-tree propagation tabulates a potential over each bag. Finally $\tw(G_n)=\Omega(n)$.
\step{1}{3} Part (c) holds.
\pf The substitution $x\mapsto\neg x$ maps the formula to the monotone $2$-CNF $\bigwedge_{uv}(x_u\vee x_v)$ of
degree $\Delta$, whose primal graph is $G_n$. It does not change the size of any structured DNNF.
Amarilli, Capelli, Monet and Senellart~\cite{ACMS20} prove that every structured DNNF for a monotone CNF
of bounded arity and degree has size $2^{\Omega(\tw)}$.
\qedstep{1}{4}
\pf By \sref{1}{1}--\sref{1}{3}.
\end{steps}
\end{proof}

\lemchain*

\begin{proof}[Proof of \cref{lem:chain}]
\begin{steps}
\step{1}{1} \Let $\Phi_F$ be built as follows. Each variable $z_i$ gets an initial copy $z_i^{(0)}$. Process
the literal occurrences in a fixed order, clause by clause. For the $t$-th literal of clause $j$, on the
variable $z_i$, create a fresh copy $z'_i$ and a chain variable $\zeta_{j,t}$. Add the factor
$\ind[z'_i=z_i^{\mathrm{cur}}]$, where $z_i^{\mathrm{cur}}$ is the most recent copy of $z_i$, and make $z'_i$ the
most recent copy. Add the factor $\ind[\zeta_{j,t}=\zeta_{j,t-1}\vee\lambda(z'_i)]$, where $\lambda$ applies the
sign of the literal. For each clause $j$ with $r_j$ literals, add a chain variable $\zeta_{j,0}$ with the
unary factor $\ind[\zeta_{j,0}=0]$, and the unary factor $\ind[\zeta_{j,r_j}=1]$.

\step{1}{2} $Z(\Phi_F)=\#F$.
\pf Fix $z\in\{0,1\}^N$. The equality factors force every copy of $z_i$ to equal $z_i$. The chain factors
force $\zeta_{j,t}$ to be the disjunction of the first $t$ literals of clause $j$. So $z$ has exactly one
extension with all factors equal to $1$ if $z$ satisfies $F$, and none otherwise. Variables of $F$ that
occur in no clause contribute a factor $2$ on both sides.

\step{1}{3} The factor graph $\Phi_F$ has arity and degree at most $3$ and at most $N+3L$ variables.
\pf A copy lies in at most two equality factors and one chain factor. A chain variable lies in at most
two factors. Every factor has at most $3$ variables. There are $N$ initial copies, $L$ further copies, and
$L+M\le2L$ chain variables.

\step{1}{4} The bags $B_{j,t}$, one for each occurrence $(j,t)$ in the processing order, form a path
decomposition of width at most $N+2$. Here $B_{j,t}$ contains the most recent copies of all $N$ variables
before the occurrence, the new copy $z'_i$, and $\zeta_{j,t-1}$ and $\zeta_{j,t}$.
\pf Each bag has at most $N+3$ elements. The equality and chain factors of $(j,t)$ lie in $B_{j,t}$, and
the unary factors of clause $j$ lie in its first and last bags. A copy occurs from its creation until it
is superseded, and $\zeta_{j,t}$ occurs only in $B_{j,t}$ and $B_{j,t+1}$, which are consecutive. So
every variable occurs in a contiguous run of bags.

\qedstep{1}{5}
\pf By \sref{1}{2}--\sref{1}{4}. The construction takes polynomial time.
\end{steps}
\end{proof}

\corinflen*

\begin{proof}[Proof of \cref{cor:inflen}]
\begin{steps}
\step{1}{1} \Let $F$ be a CNF of length $L$ in which every variable occurs, and \Let $\Phi_F$ be the factor
graph of \cref{lem:chain}. Then $\Phi_F$ has arity and degree at most $3$, at most $n\le4L$ variables,
treewidth at most $L+2$, and $Z(\Phi_F)>0$ if and only if $F$ is satisfiable.
\pf Variables that occur in no clause do not affect satisfiability, so we may delete them. Then $N\le L$,
and \cref{lem:chain} gives at most $N+3L\le4L$ variables and a path decomposition of width at most
$N+2\le L+2$. Also $Z(\Phi_F)=\#F$.
\step{1}{2} An algorithm that decides positivity in time $2^{\tw/(\log\tw)^{C+\theta}}\poly(n)$ decides $F$ in
time at most
\[
2^{(L+2)/(\log(L+2))^{C+\theta}}\cdot\poly(L),
\]
which is below $2^{L/(\log L)^C}$ for all large $L$.
\pf The function $x\mapsto x/(\log x)^{C+\theta}$ is increasing for large $x$, and $\tw\le L+2$. The reduction
takes polynomial time.
\step{1}{3} An algorithm that runs in time $2^{n/(\log n)^{C+\theta}}$ decides $F$ in time below $2^{L/(\log L)^C}$
for all large $L$.
\pf Here $n\le4L$, and $4L/(\log(4L))^{C+\theta}\le4L/(\log L)^{C+\theta}$, which is at most
$L/(\log L)^C-\log^2L$ for all large $L$.
\step{1}{4} If $C<1$, an algorithm in time $2^{O(\tw/\log\tw)}\poly(n)$ contradicts $\lenETH{C}$.
\pf Take $\theta=(1-C)/2$. For every constant $K$, we have $K\tw/\log\tw\le\tw/(\log\tw)^{C+\theta}+O(1)$, and
\sref{1}{2} applies.
\qedstep{1}{5}
\pf By \sref{1}{2}--\sref{1}{4}, each such algorithm contradicts $\lenETH{C}$.
\end{steps}
\end{proof}

\thminflower*

\begin{proof}[Proof of \cref{thm:inflower}]
\begin{steps}
\step{1}{1} \Let $c$ be the constant that \cref{hyp:sharpcnfseth} gives for $\gamma$, and \Let $F$ be a CNF
on $N\ge3$ variables with between $1$ and $N^c$ clauses, none of them tautological. Then $F$ has length
$L\le N^{c+1}$.
\pf Deleting tautological clauses changes neither the count nor the hypothesis, and a formula without
clauses is trivial. A non-tautological clause has at most $N$ literals.
\step{1}{2} \Let $r=\lceil\sqrt N\rceil$, and \Let $\Phi$ consist of $\Phi_F$ from \cref{lem:chain} and a disjoint
$r\times r$ grid of new variables with the all-ones factor on each grid edge. Then $Z(\Phi)=2^{r^2}\#F$, and
$\Phi$ has arity at most $3$ and degree at most $4$.
\pf All-ones factors leave the grid variables free. A grid vertex lies in at most $4$ edge factors, and
$\Phi_F$ has arity and degree at most $3$.
\step{1}{3} $\Phi$ has a path decomposition of width $t=N+2$, at most $5N^{c+1}\le5t^{c+1}$ variables, and
treewidth at least $\sqrt N\ge\sqrt t/2$.
\pf The $r\times r$ grid has treewidth and pathwidth $r$. Every bag of the decomposition of
\cref{lem:chain} has exactly $N+3$ elements: the $N$ current copies, the new copy and two chain
variables. Placing a path decomposition of the grid of width $r$ before it gives a path decomposition of
width $\max\{r,N+2\}=N+2$. The number of variables is at most $N+3L+r^2\le5N+3N^{c+1}\le5N^{c+1}$, because
$r^2\le4N$ and $N^c\ge3$. The treewidth is at least that of the grid, and $\sqrt N\ge\sqrt{N+2}/2$.
\step{1}{4} An algorithm in time $O(2^{(1-\gamma)t})$ would count the satisfying assignments of $F$ in time
$O(2^{(1-\gamma)N})$.
\pf It computes $Z(\Phi)$ in time $O(2^{(1-\gamma)(N+2)})=O(2^{(1-\gamma)N})$, and $\#F=Z(\Phi)/2^{r^2}$. The
reduction takes polynomial time.
\qedstep{1}{5}
\pf The algorithm of \sref{1}{4} contradicts \cref{hyp:sharpcnfseth}. For the decision version, $Z(\Phi)>0$ if
and only if $F$ is satisfiable, and \cref{hyp:cnfseth} applies in the same way. A MAP assignment of a $0/1$
model has weight $1$ if and only if $Z(\Phi)>0$.
\end{steps}
\end{proof}

\cortwtransition*

\begin{proof}[Proof of \cref{cor:twtransition}]
\begin{steps}
\step{1}{1} Part (a) holds.
\pf By \cref{thm:inference}, the time is $2^{O(n/\sqrt{\log n})}$. Because $n\ge\tw$, we have
$n/\sqrt{\log n}\le\tw(\log\tw)^{1/2-\theta}/\sqrt{\log\tw}=\tw(\log\tw)^{-\theta}=o(\tw)$.
Treewidth-based algorithms take time $2^{\Omega(\tw)}$ on the instances of \cref{cor:separation}, which
satisfy $n=O(\tw)$.
\step{1}{2} Part (b) holds.
\pf Let $c$ be as in \cref{thm:inflower} for $\gamma/2$. Its instances have degree at most $4$ and arity at
most $3$, and they satisfy $\sqrt t/2\le\tw\le t$ and $n\le5t^{c+1}\le5(4\tw^2)^{c+1}$, so $n\le\tw^{O(1)}$. An
algorithm in time $2^{(1-\gamma)\tw}\poly(n)$ would run there in time
$2^{(1-\gamma)t}\poly(t)=O(2^{(1-\gamma/2)t})$.
\qedstep{1}{3}
\pf By \sref{1}{1} and \sref{1}{2}.
\end{steps}
\end{proof}

\section{Proofs for Sections~\ref{sec:ledger} and~\ref{sec:outlook}}\label{app:ledger}

\propsparsecnf*

\begin{proof}[Proof of \cref{prop:sparsecnf}]
\begin{steps}
\step{1}{1} \Let $k\ge1$ be a constant with $\log(e(ck+1))/k\le\eps'/2$, and \Let $F$ be the formula
without its tautological clauses. Run $\textsc{Reduce}_k(F)$ of \cref{app:widthred}.
\pf The constant $k$ exists because $\log(e(ck+1))/k\to0$. Deleting tautological clauses changes neither
the count nor the number of variables.
\step{1}{2} The tree has at most $(n+1)(e(ck+1))^{n/k}\le(n+1)2^{\eps'n/2}$ leaves.
\pf By \cref{cl:leaves} with $m\le cn$ clauses, the number of leaves is at most
$\sum_{r\le n/k}\binom{m+r}{r}\le(n+1)\binom{m+\lfloor n/k\rfloor}{\lfloor n/k\rfloor}\le(n+1)\bigl(e(mk/n+1)\bigr)^{n/k}$, and
$mk/n\le ck$.
\step{1}{3} Each leaf formula can be counted over its free variables in time $2^{o(n)}$.
\pf It is a $k$-CNF on at most $n$ variables. If at least $4$ variables occur in it and it has at least $2$
clauses, \cref{fact:claude} counts the occurring variables in time $2^{C_1k^2g(n)}=2^{o(n)}$, because $k$ is
constant. Otherwise brute force takes constant time. Each free variable that does not occur doubles the
count.
\qedstep{1}{4}
\pf By \cref{cl:partition}, the count of $F$ is the sum of the leaf counts. The tree has at most twice as
many nodes as leaves, with polynomial work per node. With \sref{1}{2} and \sref{1}{3}, the total time is
$(n+1)2^{\eps'n/2}\cdot2^{o(n)}\poly(n)=O(2^{\eps'n})$.
\end{steps}
\end{proof}

\begin{proposition}[Proper $k$-term DNF learning]\label[proposition]{prop:dnf}
Assume \cref{hyp:cnfseth}, and let $k\ge2$ be a constant. For every $\gamma>0$, no randomized algorithm
decides in time $O(2^{(1/2-\gamma)n})$ whether a sample of polynomial size in $\{0,1\}^n$ is consistent with
a $k$-term DNF. The same holds for proper PAC learning of $k$-term DNF to some inverse-polynomial
accuracy.
\end{proposition}

The proof encodes a CNF as a hypergraph on its literals and applies the reduction of Pitt and
Valiant~\cite{PV88}. The factor $1/2$ comes from encoding literals as separate elements. Whether proper
$k$-term DNF learning needs time $2^{(1-\gamma)n}$ under CNF-SETH, or admits a $2^{(1-\Omega(1))n}$
algorithm, is open.

\begin{proof}[Proof of \cref{prop:dnf}]
\begin{steps}
\step{1}{1} \Let $F$ be a CNF on $N$ variables. \Let $U=\{z_i,\bar z_i:i\le N\}\cup\{\bot\}\cup\{s_1,\dots,s_{k-2}\}$,
of size $2N+k-1$, and \Let $\mathcal E$ be the hypergraph on $U$ with the following edges: $\{z_i,\bar z_i\}$
for all $i$; $C\cup\{\bot\}$ for every clause $C$, where the literal $\neg z_i$ is the element $\bar z_i$;
$\{s_a,s_b\}$ for all $a\ne b$; and $\{s_a,u\}$ for all $a$ and all $u\notin\{s_1,\dots,s_{k-2}\}$. Then $F$ is
satisfiable if and only if $\mathcal E$ has a $k$-coloring in which no edge is monochromatic.
\begin{steps}
\step{2}{1} In such a coloring, the elements $s_a$ get $k-2$ distinct colors that no other element uses.
\pf By the edges $\{s_a,s_b\}$ and $\{s_a,u\}$.
\step{2}{2} If $\mathcal E$ has such a coloring $\chi$, then $F$ is satisfiable.
\pf By \sref{2}{1}, the other elements use two colors. Call them $0$ and $1$, with $\chi(\bot)=0$. The edge
$\{z_i,\bar z_i\}$ gives $z_i$ and $\bar z_i$ opposite colors, so under the assignment $z_i=\chi(z_i)$ the
color of each literal is its truth value. The edge $C\cup\{\bot\}$ is not monochromatic, so $C$ contains a
literal of color $1$, which is true.
\step{2}{3} If $F$ is satisfiable, then $\mathcal E$ has such a coloring.
\pf Color each literal by its truth value under a satisfying assignment, $\bot$ by $0$, and $s_a$ by $a+1$.
Each edge $C\cup\{\bot\}$ contains a true literal of color $1$ and $\bot$ of color $0$. The other edges are
bichromatic by construction.
\qedstep{2}{4}
\pf By \sref{2}{2} and \sref{2}{3}.
\end{steps}

\step{1}{2} \Let $U$ be identified with $[n]$, $n=2N+k-1$. \Let the sample consist of the positive
examples $p_u=\mathbf 1-e_u$ for all $u$ and the negative examples $q_Y=\mathbf 1-\ind_Y$ for all edges $Y$
of $\mathcal E$. Then $\mathcal E$ has a $k$-coloring without monochromatic edges if and only if some
$k$-term DNF is consistent with the sample~\cite{PV88}.
\begin{steps}
\step{2}{1} If $\chi$ is such a coloring, then $T_1\vee\dots\vee T_k$ with $T_a=\bigwedge_{u:\chi(u)\ne a}x_u$
is consistent.
\pf The term $T_{\chi(u)}$ does not contain $x_u$, so $T_{\chi(u)}(p_u)=1$. For every $a$, an edge $Y$
contains some $u$ with $\chi(u)\ne a$, so $x_u$ is in $T_a$ and $T_a(q_Y)=0$.
\step{2}{2} If $T_1\vee\dots\vee T_k$ is consistent, then coloring each $u$ by some $a$ with $T_a(p_u)=1$
leaves no edge monochromatic.
\pf Suppose that an edge $Y$ is monochromatic with color $a$. Every edge has at least two elements, so
$T_a$ accepts $p_u$ and $p_{u'}$ for two distinct $u,u'\in Y$. A negative literal $\neg x_v$ is true on
$p_u$ only if $v=u$, so $T_a$ has no negative literal. A literal $x_v$ with $v\in Y$ is false on $p_v$,
which $T_a$ accepts, so $T_a$ contains no such literal. Thus $T_a(q_Y)=1$, which contradicts consistency.
\qedstep{2}{3}
\pf By \sref{2}{1} and \sref{2}{2}.
\end{steps}

\qedstep{1}{3}
\pf The sample has polynomial size. An algorithm in time $O(2^{(1/2-\gamma)n})$ would decide $F$ in time
$O(2^{(1/2-\gamma)(2N+k-1)})=O(2^{(1-2\gamma)N})$, which contradicts \cref{hyp:cnfseth} with slack $2\gamma$.
For learners, use the argument of \cref{thm:equivalence}(iii) with the uniform distribution on the
sample.
\end{steps}
\end{proof}

\lemcounters*

\begin{proof}[Proof of \cref{lem:counters}]
\begin{steps}
\step{1}{1} \Let $P=n+D+1$. For $u\in\{0,\dots,D\}$, \Let $\Phi_u$ be the factor graph over $\Ring_{P,\ell}$ obtained
from $\Phi$ by replacing each monomial $V^eU^r$ with $u^r\bmod2^P$ times $V^e$, where $0^0=1$. Then
$Z(\Phi_u)=\sum_{i<\ell}g_i(u)V^i$ modulo $2^P$, where $g_i(u)=\sum_{j\le D}c_{i,j}u^j$.
\pf An assignment with an entry $0$ contributes $0$. Any other assignment $x$ contributes
$V^{A(x)}u^{B(x)}$, and $A(x)<\ell$, so nothing is truncated. Since $B(x)\le D$, the index $j$ stops at $D$.
\step{1}{2} All $Z(\Phi_u)$ can be computed in time $\poly(s+|\Phi|)\cdot2^{O(s/\sqrt{\log s})}$.
\pf $\Phi_u$ has the arity and the size of $\Phi$, and $P,\ell\le s$. An entry takes polynomial time: the exponents have
polynomially many bits, $u^r$ is computed modulo $2^P$ by repeated squaring, and $V^e=0$ in $\Ring_{P,\ell}$ for
$e\ge\ell$. \Cref{thm:sumproduct} applies to each of the $D+1\le s$ factor graphs.
\step{1}{3} Fix $i$. There are integers $b_0,\dots,b_D$ with $g_i(u)=\sum_{t\le D}b_t\,u^{\underline t}$ for all $u$,
where $u^{\underline t}=u(u-1)\cdots(u-t+1)$, and each $c_{i,j}$ is an integer combination of the $b_t$ with
coefficients computable in polynomial time. Moreover, the forward difference
$\Delta_t=\sum_{h=0}^t(-1)^{t-h}\binom th g_i(h)$ equals $t!\,b_t$.
\pf The polynomials $u^{\underline t}$ are monic with integer coefficients, so the matrix that expresses them in
monomials is unitriangular and has an integer inverse; this gives the $b_t$ from the $c_{i,j}$, and the $c_{i,j}$ from
the $b_t$. The forward difference operator satisfies $\Delta u^{\underline t}=t\,u^{\underline{t-1}}$, so its $t$-th power
at $0$ maps $u^{\underline{t'}}$ to $t!$ if $t'=t$ and to $0$ otherwise.
\step{1}{4} From $g_i(0),\dots,g_i(D)$ modulo $2^P$, each $b_t$ can be computed modulo $2^{n+1}$.
\pf $\Delta_t$ is known modulo $2^P$. Write $t!=2^vo$ with $o$ odd. By Legendre's formula, $v=t-\sigma_2(t)$, where
$\sigma_2(t)\ge1$ is the number of ones in the binary expansion of $t$, so $v\le t-1\le D-1$ for $t\ge1$, and $v=0$ for
$t=0$. By \sref{1}{3}, $\Delta_t/2^v=ob_t$, so $b_t$ is determined modulo $2^{P-v}$, and $P-v\ge n+1$.
\qedstep{1}{5}
\pf By \sref{1}{3} and \sref{1}{4}, each $c_{i,j}$ is known modulo $2^{n+1}$. It counts assignments of $n$ variables,
so $0\le c_{i,j}\le2^n<2^{n+1}$, and it is determined exactly. The recovery takes time polynomial in $s$ for each of
the at most $\ell\le s$ values of $i$.
\end{steps}
\end{proof}

\propdks*

\begin{proof}[Proof of \cref{prop:dks}]
\begin{steps}
\step{1}{1} \Let $\Phi$ have one variable $x_v$ for each vertex $v$, a factor with scope $\{v\}$ and table
$x_v\mapsto U^{x_v}$ for each vertex, and a factor with scope $\{u,v\}$ and table $V^{x_ux_v}$ for each edge $uv$. Then
$A(x)$ is the number of edges inside $T=\{v:x_v=1\}$, $B(x)=|T|$, and $c_{j,k}$ is the number of $k$-vertex subsets
that induce exactly $j$ edges.
\pf The exponent of $V$ is $1$ exactly on the edges with both ends in $T$, and the exponent of $U$ is $1$ exactly on
the vertices of $T$.
\step{1}{2} The counts can be computed in the stated time.
\pf Here $n=N$, the arity is at most $2$, $\|\Phi\|=N+2M$, $A(x)\le M$ and $B(x)\le N$. So \cref{lem:counters} applies
with $\ell=M+1$, $D=N$ and $s=4(N+2M)$: this $s$ is at least $n+D+1=2N+1$ and at least $\ell$, and $s\ge4$
gives $2\le s^{9/10}$.
\step{1}{3} A densest $k$-vertex subset can be found in the same time.
\pf The counts give the largest $j^*$ with $c_{j^*,k}>0$. Treat the vertices one at a time. To fix $x_v=b$, replace
the table of the vertex factor of $v$ by its restriction to $b$, with the entry $0$ on $1-b$, and compute the counts
again; keep a value of $b$ for which $c_{j^*,k}$ stays positive. Such a value exists, because the count is the sum of
the counts for the two values. This takes $2N$ further applications of \cref{lem:counters}, with the same $s$.
\step{1}{4} On graphs of maximum degree $d$, the time is $\poly(N)\cdot2^{O((d+1)N/\sqrt{\log N})}$, which is
$2^{O(N/\sqrt{\log N})}$ for $d=O(1)$ and $2^{o(N)}$ for $d=o(\sqrt{\log N})$.
\pf $M\le dN/2$, so $s\le4(d+1)N$, and $s\ge N$ gives $\log s\ge\log N$; and $\poly(N+M)=2^{o(N/\sqrt{\log N})}$
because $M\le N^2$.
\qedstep{1}{5}
\pf Let $C\ge1$, $\delta>0$ and $d$ be arbitrary. By \sref{1}{2} and \sref{1}{4}, for constant $d$ the numbers $c_{j,k}$
determine in time $2^{O(N/\sqrt{\log N})}=O(2^{\delta N})$ the exact number of edges of a densest $k$-vertex
subgraph, and so which of the two cases of Hypothesis~1 of~\cite{GKMR21} holds. So no constants $\delta$ and $d$ have the
required property, for any $C$.
\end{steps}
\end{proof}

\proprelu*

\begin{proof}[Proof of \cref{prop:relu}]
\begin{steps}
\step{1}{1} Part~(a) holds.
\begin{steps}
\step{2}{1} \cite[Lemma~14 and Proposition~13]{GKMR21}: there are a constant $C_*$ and, for all constants $d$ and
$\lambda>0$, a polynomial-time reduction from the gap problem with $C=C_*$, on graphs with $N$ vertices and maximum
degree $d$ and with $k\ge\lambda N$, to training one ReLU on samples in the unit ball with labels in $[0,1]$, with a
threshold $\opt$ and an additive gap $\eps=\Theta_{d,\lambda}(1/\sqrt N)$: the first case has a weight vector in the
unit ball with error at most $\opt$, and in the second case every weight vector in the unit ball has error above
$\opt+\eps$.
\pf Let $\xi$ be the threshold of the gap problem. With $\gamma=1/(1000d)$ and $\zeta=1/(10^{10}d^2)$, the gap
of~\cite{GKMR21} is
\[
\eps=\frac{\gamma\zeta\xi}{8\sqrt{2k}\,M}-\frac{(1-\gamma)\zeta}{32N}-\frac{\gamma\zeta\xi}{128kM}.
\]
We may assume $k\ge2$ and $k/3\le\xi\le M$. Indeed, if $\xi>M$ the second case holds. Adding edges one at a time finds
in polynomial time a set of $k$ vertices that induces at least $\lfloor k/2\rfloor\ge k/3$ edges or all the edges, which
decides the case $\xi\le k/3$. Then $M\le dN/2$ and $\xi\ge k/3$ give the first term a lower bound
$\gamma\zeta\sqrt\lambda/(12\sqrt2\,d\sqrt N)$, and $\xi\le M$ gives it an upper bound $\gamma\zeta/(8\sqrt{2\lambda N})$.
The third term is at most half of the first, and the second is $O(1/N)$.
\step{2}{2} \Assume a training algorithm in time $2^{(1/\eps^2)/(\log(1/\eps))^{a+\theta}}\poly(n,m)$. Run it on the instance
of \sref{2}{1} with accuracy $\eps$, and compare the error of its output with $\opt+\eps$. This decides the gap
problem.
\qedstep{2}{3}
\pf With $\eps=\Theta_{d,\lambda}(1/\sqrt N)$, we have $1/\eps^2=O_{d,\lambda}(N)$ and $\log(1/\eps)\ge(\log N)/3$ for large
$N$, and $n,m$ are polynomial in $N$. So the time is at most $2^{O_{d,\lambda}(N/(\log N)^{a+\theta})}\poly(N)\le
2^{N/(\log N)^a}$ for large $N$, which contradicts the assumption.
\end{steps}

\step{1}{2} Part~(b) holds.
\begin{steps}
\step{2}{1} A 3-CNF $F$ without tautological clauses, on $n_0\ge1$ variables with $M_0<8n_0^3$ clauses, gives a Set Cover
instance: the universe $W$ consists of the variables and the clauses, the $Y=2n_0$ sets are indexed by the literals, and
the set of a literal contains its variable and the clauses that contain it. $F$ is satisfiable if and only if at most
$t=n_0$ sets cover $W$.
\pf To cover the $n_0$ variables, at most $n_0$ sets must contain one literal per variable. These literals form an
assignment, and they cover the clauses if and only if it satisfies them.

\step{2}{2} \Let $\beta=0.01/Y^2$, and \Let $S$ be the following multiset of samples in $\R^{Y+2}$, with coordinates $z_T$ for
the sets, $z_1$ and $z_*$: $(e_1+\sum_{T\ni\omega}e_T,\,0)$ for each $\omega\in W$; $(e_*+e_T,\,\beta)$ for each set
$T$; $(e_1,1)$; and $(e_*,\beta)$. \Let $E(z)=\sum_{(x,y)\in S}([\langle z,x\rangle]_+-y)^2$. If at most $t$ sets cover
$W$, then $E(z)\le\beta^2t$ for some $z$ with $\|z\|^2\le Y+2$. This is the reduction
of~\cite[Theorem~8]{GKMR21}.
\pf Take $z_T=-1$ on the sets of a cover, $z_T=0$ on the others, $z_1=1$ and $z_*=\beta$. Every sample of the first
kind has inner product at most $0$, and the samples of the last two kinds are fit exactly. A sample of the second
kind has error $\beta^2$ if $T$ is in the cover and $0$ otherwise. Finally, $\|z\|^2\le t+1+\beta^2\le Y+2$.

\step{2}{3} If $E(z)<\beta^2(t+1)$ for some $z\in\R^{Y+2}$, then at most $t$ sets cover $W$.
\pf Since $t+1\le Y+1\le2Y$, we have $\beta^2(t+1)\le2\cdot10^{-4}/Y^3\le2\cdot10^{-4}$. The sample $(e_1,1)$ then gives
$z_1>0.9$. The sample $(e_*,\beta)$ gives $[z_*]_+<\beta(1+\sqrt{2Y})\le0.2/Y$. Let $\mathcal F$ be the family of
sets $T$ with $z_T+z_*\le0$. Each of them has error $\beta^2$ on its sample $(e_*+e_T,\beta)$, so $|\mathcal F|\le t$.
If some $\omega\in W$ were in no set of $\mathcal F$, then $z_T>-z_*\ge-0.2/Y$ for all $T\ni\omega$, so
$z_1+\sum_{T\ni\omega}z_T>0.9-0.2=0.7$, and the sample of $\omega$ would have error above $0.49$.

\step{2}{4} \Let $\Lambda_1=\lceil\sqrt{Y+1}\,\rceil$, $\Lambda_2=\lceil\sqrt{Y+2}\,\rceil$ and $\Lambda=\Lambda_1\Lambda_2$. Dividing
every $x$ by $\Lambda_1$, every $y$ by $\Lambda$ and every $z$ by $\Lambda_2$ gives an instance with rational entries,
samples in the unit ball and labels in $[0,1]$. Its average squared error at the image of $z$ is $E(z)/(|S|\Lambda^2)$.
With $\eps=\beta^2/(2|S|\Lambda^2)$, training to additive error $\eps$ decides $F$.
\pf Every $x$ has squared norm at most $Y+1$. By \sref{2}{2}, if $F$ is satisfiable the optimum over the unit ball is at
most $\beta^2t/(|S|\Lambda^2)$, so the output has error below $\beta^2(t+1)/(|S|\Lambda^2)$. By \sref{2}{3}, if $F$ is
unsatisfiable no weight vector has error below that value. So compare the error of the output with it.

\step{2}{5} $1/\eps=O(n_0^9)$, and the instance has size polynomial in $n_0$.
\pf $|S|=|W|+Y+2=3n_0+M_0+2=O(n_0^3)$, $\Lambda^2\le16(Y+1)(Y+2)=O(n_0^2)$, and $1/\beta^2=O(n_0^4)$.

\qedstep{2}{6}
\pf Let $\alpha<1/9$, and choose $\gamma>0$ with $9\alpha<1-\gamma$. The instance has dimension $n=2n_0+2$ and $m=|S|$
samples, so a training algorithm in time $2^{(1/\eps)^\alpha}\poly(n,m)$ decides 3-SAT on $n_0$ variables in time
$2^{O(n_0^{9\alpha})}\poly(n_0)\le2^{n_0^{1-\gamma}}$ for large $n_0$, by \sref{2}{4} and \sref{2}{5}, which contradicts
Almost-ETH. The reduction is deterministic, so a deterministic training algorithm contradicts the deterministic form
of the hypothesis and a randomized one its randomized form.
\end{steps}
\qedstep{1}{3}
\end{steps}
\end{proof}

\propfas*

\begin{proof}[Proof of \cref{prop:fas}]
\begin{steps}
\step{1}{1} For every $w$, the misclassified arcs form a feedback arc set.
\pf The arc $(i,j)$ is classified correctly if and only if $w_i>w_j$. A cycle of correctly classified arcs
would give $w_{i_1}>w_{i_2}>\dots>w_{i_1}$.
\step{1}{2} For every feedback arc set $B$, some $w$ misclassifies only arcs of $B$.
\pf The graph $([n],A\setminus B)$ is acyclic. Let $\mathrm{pos}(i)$ be the position of $i$ in a topological
order of it, and put $w_i=n-\mathrm{pos}(i)$. Every arc of $A\setminus B$ goes forward in this order, so it is
classified correctly.
\qedstep{1}{3}
\pf By \sref{1}{1} and \sref{1}{2}, the minimum weighted error equals the minimum weight of a feedback arc
set.
\end{steps}
\end{proof}

\section{Notation}\label{app:notation}

The table lists the global symbols. Three of them have two closely related meanings, which the context
always fixes: $n$, $k$ and $c$. Symbols that occur only inside one proof are defined there.

\begin{center}\small
\begin{tabular}{@{}L{2.9cm}L{9.6cm}L{2.4cm}@{}}
\toprule
Symbol & Meaning & Defined in\\
\midrule
$N$ & description length: number of description bits & \cref{def:local}\\
$n$ & number of variables of a CNF or factor graph; dimension of the data & \cref{sec:model}\\
$m$, $M$ & sample size; number of clauses or constraints & \cref{sec:model}\\
$k$, $\kappa$ & clause width or data sparsity; locality & \cref{def:local}\\
$R(x)$, $f_x$, $R(S)$ & bits read by example $x$; its predicate; $\bigcup_iR(x_i)$ & \cref{def:local}\\
$w$, $\sigma$, $h_w$ & description; sign vector; hypothesis & \cref{sec:local}\\
$S$, $\VS(S)$ & sample; version space & \cref{sec:model}\\
$\err_S$, $\err_\cD$, $\opt$ & empirical error; true error; best true error & \cref{sec:model}\\
$E_S(V)$, $c_j$, $\mathrm{mis}(u)$ & error profile; number of descriptions with $j$ errors; errors of a restriction $u$ & \cref{sec:model}\\
$d$ & VC dimension & \cref{fact:samples}\\
$\eps$, $\delta$ & accuracy; confidence & \cref{sec:model}\\
$\epsdp$, $\eta$ & privacy parameter; statistical distance & \cref{thm:expmech}\\
$\mOcc$, $\mVC$, $\mUC$ & sample sizes; constants $C_0,C_B$ & \cref{fact:samples}\\
$C_1$ & constant of \cref{fact:claude} & \cref{fact:claude}\\
$g$, $T_\kappa(N)$ & rate function; time bound of the realizable transfer & \cref{sec:locality}\\
$\Gamma_S$ & CNF whose solutions are the version space & \cref{lem:vscnf}\\
$\Ring_{P,\ell}$, $V$ & ring $(\Z/2^P\Z)[V]/(V^\ell)$; its variable & \cref{sec:imported}\\
$\Phi$, $\cF$, $I_f$, $\psi_f$ & factor graph; factors; scope; table & \cref{sec:engine}\\
$Z(\Phi)$, $\|\Phi\|$, $|\Phi|$, $a$ & partition function; size; bit length; arity & \cref{sec:engine}\\
$G$, $\partial v$, $\psi_v$ & tensor network; edges at $v$; tensor at $v$ & \cref{sec:imported}\\
$s$ & size parameter of the engine & \cref{thm:sumproduct}\\
$U$, $D$, $c_{i,j}$ & second counter; its largest value; two-counter profile & \cref{lem:counters}\\
$\rho$ & rate of an algorithm or hypothesis of the form $2^{\rho n}$ & \cref{lem:widthred}\\
$\gamma$, $\theta$ & slack of a hypothesis, as in $2^{(1-\gamma)n}$; slack of an exponent & \cref{sec:hyp}\\
$\mu$, $\nu$ & exponents of $k$ and of $\log n$ in a $k$-SAT algorithm & \cref{cor:kdep}\\
$c$ & clause exponent ($n^c$ clauses) or clause density ($cn$ clauses), as stated & \cref{hyp:cnfseth}\\
$K_0$, $K'$, $K$ & branching width and hypothesis width of the width reduction; sparsity constant of the barrier & \cref{lem:widthred,thm:barrier}\\
$L$, $C$ & length of a CNF; rate of $\lenETH{C}$ & \cref{hyp:leneth}\\
$q$, $\beta$, $c_V$, $c_q$ & PCP queries; polylog exponent; size constant; $c_q=2q2^qc_V$ & \cref{fact:pcp}\\
$\Omega_F$, $\tau$, $Q_\tau$, $D_\tau$ & seeds; a seed; its query set; its predicate & \cref{fact:pcp}\\
$\eps_0$ & accuracy of the PCP reduction, $1/(q2^{q+2})$ & \cref{lem:pcp2ld}\\
$\tw$, $t$ & treewidth; width of a given path decomposition & \cref{sec:treewidth}\\
$\LD_k$, $\BP_k$ & literal disjunctions; binarized perceptrons & \cref{ex:local}\\
\bottomrule
\end{tabular}
\end{center}

\end{document}